\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Degree detection and the lowest cells of Coxeter groups},pdfauthor={Yifeng Zhang},pdfsubject={Hecke algebras and Kazhdan--Lusztig cells},pdfkeywords={Coxeter groups, Hecke algebras, unequal parameters, lowest cells, degree detection}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[Degree detection and the lowest cells]{Degree detection and the lowest cells of~Coxeter~groups}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
Kazhdan--Lusztig cells record which canonical basis elements can be reached by multiplication in a Hecke algebra. At unequal parameters the degrees of the structure constants depend on the weights of the simple reflections. In finite rank we use the sharp degree bound to describe the lowest cell by reduced factors, characterize when there are finitely many one-sided cells at a nonnegative ordered weight. If the Lusztig properties P1, P2, P4 and P15 hold, one canonical product per index determines cell labels for every ordered weight with that zero set.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
In the Hecke algebra of a Coxeter system $(W,S)$, multiplication in the
Kazhdan--Lusztig basis $(C_w)_{w\in W}$ defines three reachability relations
\cite{KL,LusztigBook}. For example, a nonzero $C_z$-coefficient in $C_x C_y$
gives an arrow from $y$ to $z$ on the left. The equivalence classes for mutual
reachability are the left cells. Right multiplication and multiplication on
both sides give right and two-sided cells, respectively. For a fixed output $z$,
Lusztig's $\ba(z)$ is the largest degree of a coefficient at $C_z$ when this
maximum exists. The boundedness theorem of Chen and Hu \cite{CHbound}
gives a uniform bound in finite rank.

Xi \cite[Theorem~1.5 and Remark~1.8]{XiComplete} studied the lowest cell at
equal parameters under the sharp bound and proposed a description of its
one-sided cells and coefficients. Xie \cite[(2.8) and Theorem~2.1]{XieLow} extended Xi's existence
statement to unequal parameters under the same sharp bound.
For extended affine Weyl groups Xie determined the based ring
of the lowest cell \cite{XieAffLow}.
For complete diagrams and for rank three see \cite{XieComplete,GaoXie} and
\cite[Theorems~8.1, 8.3 and 8.5]{GaoLow}. At equal parameters Hu
\cite[Corollary~2.14]{HuAOne} identifies the maximum level with the lowest
cell under boundedness. The sharp bound and the geometry of paths attaining
it that we use are due to Tang \cite{TangSharp}.

For affine Weyl groups Guilhot \cite{GuilCount,GuilhotLow} studied the lowest
ideal and its one-sided cells. Bonnaf\'e and Guilhot
\cite[Theorem~5.4 and \S6]{BGAsym} treat the lowest cell and its left cells
also at zero parameters and study the change from zero to small positive
parameters. We work in the original simple system in finite rank.
For the comparison of the levels into which the old lowest cell separates
we give additional, explicit hypotheses.
For positive integral weights, Shi and Yang determined the
cells of universal Coxeter groups \cite[Theorems~4.3--4.4 and
Remark~4.5(1)]{ShiYangU}. They also treated finite parabolics with
additional universal generators of sufficiently large weights
\cite[Theorem~2.11]{ShiYangF}. Our finiteness theorem proves the equal-parameter
conjecture stated at the end of
\cite[\S4.2]{BelGun} for irreducible infinite nonaffine groups.
The only such groups with finitely many one-sided cells have infinite product order
$m_{st}$ for every pair of distinct simple reflections $s,t$.

Specialization, zero weights and induction enter through the work of
Bonnaf\'e \cite{BonSemi}, Bonnaf\'e and Dyer \cite{BonDyer} and Geck
\cite{GeckInd,GeckRelative}. For integral comparisons in finite type and
in affine root rank two see \cite[Theorem~4.9]{ZS},
\cite[Corollary~4.4]{ZFinite} and \cite[\S6]{ZAffine}.
The counterexamples in \cite[Theorem~1.1(1)--(2)]{ZVogan} show that rank-two Vogan data together
with the value or the two-sided cell may fail to distinguish one-sided
cells. For a different approach through character orders in finite type
see \cite[Theorem~1.1(1)--(2)]{ZOrder}. Here we keep the whole product
$C_{w^{-1}}C_w$.

There is substantial precedent in Tang's public notes \cite{TangNotes}.
The diagonal product and transfer by finitely many signs occur in round~4.
Rounds~2 and~3 include the cone of inputs for prescribed folds attaining the
global bound, and the multiplication and components at the top level.
The argument for the cone using a bound on one row and
the inverse row occurs in round~11. Finite bounded lifts of canonical
elements appear in round~18. We specify the local assumptions for
transfer on a fixed zero set, track the folds of each class under
iteration and derive explicit bounds for the shortest input and for
the support of a corrected lift.
We give precise locations for these comparisons in
Section~\ref{sub:sources}.

We summarize the results. Suppose $S$ is finite. A weight $L$ assigns to
each simple reflection a value in a totally ordered abelian group, constant
on conjugacy classes, and is extended additively along reduced words.
Let $I=\{s:L(s)=0\}$. Call $P\subseteq S$ spherical when the subgroup $W_P$
that it generates is finite, and then write $w_P$ for its longest element.
Set
\[
 D=\max_{P\ {\rm spherical}} L(w_P),\qquad
 d_P=w_P w_{P\cap I},\qquad m=\max_{P\ {\rm spherical}}\ell(w_P),
\]
where $\ell$ denotes length. Factors and prefixes refer to reduced words.
Use $T_w$ for the standard basis element in the normalization of
Section~\ref{sub:weight} and $v$ for the parameter. When all simple weights are one,
write $\mu(a,b)=[v^{-1}][T_a]C_b$ for $a<b$ in Bruhat order.

\begin{theorem}\label{th:main}
Let $L$ be nonnegative.
\begin{enumerate}
\item Using \cite{TangSharp}, the greatest degree in canonical products
is $D$. The outputs attaining it form the lowest two-sided cell.
They are exactly the elements with a factor $d_P$ for some $P$ with
$L(w_P)=D$. Its right cells consist of all reduced extensions of the
respective minimal prefixes in this set.
\item At weight one the multiplication rule in
\cite[Remark~1.8]{XiComplete} holds, with the sides interchanged by
inversion. Its last coefficient prediction fails. In rank three with
$m_{rt}=3$, $m_{sr}=2$, $m_{st}=\infty$ and $w=rtr$,
\[
                   \mu(w,wstr)=0,\qquad \mu(sw,swstr)=1.
\]
\item There are finitely many right cells in the lowest two-sided
cell if and only if there are finitely many right cells in $W$.
The same holds on the left. In each
irreducible infinite nonaffine factor of nonzero weight compute $D$
in that factor. The criterion is that the generators with $L(s)<D$
generate a finite subgroup in every such factor. For the full affine
partition we use \cite[Theorem~1.1]{TangAff}.
\item Suppose all nonnegative integral weights with zero set $I$
satisfy the leading-ring, trace, order and commutation hypotheses
{\rm(H1)--(H4)} of Section~\ref{sub:properties}. The coefficients of
$C_{w^{-1}}C_w$ and the traces of its terms determine $\ba(w)$ and a
label of the left cell of $w$. Inversion gives the right label.
\item For $\ell(a)=n$, inputs $T_b$ with $\ell(b)\le 2mn$ suffice to
find the largest degree in $T_aT_b$ and describe its leading operator.
For positive weights $mn$ suffices. At integral weights, Lusztig's
P1, P2 and P4 together are equivalent to the success of explicit
finite tests for \emph{every} input length. Adding independent
coefficient commutation tests characterizes {\rm(H1)--(H4)}.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} collects the inputs and fixes conventions.
Section~\ref{sec:detect} identifies labels from a single product.
Section~\ref{sec:trace} treats specialization of the degree filtration
and bounds the number of values by comparing lifts and traces.
Section~\ref{sec:lowest} proves the factor and prefix descriptions,
corrects the coefficient formula and studies finiteness and variation
of the lowest cell. Section~\ref{sec:opdegree} gives the finite
description of a multiplier and the tests at each length.

\section*{Declaration of AI use}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist
with literature searches, proof drafting and revision, the development of
computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text
and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:pre}

\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
Call $K$ spherical if $W_K$ is finite and in that case denote
its longest element by $w_K$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. In particular the number $c_{\rm tor}(W)$ of
conjugacy classes of elements of finite order is finite, since there are
only finitely many spherical subsets. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For two further prefix tests use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in the inversion set of a common element have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

For a system of reductions
in which each step decreases a nonnegative integer,
Newman's lemma \cite{Newman} gives a unique final
result if every two immediate reductions of one object
admit a common further reduction, allowing zero steps.

We also use the
geometric representation with $c_{st}\ge1$ at
an infinite exponent. Faithfulness and the root
sign criterion still apply \cite[\S2.1 and
Proposition~2.1]{HL}.

We also use Speyer's theorem \cite{Speyer}. In an infinite
irreducible system of finite rank, repeating any fixed
ordering of the simple reflections gives a word all of
whose finite prefixes are reduced.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
Put $p_{w,w}=1$. This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

Write $m_i(w)$ for the number of occurrences of
the simple class $i$ in a reduced word. At an order
injective on $\Lambda$ an exponent $\gamma$ of
$p_{z,w}$ satisfies
\begin{equation}\label{eq:geckbox}
             |\gamma_i|\le m_i(w)-m_i(z)
                              \qquad(i\in\bar S).
\end{equation}
For positive orders use Geck's polynomiality for the
coefficient and its bar conjugate
\cite[Lemma~3.2]{Gcompute}, with one independent
variable per simple class. See also
\cite[Proposition~5.4]{LusztigBook}. For $z=w$ the
claim is immediate. The sign changes recalled below
give the assertion for arbitrary injective orders.
Triangular inversion preserves the estimate by
addition along chains.
For $z\le w$ at positive equal weights $a$, the lowest term of $p_{z,w}$ is $(v^a)^{\ell(z)-\ell(w)}$
with coefficient one, by the constant term assertion
of the same lemma. For the bar coefficients
$[T_z]\overline{T_w}$ we use the standard triangular
recursion of \cite[\S\S4--5]{LusztigBook}. The equation
for $p_{z,w}$ uses only bar coefficients with both
indices in $[z,w]$ and coefficients $p_{u,w}$ with
$z<u\le w$.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

At any weight $x\cdot y\leq_R x$ and
$x\cdot y\leq_L y$, by the leading word in a product.
At positive weights suppose $ys<y<w<ws$ and
$\ell(w)=\ell(y)+1$. Let $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
Indeed $p_{y,w}=v^{-c}$ by bar triangularity, since the
single deletion in $\overline{T_w}$ giving $T_y$ has
coefficient $v^{-c}-v^c$. The coefficient in question
is bar invariant with nonnegative part that of
$v^{L(s)}p_{y,w}$ by \cite[\S6.3 and Corollary~6.7]{LusztigBook}.
Use inversion for the left formula. More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by the same result of Lusztig. Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction, as in \cite[Proposition~6.4]{LusztigBook}.
We use Geck's equivalence for positive integral
weights \cite[Proposition~2.10 and Definition~2.13]{Gcompute}.
Call two such weights directly equivalent if both
are specializations of one positive ordered weight,
with the following two strict signs preserved
under both maps. Every lower monomial in a canonical
column stays negative in degree. In each nonzero
$M^s_{z,y}$ the exponents of its distinct monomials
retain their strict order. The maps are homomorphisms
on the parameter groups, with no other order
condition. Geck's equivalence is the transitive
closure. Each direct comparison gives the specialized
canonical columns and preserves the number of
monomials in each $M^s_{z,y}$. Thus the labelled
simple products have the same support throughout
each equivalence class.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement let $W_F$ be generated by
the zero-weight simple reflections on $F$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
For this formulation by a join see
\cite[Remarks~3.5--3.6]{BonSemi}.
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

The sign argument below also explains which part of a product survives
specialization. Compare \cite[round~1, opening lemma, and round~4, ordered
transfer, \S\S3--6]{TangNotes} for the integral case and the positive
case, respectively.
\begin{lemma}[Finite sign tests]\label{lem:sign}
Any finite list of signs of integral linear forms at an
ordered weight is realized by an integral weight. For each
fixed length bound the columns of both transition matrices
between standard and canonical bases,
products with bounded input lengths and comparisons of
exponents can be specified by finitely many such tests, using
linear forms as the exponents.
\end{lemma}
\begin{proof}
For the first assertion apply \cite[Lemma~4.1]{TangDom}
to the positive evaluations of the chosen forms and the negatives
of their negative evaluations, in the image of the weight.
Composition with the resulting integer homomorphism retains
the zero evaluations as well. See also \cite[Lemma~2.2]{ZS}.
For positive weights in finite type, \cite[Lemma~4.2]{TangDom}
preserves all three preorders.
For the second part use triangular bar recursion, collecting
like powers and taking negative parts after branching on
their comparisons. All intervals and all word balls in use
are finite. The resulting finite tree also handles products
and equality of coefficients, including an independent second
set of parameters. Compare \cite[Lemma~2.2]{ZFinite}.
\end{proof}

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. For positive integral walls in type $B$ this argument
occurs in \cite[proof of Lemma~4.10]{TangP}. See
\cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

We will also use real weight space and its dual lattice
$\Lambda$. A polyhedral fan is a finite collection of
closed polyhedral cones, closed under faces, with the
intersection of two cones a face of each. A complete
fan covers the space. One fan refines another if each
of its cones lies in a cone of the other. For a polytope
$K$ in the dual space, its support function sends $L$
to $\max_{x\in K}L(x)$. The normal cone of a face
consists of weights at which that entire face attains
the maximum. The normal fan has the maximal linearity
domains of the support function as maximal cones
\cite[Lemma~1.5 and the discussion following it]{FIPoly}.
The relative interior of a normal cone specifies the
exact maximizing face. A rational polytope has rational
vertices.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero. In
\cite[Theorem~B.1 and (B.2)]{CHbound} the proof assigns
to a standard product path ending at $z$ a set of positive
roots inverted by the second input and by $z$. Distinct
roots in that set have pairings of absolute value less
than one.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, condition (H4) is equivalent to the independent-parameter
identity P15 of \cite[\S14.2]{LusztigBook}. For endpoints of equal
value every contributing intermediate index must have that same
value, by P4. Extracting the two coefficients separately gives
(H4), and summing recovers P15. See also
\cite[p.~5, P15]{BonnafeAsym} and \cite[\S2, P15]{Giso}.
This argument uses neither P9 nor P10. Compare the formulation in
\cite[\S14.15]{LusztigBook},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.

The cyclic argument in \cite[Lemmas~3.6--3.7]{XieComplete}
uses the trace in a quotient by higher values. We will also use this calculation with
bounds in place of the values themselves.
We write $J[b]$ for the span of indices of value $b$.
We also use the following test, denoted by P15$'$ in
\cite[Lemma~4.7]{Giso}. On each level let every left coefficient
operator commute with right multiplication by each $t_z$ in that
level. This is the identity obtained by retaining just the leading
degree in the right parameter of P15, as in
\cite[\S18.9(b)]{LusztigBook}. Under P4 and P7 the leading right coefficient on the
level is zero for $z$ outside it.
The coefficient commutation in (H4) will be used to project
onto individual cells and to compare left and right actions.
For finite positive equal parameters use \cite[\S15]{LusztigBook}
with \cite{EW}. The boundedness theorem \cite{CHbound} supplies the numerical degree
bound but does not by itself imply the full integral hypothesis in arbitrary infinite
type. Further sources are recalled below.

For a nonnegative integral weight we use two facts about
ordinary powers in the normalized algebra.
The cocenter is the quotient by the additive span of commutators.
The elements $T_u$ for one minimum-length representative per conjugacy
class span the cocenter, and $\tau(T_u^j)=0$ for every $j>0$
when $u$ has infinite order \cite[Lemma~3.1]{ZCoc}.
In prime characteristic $p$ the operation $[x]\mapsto[x^p]$ on this quotient
is additive and satisfies $[ (a x)^p]=a^p[x^p]$ for scalars $a$
\cite[Lemma~7.2]{ZCoc}. Both facts apply over $\mathbb F_p(v)$.
We use two more
facts. A ring, possibly without identity, is right
$s$-unital if $x\in xR$ for every element $x$ of the
ring $R$. Equivalently every finite list admits a
common $u\in R$ such that $xu=x$ on the list
\cite[Proposition~2.11]{Nystedt}. The involution will
give the left version as well. Higman's lemma
\cite{Higman} says that words in a finite alphabet
ordered by subword inclusion have no infinite
antichain, that is, no infinite set of pairwise
incomparable words. By taking reduced words and
using the subword criterion \cite[Theorem~2.2.2]{BjBr},
every Bruhat antichain in $W$ is finite.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Proposition~2.1]{Gal} and \cite[Theorem~1.1 and Corollary~1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. This is \cite[Corollary~1.3]{BonDyer}. We recall the
matrix rule of \cite[Corollary~3.1]{Gal} and \cite[Theorem~1.8]{BonDyer}. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), then $\ba(xg)=\widetilde{\ba}(x)$ by
\eqref{eq:zero}, and the trace vanishes off the identity
group component. Comparisons are comparisons in the positive
system up to the action of $G$. Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J[1_G]$, where $[1_G]$ denotes the identity
component of this crossed product. The idempotent of
$G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Positive factor formulas}\label{sub:markers}
We specify the cell descriptions used in the examples and
applications. A complete Coxeter graph here means
$m_{st}\ge3$ for all distinct $s,t$, allowing $\infty$.
A right-angled system has off-diagonal exponents $2,\infty$.
For a positive integral weight use the following list of
elements $d$ and numbers $F_L(d)$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & $d$ & $F_L(d)$\\
\midrule
$W_K$ finite & $w_K$ & $L(w_K)$\\
$m_{st}=2k\ge4$ finite,\ $L(s)>L(t)$ &
$tw_{\{s,t\}}$ & $kL(s)-(k-1)L(t)$\\
\bottomrule
\end{tabular}
\end{center}
The first row includes $1$ and the single letters. The
second row is the alternating word of length $2k-1$ beginning
and ending with $s$. We call elements satisfying the indicated
conditions active. In a right-angled system only the first
row occurs, and its supports are the sets of mutually commuting
letters, called cliques. In a complete graph or an irreducible
infinite nonaffine system of rank three, finite standard
parabolics have rank at most two.

\begin{proposition}[Xie and Gao--Xie]\label{prop:factor}
For a complete graph, a right-angled system or an irreducible
infinite nonaffine system of rank three, the integral hypothesis
holds at positive weights. At positive integral weights one has
\begin{equation}\label{eq:factors}
 \ba_L(w)=\max\{F_L(d):d\text{ active and a factor of }w\}.
\end{equation}
Each right cell has a unique shortest member $h$, a prefix of
every member. All its proper prefixes have strictly smaller
value, and $h$ ends in an active $d$ attaining its value.
Right cells are the connected components of the graph of
right simple steps at constant value. For complete graphs
each level is a single two-sided cell.
\end{proposition}
\begin{proof}
For complete graphs these are
\cite[(6.1), (6.8)--(6.9), Theorems~6.13, 7.3, 8.2 and
Corollary~8.3]{XieComplete}. For right-angled systems use
\cite[Theorems~9.5--9.6 and Appendix~B]{XieComplete},
including Theorem~B.1 for every standard parabolic.
For equal parameters Belolipetsky gave a bound for
right-angled systems and described the cells of reflection
groups of right-angled hyperbolic polygons with at least five
sides \cite[\S4.2, Theorem~5.3 and Corollary~5.7]{BelRA}.
For the other rank-three systems use
\cite[\S3 and Theorems~9.1--9.2]{GaoXie}.
To see the prefix assertion in their notation, a right
cell is $bdU_d$ with $b\in B_d$. The words are length-additive,
$1\in U_d$, and the definition of $B_d$ says precisely that
proper prefixes of $bd$ have smaller value. Every step from
$bd$ along a reduced expression of the remaining factor has
constant value by~\eqref{eq:factors}. Conversely every such
step stays in the cell by (H1). The two-sided conclusion in
the complete case uses \cite[Theorem~8.2]{XieComplete}.
\end{proof}

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
Table~\ref{tab:finite} gives the positive essential walls of
irreducible finite factors with more than one weight class.
Here $a,b$ are the two simple values and $b$ is the end
parameter of type $B$. The two-node overlap of the first
and last rows causes no ambiguity. In a one-class factor
there is no positive wall.

\begin{table}[ht]
\centering
\caption{Positive walls in finite type. The full arrangements
include coordinates and all sign images.}\label{tab:finite}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Equations & Partition reference\\
\midrule
$B_n$ & $b=ja$, $1\le j<n$ & \cite[Theorem~4.9]{ZS}\\
$F_4$ & $b=a,\ b=2a,\ a=2b$ & \cite[Theorem~5.4]{BonSemi}\\
$I_2(2k)$ & $b=a$ & \cite[Proposition~5.1]{BonSemi}\\
\bottomrule
\end{tabular}
\end{table}

For the $F_4$ row see Geck's original computation
\cite[Corollary~4.8 and Remark~4.9]{Gcompute}.
The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

For an irreducible affine Weyl group we take the Coxeter
group itself. Write
\[
           W=\mathcal T\rtimes W_0,\qquad m=|W_0|,
\]
where $\mathcal T$ is the translation lattice and $W_0$
the finite Weyl group. In the Euclidean realization a word
traces a gallery of alcoves, the components cut out by the
reflecting hyperplanes. Starting at the fundamental alcove,
successive prefixes give the successive alcoves. A gallery
is reduced precisely when it crosses no hyperplane twice.
Use a reduced crystallographic root system $\Phi$ such that
$\mathcal T=Q^\vee$ is its coroot lattice. Write $\Phi^+$
for the positive roots, $\alpha_i$ for the simple roots and
$\varpi_i^\vee$ for the dual basis of fundamental coweights.
The hyperplanes are $H_{\alpha,j}=\{x:\alpha(x)=j\}$,
$\alpha\in\Phi^+$, $j\in\Z$. We use the left action on alcoves,
writing $\mathfrak a$ for the fundamental one, on which every
positive root lies between zero and one. Length counts the
hyperplanes separating $\mathfrak a$ and $w\mathfrak a$.
In particular, for translation $t_\lambda$ by $\lambda$
one has $\ell(t_\lambda)=\sum_{\alpha\in\Phi^+}|\alpha(\lambda)|$.
This length is invariant under conjugation. See
\cite[\S\S1.11--1.16]{LusztigBook},
\cite[Ch.~4]{Humphreys} and \cite[(1.17)]{Sol}.

The input in arbitrary affine rank is Tang's preprint
\cite[Theorem~1.1]{TangAff}, including P12, the equality of
$\ba$ on a standard parabolic with its intrinsic function.
In affine root rank two one can use
\cite{GPG,GPC} in the unequal cases for the properties and
\cite[Theorems~5.2 and 5.4]{Guilhot} for the partitions.
The ordered and integral incidence statements in these two
cases are given in \cite[\S6]{ZAffine}.

For the lowest-cell count we use
\cite[Theorem~4.6]{GuilCount}. In an irreducible
affine Weyl group with positive integral weights
the lowest two-sided cell contains exactly $|W_0|$
left cells, and hence as many right cells.

The integral hypothesis holds on every zero set in finite
and affine type. For the affine reduction in
Section~\ref{sub:zero}, a proper $I$ has $W_I$ finite,
so $\widetilde S$ is finite. Here is one way to see that
the new factors are finite or affine. In the geometric
representation with unit simple roots $\alpha_s$ and
pairings $-\cos(\pi/m_{st})$, with $\pi/\infty=0$,
take the roots $g\alpha_s$ of the new generators.
For two of them the pairing is $(\alpha_s,v\alpha_t)$
in the double coset notation of Section~\ref{sub:zero}.
When $v=1$ or $s=t,\ v\in I$ the matrix rule follows
directly from the reflection formula. For an infinite
exponent the images of the roots in the Euclidean quotient
are parallel. Indeed a rotation in the finite linear group
coming from two nonparallel reflecting hyperplanes would
have a fixed point and finite order. The pairing must be
$-1$. Indeed for $s\ne t$ it is nonpositive since
$v\alpha_t-\alpha_t$ is a nonnegative combination of roots
in $I$. For $s=t$ the same combination has a nonzero
coefficient at a node not commuting with $s$ when the
generators are distinct. To see this, apply the rightmost
letter of a shortest $v$ first. It does not commute with
$s$, and each subsequent step adds a nonnegative multiple
of the corresponding simple root by the root criterion for
length in $W_I$. Thus the pairing is strictly less than one.
The new Coxeter matrix of pairings is consequently positive
semidefinite, so the assertion follows from the classification
\cite[\S\S1.11--1.15]{LusztigBook}. For $I=S$ the positive
subgroup is trivial. For direct products the bases and
cell modules are tensor products, the functions $\ba$ add
and the preorders are componentwise, by multiplying structure
constants and using one factor at a time.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

Here is the extension of the triangular argument to allow
zero weights, since the reference above uses positive
weights. For any parabolic left lower set $I$ the induced
ideal has basis $T_xC_b$, $x\in W^K$, $b\in I$.
The bar of $T_xC_b$ differs from it by terms of smaller
representative length in this basis. Indeed in
$\overline{T_x}-T_x$ factor each shorter standard word
into a representative and a parabolic factor, and use
the ideal property on $C_b$. Triangular bar recursion
therefore gives fixed vectors with corrections of negative
degree at smaller representative lengths. They are the
$C_{xb}$ by uniqueness, since $T_xC_b$ is already $T_{xb}$
modulo strictly negative terms in the standard basis.
The recursion uses only finite sums and decreases
representative length at every step. Apply this first to
the weak lower set of $D$, then to its strict lower set,
and invert the triangular matrix on the quotient.
This proves~\eqref{eq:induce} and identifies the actions
with their canonical subquotient actions. In particular
$W^K D$ is a union of ambient left cells, being the difference
of two lower sets. Its intersection with $W_K$ is $D$,
and equivalences inside $D$ persist in $W$ since the
canonical basis restricts. Thus the partition into left
cells restricts to the parabolic partition, as in
\cite[Remark~3.13]{BonSemi}. Inversion gives
the right-handed statement. In particular the map
$\rho_K:W\to W_K$ taking the parabolic prefix, defined by
$w=\rho_K(w)x$ with $x^{-1}\in W^K$, preserves the right
preorder. Indeed the inverse image of every right lower
set is right lower by the induced ideal construction.
The right ideal
$C_{w_K}\HH_L$, for $W_K$ finite and positive weights,
is induced from the line on which $T_s$ acts by $v^{L(s)}$
for $s\in K$. Its canonical basis is indexed by words
having $w_K$ as a prefix. Indeed the longest element is
a singleton right cell with this action, by
\cite[\S\S8,12]{LusztigBook}.

At positive weights we use
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$ in this
finite case \cite[\S12]{LusztigBook}. For an even
length element $w$ of an infinite dihedral standard
parabolic the corresponding formula is
\begin{equation}\label{eq:evenD}
           C_w=\sum_{y\le w}v^{L(y)-L(w)}T_y ,
\end{equation}
by \cite[\S7.1, Proposition~7.3, \S7.4 and
Proposition~7.6]{LusztigBook}. The interval contains
both alternating words of each strictly smaller
positive length, together with $1,w$. At equal weights
the formula holds at every length. For arbitrary
positive dihedral weights the formulas in
\cite[\S\S7.2--7.6]{LusztigBook} give fixed Laurent
expressions on each side of equality. Besides the top
term, the simple ascent products in infinite dihedral
type have nonzero coefficients drawn from $1$ and
$v^{a-b}+v^{b-a}$, where $a,b$ are the two weights,
with the support fixed in each range.
For $L(t)=b>L(r)=a>0$ and $2n+1<m_{rt}$, including
infinite $m_{rt}$, the odd length formula gives
\begin{equation}\label{eq:oddD}
 p_{t,t(rt)^n}=v^{-n(a+b)}\sum_{j=0}^n(-1)^j v^{2ja}
\end{equation}
by \cite[\S7.4 and Proposition~7.6]{LusztigBook}.

\subsection{Maximal paths and continuation cones}\label{sub:tang}

We use two elementary size bounds for finite searches.
For a fixed Coxeter system the length of an input word
is computable in logarithmic space by Diekert, Kausch
and Lohrey \cite[Theorem~4]{DKL}, hence in polynomial
time. For $d\ge1$ nonzero vectors in real dimension
$r\ge1$, linear forms nonzero on these vectors give
at most
\[
                    2\sum_{j=0}^{r-1}\binom{d-1}{j}
\]
strict sign patterns. This is the central hyperplane
count recalled in \cite[Theorems~1--2]{Cover}. The
general-position count gives the bound by perturbing
the vectors while retaining one witness for every
realized pattern.

Put
$f_{a,x,z}=[T_z]T_aT_x$. To expand a reduced word
$a=s_m\cdots s_1$ on the left of $T_x$, at step $i$
either cross from $b$ to $s_i b$ or, when $s_i b<b$,
stay at $b$ with coefficient $v^{L(s_i)}-v^{-L(s_i)}$.
The latter step is a \emph{fold}. Retain only paths of
nonzero coefficient. The weight of a path is the sum of
the weights of its folds. At nonnegative parameters any
nonempty family of paths has positive leading coefficient
in its sum, of degree the greatest path weight, provided
the family is finite. This applies to products of any
fixed number of standard basis elements.

For positive integral $L$ the sharp bound of Tang's
preprint \cite[Theorem~1.1 and Lemma~6.1]{TangSharp} is
\begin{equation}\label{eq:tang}
 \max_{a,x,z}\deg f_{a,x,z}=
 \max_{J\ \mathrm{spherical}}L(w_J),\qquad
 \deg f_{w_J,w_J,h}=L(h)\quad(h\in W_J).
\end{equation}
The latter leading coefficient is one. Indeed by the
trace it is the full fold in the product by $T_{h^{-1}}$
at $w_J$. We recall precisely the geometric inputs to
the proof of the first formula that we use. Let
\[
 \mathcal C(b)=\{c\in W:b c=b\cdot c\},\qquad
 N(b)=\{\beta\in\Phi^+:b\beta<0\},
\]
where $\Phi^+$ denotes the positive roots of
Section~\ref{sub:weight}. For a continuation cone
$\mathcal C$, its boundary $B$ consists of those positive
roots $\gamma$ for which $c\notin\mathcal C$ and
$r_\gamma c=cs\in\mathcal C$ for some $c\in W$,
$s\in S$. Here $r_\gamma$ is reflection in $\gamma$.
At a fold of letter $s$ at state $b$ the fold root is
$\eta=-b^{-1}\alpha_s$. We use the following results.
\begin{enumerate}
\item If $\mathcal C=\mathcal C(b)$, then $B\subset N(b)$,
$\ell(br_\gamma)=\ell(b)-1$ for $\gamma\in B$ and
$\mathcal C=\{c:c^{-1}B\subset\Phi^+\}$. See Parkinson
and Yau \cite[Theorems~2.6 and 2.8, Corollary~2.7]{PY}
and \cite[Lemma~3.1]{TangSharp} for the conventions here.
\item All states of a path of globally maximal weight
have the same continuation cone. For its boundary $B$,
a fold root $\eta$ and $\gamma\in B$ with $\gamma\ne\eta$
satisfy $r_\gamma\eta>0$
\cite[Lemmas~4.2--4.3]{TangSharp}.
\item If every member of $B$ occurs as a fold root on
such a path, then for some spherical $J$
\[
 B=\{\alpha_j:j\in J\},\qquad
 \mathcal C=\mathcal C(w_J),\qquad
 b\in W^J\cdot w_J\quad\text{at every state }b .
\]
This is the implication in
\cite[proofs of Propositions~4.6 and 5.1, Theorem~5.4]{TangSharp}.
In using these proofs one may allow distinct endpoints.
We spell out the scope of the implication. The dihedral
argument in Proposition~4.6 uses a fold state for each
boundary root, at which that root alone can be removed
from $N(b)$ by left multiplication. It shows that $B$
is the simple system of a finite reflection subgroup.
Proposition~5.1 extends the states by a common continuation
and reads their common finite parabolic component to write
$B$ as a translate of a spherical simple system.
Theorem~5.4 then concerns the cone alone. Neither this
argument nor the reflection test in Lemma~4.3 requires
closure of the path. In the preprint, minimality of a
closed input is used in Lemma~4.4 to ensure occurrence
of the whole boundary. We will ensure it separately for
each prescribed choice of steps.
\end{enumerate}
All three inputs apply to positive ordered weights.
Indeed the possible sums of simple classes at folds
form a finite set by the bound in
Section~\ref{sub:properties}. Preserve all comparisons
among them and the classes of the $w_J$ by
Lemma~\ref{lem:sign}. The available paths are unchanged
and exactly the same paths are maximal. This also gives
\eqref{eq:tang} for these weights.

\subsection{Two inputs on the geometric representation and words}
\label{sub:fininputs}

Write $\operatorname{Inv}(x)=N(x^{-1})$ for the inversions
in Section~\ref{sub:weight}. The prefix test is
\[
 x\text{ is a prefix of }z
 \quad\Longleftrightarrow\quad
 \operatorname{Inv}(x)\subseteq\operatorname{Inv}(z).
\]
Use \cite[Proposition~2.1]{HL} or count the separating
walls. In the geometric representation on the real
space $E$ write $E_0$ for the radical of its form.
For an irreducible infinite nonaffine system the form
on $E/E_0$ has signature $(p,q)$ with $p\ge2$ and $q\ge1$.
The image of $W$ there is Zariski dense in the orthogonal
group. We use the theorem of Benoist and de la Harpe
\cite{BdH} in the form of \cite[Theorem~5 and \S1]{Corn}.
Their group of isometries fixing the radical pointwise
maps onto the orthogonal group of the quotient, by
choosing a linear complement. The consequence used here
is that a polynomial in matrix entries vanishing on the
image of $W$ vanishes on that orthogonal group.

An element is \emph{fully commutative} if its reduced
expressions are connected by interchanges of commuting
letters. Equivalently, none has a full braid of length
at least three. By \cite[Proposition~1.1, Theorem~4.1
and the diagrams in \S4]{StemFC}, an irreducible system
has only finitely many such elements precisely for
$A_n,B_n,D_n,E_n,F_n,H_n$ and the finite dihedral
groups. Here the diagrams designated by $E,F,H$ also
have infinite members. The $E$ series extends the
long arm, and the $F$ and $H$ series are chains with
one edge marked $4$ in second position or $5$ in first
position, respectively. By the finite and affine
classification and the finite root counts
\cite[Chs.~2--4]{Humphreys}, the inclusion-minimal
infinite diagrams on this list are $E_9=\widetilde E_8$,
$F_5=\widetilde F_4$ and the chain $H_5$ with edge labels
$5,3,3,3$. The subscript in these three names counts
the vertices.

\subsection{Locations in the public notes}\label{sub:sources}
We distinguish the results used from \cite{TangSharp,TangAff,TangP}
from comparisons with the public notes \cite{TangNotes}.
Table~\ref{tab:notes} identifies the latter by round and file.
The arguments below supply the details needed from those comparisons.

\begin{table}[htbp]
\centering
\caption{Locations in \cite{TangNotes}. Round numbers link to the
archives. File names omit the extension \texttt{.md}. The two long
hexadecimal names are specified by their initial strings.}\label{tab:notes}
\scriptsize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}c p{.65\linewidth} l@{}}
\toprule
Round & File & Sections or parts\\
\midrule
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round1.zip}{1}
& \texttt{WALL\_\allowbreak{}SPECIALIZATION} & opening lemma\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round2.zip}{2}
& \texttt{MAIN\_\allowbreak{}PROOF} & C--E\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round2.zip}{2}
&
\texttt{FIXED\_\allowbreak{}TOP\_\allowbreak{}MASK\_\allowbreak{}PRINCIPAL\_\allowbreak{}CONES}
& 1--4, 6\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round2.zip}{2}
&
\texttt{LINEAR\_\allowbreak{}GATE\_\allowbreak{}BOUND\_\allowbreak{}AND\_\allowbreak{}HIGHEST\_\allowbreak{}RD}
& 4\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round2.zip}{2}
& \texttt{FIRST\_\allowbreak{}HIT\_\allowbreak{}REDUCTION} & 1--3\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round2.zip}{2}
& \texttt{FIRST\_\allowbreak{}HIT\_\allowbreak{}CRITICAL\_\allowbreak{}BRANCH} & 5\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round3.zip}{3}
& \texttt{SAT\_\allowbreak{}THEOREM\_\allowbreak{}INDEPENDENT\_\allowbreak{}AUDIT} &
2--5\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round3.zip}{3}
&
\texttt{HIGHEST\_\allowbreak{}SATURATION\_\allowbreak{}AND\_\allowbreak{}UNIT\_\allowbreak{}CHAIN}
& first and last parts\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round3.zip}{3}
&
\texttt{HIGHEST\_\allowbreak{}LAYER\_\allowbreak{}P1\_\allowbreak{}P15\_\allowbreak{}FROM\_\allowbreak{}SAT\_\allowbreak{}AND\_\allowbreak{}COMPONENT\_\allowbreak{}MINIMA}
& 1--7\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round4.zip}{4}
&
\texttt{ORDERED\_\allowbreak{}GROUP\_\allowbreak{}TRANSFER\_\allowbreak{}FROM\_\allowbreak{}INTEGER\_\allowbreak{}P1\_\allowbreak{}P15}
& 3--6\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round4.zip}{4}
& \texttt{00ed4bbfb61d06\ldots} & 1--5\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round4.zip}{4}
& \texttt{2d958a023fe6ff\ldots} & 2--4\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round4.zip}{4}
&
\texttt{FINITE\_\allowbreak{}CERTIFICATE\_\allowbreak{}PARAMETER\_\allowbreak{}SPECIALIZATION}
& 1--4\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round5.zip}{5}
&
\texttt{GENERAL\_\allowbreak{}P2\_\allowbreak{}E3\_\allowbreak{}P4\_\allowbreak{}REDUCTION}
& 3--7\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round5.zip}{5}
&
\texttt{general\_\allowbreak{}intrinsic\_\allowbreak{}multiplier\_\allowbreak{}valuation}
& 2, 2.1\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round5.zip}{5}
&
\texttt{general\_\allowbreak{}original\_\allowbreak{}trace\_\allowbreak{}spectral\_\allowbreak{}cut}
& 6.1\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round6.zip}{6}
& \texttt{FINAL\_\allowbreak{}REPORT\_\allowbreak{}zh} & 3--4\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round6.zip}{6}
& \texttt{strict\_\allowbreak{}lift\_\allowbreak{}quotient\_\allowbreak{}trace} &
2--4\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round6.zip}{6}
&
\texttt{FINITE\_\allowbreak{}JET\_\allowbreak{}HIGHER\_\allowbreak{}LAYER\_\allowbreak{}SURGERY}
& 5--6, 9\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round8.zip}{8}
& \texttt{p15\_\allowbreak{}mechanism} & 2--4.1\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round11.zip}{11}
&
\texttt{RAW\_\allowbreak{}ROW\_\allowbreak{}CAP\_\allowbreak{}CURRENT\_\allowbreak{}LAYER\_\allowbreak{}THEOREM}
& 1--3, 5, 8--14\\
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/download/rounds-1-18/Lusztig_P1_P15_round18.zip}{18}
& \texttt{main\_\allowbreak{}progress} & 1--6, 37.3\\
\bottomrule
\end{tabular}
\end{table}

\section{Reading a cell from one product}\label{sec:detect}

Write $[C_z]h$ for the $C_z$-coordinate of $h$ and $[v^b]$ for
extraction in the coefficient group. We use the convention
$\deg 0=-\infty$. The next observation replaces quantification over
all products in the definition of $\ba$ by a finite calculation
depending on the index. It is important here that the index may be
arbitrarily far from the identity.

The use of the diagonal product to single out a distinguished element
at positive parameters is already in \cite[round~4, ordered transfer,
\S\S3--6]{TangNotes}. Under P1 the nonzero constant term used here detects
precisely equality between the degree of the coefficient and $\Delta(z)$.
We work on a fixed zero set and specify which conditions are needed on
its integral points.
\begin{theorem}[Local determination]\label{th:local}
Assume the integral hypothesis of Section~\ref{sub:properties} on a
fixed zero set. For any ordered weight $L$ with this zero set put
\[
 D_L(w,z)=[v^0]\big(h^L_{w^{-1},w,z}\,\tau(C_z^L)\big).
\]
There is exactly one $z$ with $D_L(w,z)\ne0$. Denote it by $d_L(w)$.
Then
\begin{equation}\label{eq:detect}
 D_L(w,d_L(w))=1,\qquad
 \ba_L(w)=\deg h^L_{w^{-1},w,d_L(w)}
            =-\deg\tau(C_{d_L(w)}^L).
\end{equation}
The maximum defining $\ba_L(w)$ is attained. The left cells are
the fibres of $d_L$ and the right cells are the fibres of
$w\mapsto d_L(w^{-1})$. The two-sided cells are the equivalence
classes generated by these two partitions. All the properties in
Section~\ref{sub:properties} hold for $L$.
\end{theorem}

\begin{proof}
For an integral weight the product defining $D_L(w,z)$ has degree
at most zero. To contribute, $z$ must be distinguished and the
first factor must reach degree $\ba_L(z)$. The leading unit
identities leave just the distinguished element of the left cell
of $w$, with contribution $n_z^2=1$. This is the termwise form
of the trace calculation in \cite[\S14.5]{LusztigBook}.

Now fix $w$ and an ordered weight. All possible $z$ in the product
have length at most $2\ell(w)$. Lemma~\ref{lem:sign} transfers the
finite calculation just made, including trace degrees and leading
coefficients. Temporarily define $a_0(w)$ by the middle expression
in~\eqref{eq:detect}. Thus $d_L(w)$ and $a_0(w)$ are obtained by
finite tests, the latter as the value of an integral linear form.
For any additional $x,y$ include the comparison
$\deg h_{x,y,w}\le a_0(w)$ in the tests. It holds for the integral
realization and hence for $L$. The coefficient of $C_w$ in
$C_w C_{d_L(w)}$ reaches degree $a_0(w)$ by the same argument.
This proves $a_0(w)=\ba_L(w)$.

If $x\sim_L y$, use finite paths in both directions in the sign
test, together with the two products detecting $d_L(x),d_L(y)$.
This gives equality of the distinguished elements. Conversely,
the two products just used give
\[
 d_L(w)\leq_L w,\qquad w\leq_L d_L(w).
\]
This proves the assertion about left cells. Inversion proves the
right-handed assertion. The inequalities on $\ba$ along an arrow,
and the equal-level left and right equivalences, transfer by the
same finite tests. In a two-sided path returning to its start all
values are equal, so every arrow is reversible as a one-sided
comparison. This proves the two-sided assertion without a bound on
the length of a return path at an integral approximation.

The remaining trace and leading-coefficient identities involve
finitely many products at a time. Statements about the one-sided
cells in their support can now be tested by the distinguished
elements. For the commutation identity keep the two copies of the
parameter group separate and preserve all equalities and strict
inequalities among exponents in each copy. The required sums are
finite because each ordinary product is finite. Inversion
stability also follows from $w\sim_L d_L(w)=d_L(w)^{-1}\sim_R w^{-1}$.
\end{proof}

\begin{remark}\label{rem:point}
Under the hypothesis of Theorem~\ref{th:local}, for each
fixed finite list of indices finitely many linear forms determine their left and
right equivalences, even
when paths in the definition are allowed to leave every prescribed
ball. Explicitly one can work with products and basis expansions
through length twice the largest input length. This also determines the two-sided
relation generated \emph{inside} the list. A path through other
indices can still identify two such components.
\end{remark}

\begin{example}\label{ex:detect}
In the infinite dihedral group with $0<a=L(s)<L(t)=b$ one has
$C_{st}=C_sC_t$ and
\[
 C_{ts}C_{st}
   =(v^a+v^{-a})\big(C_{tst}+
                    (v^{b-a}+v^{a-b})C_t\big).
\]
The trace of $C_t$ is $v^{-b}$, and
$\tau(C_{tst})=v^{-2b-a}-v^{a-2b}$.
Hence $d_L(st)=t$ and $\ba_L(st)=b$. At $a=b>0$ the
coefficient inside the parentheses changes to $1$ and
$\tau(C_{tst})=v^{-3a}$. The same index $t$ is selected.
These products agree with \cite[\S\S7.5--7.6,13.10]{LusztigBook}.
\end{example}

For use with ordered positive weights, here is the extension
of these assertions. Theorem~\ref{th:local} depends
only on (H1)--(H4) at integral weights. It carries
\eqref{eq:factors} over by taking finite tests for the
detecting product and the displayed forms. The prefix
assertion is also finite for each $w$. In fact within the
prefixes of $w$ those with value $\ba_L(w)$ are precisely
the ones in its right cell by (H1). There is a unique
shortest such prefix and it ends in the indicated factor,
by testing the finite list of prefixes at an integral weight.
For two equivalent indices the shortest prefixes coincide,
by applying the test of Theorem~\ref{th:local} to the pair
and their prefixes together. The converse follows from the
prefix comparison. Thus right cells are determined by the
factor comparisons alone. Inversion and the join of the two
partitions give the two-sided assertion as well, since all
factor comparisons on the entire group come from the one
finite list. For the maximum one may include the second
row in both orientations regardless of the inequality.
When $L(s)\le L(t)$ its displayed value is at most $L(s)$
and is dominated by the singleton factor.

For the transfer of the parabolic assertion compare
\cite[round~4, ordered transfer, \S\S4--6, and round~5, reduction, \S7]{TangNotes}.
\begin{proposition}\label{prop:union}
At a fixed nonnegative ordered weight, the properties
{\rm(H1)--(H4)}, including existence of the maxima defining
$\ba$, pass to standard parabolic subgroups. They hold on a
Coxeter system of arbitrary rank if they hold on all its
finite-rank standard parabolic subgroups at the restricted
weight. In particular, to deduce the integral hypothesis on
a given zero set it suffices to have the positive integral
properties on the finite-rank standard parabolics of the
system $\widetilde W$ of Section~\ref{sub:zero}, at the
weights induced from that zero set.
\end{proposition}
\begin{proof}
We use the argument for P12 in
\cite[\S14.12]{LusztigBook}, with the two products in the
proof of Theorem~\ref{th:local}. If $w\in W_K$, then
$d=d_L(w)$ belongs to $W_K$ since it occurs in
$C_{w^{-1}}C_w$. The coefficient of $C_w$ in $C_wC_d$
reaches $\ba_L(w)$, so the parabolic maximum is already
the full one. The two products also give the equivalence
$w\sim_L d$ in $W_K$. Thus the one-sided partitions
restrict by intersection. The distinguished indices,
leading products and trace restrict, with their one-sided
support relations. These relations give also the required
two-sided support. A parabolic path comparing indices
of equal value has reversible one-sided steps by the
ambient assertion and restriction. Finally the coefficient
operators on a parabolic level are restrictions of the
corresponding ambient operators, so they commute as
required in {\rm(H4)}.

For the converse, the first assertion makes the value
and the detected distinguished index independent of the
finite-rank parabolic containing $w$. Any other product
can be tested in a larger such parabolic. This proves
maximality in the whole group. Any finite collection
of paths, product identities and coefficients is contained
in a single such parabolic, so all four properties pass to
the union. Now apply~\eqref{eq:zero}.
\end{proof}

\section{The trace and the filtration by degree}\label{sec:trace}

\subsection{Two degree inequalities}\label{sub:twobounds}

For the numerical statements the integral hypothesis can
be weakened considerably. Recall that P1 is $\ba\le\Delta$
and P4 is monotonicity of $\ba$ down the two-sided preorder.
At an ordered weight we use the following condition.
\begin{itemize}
\item[(T)] The maxima defining $\ba$ exist, P1 and P4 hold,
and the leading coefficients have cyclic symmetry
$\gamma_{x,y,z}=\gamma_{y,z,x}$ (P7).
\end{itemize}
The properties in Section~\ref{sub:properties} imply (T).
Indeed in the associative leading ring with its orthonormal
trace the coefficient is $\tau_J(t_xt_yt_z)$. Conversely,
under (T) a nonzero leading coefficient has all three
values equal, by cycling and P4. Its indices have the
cell relations in (H2) by \cite[\S14.8]{LusztigBook}.
Associativity follows at each value $e$ by taking degree
$2e$ in associativity modulo higher values. Put
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$. Taking degree
zero in the standard trace pairing gives
\begin{equation}\label{eq:weakorth}
          \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
Here only the leading coefficient at each output can
contribute, by P1. No uniqueness assertion for
distinguished elements is involved.

\begin{lemma}[A bound that determines the values]\label{lem:bound}
At an integral weight let $\alpha:W\to\Z$ be invariant
under inversion and weakly increasing down the two-sided
preorder. Suppose
\begin{equation}\label{eq:boundalpha}
        \deg h_{x,y,w}\le\alpha(w)\le\Delta(w)
                       \qquad(x,y,w\in W).
\end{equation}
Then $\alpha=\ba$ and {\rm(T)} holds. In particular P1
and P4 imply {\rm(T)} at integral weights.
\end{lemma}
\begin{proof}
For the case $\alpha=\ba$ the cyclic argument is
\cite[Lemmas~3.6--3.7]{XieComplete}, descending through
the degrees. We give it in a form which proves attainment
as well. The function is nonnegative by multiplication
by the identity. We can truncate it above at one more
than the global bound of Section~\ref{sub:properties}.
The truncated function still satisfies the hypotheses,
and equality with $\ba$ would exclude truncation.

For each value $e$ take the quotient by the canonical
span of $\alpha>e$. On the lattice with basis $t_x$ for
$\alpha(x)\le e$, let $\mu_e$ be the coefficient of
degree $e$ in the quotient product in canonical coordinates.
Its outputs belong to $V_e=\bigoplus_{\alpha(w)=e}\Z t_w$.
This product is associative by extraction of degree $2e$.
The involution is still given by inversion. Put
$\sigma_e(t_w)=[v^{-e}]\tau(C_w)$ on $V_e$.
Write products under $\mu_e$ by juxtaposition in this proof.

Suppose at all higher values the corresponding product
vanishes when one of the input values is smaller.
For $\alpha(x),\alpha(y)\le e$ with at least one equality,
\begin{equation}\label{eq:partialorth}
                  \sigma_e(t_x^*t_y)=\delta_{xy}.
\end{equation}
Indeed in $[v^0]\tau(C_x^*C_y)$ lower outputs cannot
occur by monotonicity and higher ones contribute zero by
the induction assumption and~\eqref{eq:boundalpha}.
This proves the formula, starting at the largest value.
For $\alpha(z)=e$ we have
\[
 [t_z](t_xt_y)=\sigma_e((t_xt_y)t_z^*)
                      =\sigma_e(t_x(t_yt_z^*)).
\]
If $\alpha(x)<e$, this is zero by~\eqref{eq:partialorth}.
Use inversion for the second input. For all three indices
at $e$ the same equality gives cyclic symmetry. Finally
$\sigma_e(t_z^*t_z)=1$, so a nonzero coefficient in
$t_z^*t_z$ gives by cyclic symmetry a product with nonzero
$t_z$-coefficient at degree $e$. This proves attainment
and completes the induction.
\end{proof}

Equivalently, at integral weights P1 and P4 together
amount to the inequalities
\begin{equation}\label{eq:chaintrace}
      \deg h_{x,y,w}\le\Delta(z)\qquad(z\le_{LR} w).
\end{equation}
For necessity and the passage of each finite obstruction to positive
integral parameters compare \cite[round~4, finite certificates,
\S\S1--4]{TangNotes}.
For the converse take
$\alpha(z)=\max_{w\ge_{LR} z}\ba(w)$. Boundedness gives
the maximum, and inversion preserves the inequalities.
These tests use ordinary coefficients and finite preorder
paths. No value of $\ba$ has to be known to exhibit a
violation.

\begin{lemma}\label{lem:weaksigns}
At a weight satisfying {\rm(T)} the integers $D_L(w,z)$
of Theorem~\ref{th:local} sum to one over $z$. For
\emph{any} nonzero term,
\[
       \ba_L(w)=\deg h_{w^{-1},w,z}=-\deg\tau(C_z).
\]
If every finite list of signs at $L$ can be realized at
weights satisfying {\rm(T)}, then $L$ satisfies {\rm(T)}.
\end{lemma}
\begin{proof}
Use~\eqref{eq:weakorth}, P1 and cyclic symmetry for the
first two assertions. For the third, at each given $w$
use finite tests for all the terms, with $\ell(z)\le2\ell(w)$.
Their sum transfers, and any nonzero term gives a candidate
value. Cyclic symmetry at a realizing weight gives a
product with output $w$ attaining that value. Include
that product in the tests, so attainment transfers too.
For every other input pair include its product to get the
upper bound. P1, P4 on a given finite path and P7 each
involve only finitely many more tests. This proves the
claim as in Theorem~\ref{th:local}, without choosing a
unique distinguished element.
\end{proof}

\subsection{A trace bound for a constant ideal}\label{sub:trace}
Let $M=\bigoplus_{w\in W}\Z c_w$ be the coordinate lattice,
where $c_w$ denotes the coordinate vector of $C_w$. For $E\subset W$
let $M[E]$ have the indicated basis and let $p_E$ denote coordinate
projection. For a weight $L$ put $M_L^{\ge b}=M[\ba_L\ge b]$, and
use analogous notation for $>,=$. The parameter ring is $A_L$.
A submodule $U\subseteq M$ is a constant left ideal if $A_L U$ is
a left ideal of $\HH_L$. Equivalently $U$ is stable under every
operator $[v^g](C_x\,\cdot\,)$ on $M$. These operators take
coefficients in the canonical coordinates. We use the analogous
terminology on the right, as in \cite[\S3]{ZFinite}.

\begin{proposition}\label{prop:intrinsic}
Suppose {\rm(T)} holds at $L$.
Then $M_L^{\ge b}$ is the largest constant left ideal on which
$\deg\tau\le-b$. It is also the largest constant right ideal with
this property. If in addition $J[e]^2=J[e]$ over $\Z$ for each level and the
set of values of $\ba_L$ is finite, then
\begin{equation}\label{eq:prodspan}
 M_L^{\ge b}
 =\sum_{x,y\in W,\ g\ge b}\Z\,[v^g](C_x C_y).
\end{equation}
\end{proposition}
\begin{proof}
The degree filtration is by two-sided ideals and has the trace
bound by hypothesis. For $u=\sum u_yc_y$ and $e=\ba_L(z)$ we have
\begin{equation}\label{eq:recover}
 [v^{-e}]\tau\big([v^e](C_{z^{-1}}u)\big)=u_z .
\end{equation}
Indeed an output index of value less than $e$ does not occur.
An index of larger value has trace degree strictly less than
$-e$. At value $e$ the left side is the trace of
$t_{z^{-1}}\sum_{\ba_L(y)=e}u_y t_y$ in the leading ring.
This proves the identity, hence the maximality assertion by
testing all $e<b$. Inversion gives the other assertion.

Every generator on the right of~\eqref{eq:prodspan} belongs to
the left side. For $e=\ba_L(z)\ge b$ write $t_z$ as a
finite integral linear combination of products $t_x t_y$ on
its level. Take the same combination of the degree-$e$
coefficients of $C_x C_y$. This gives $c_z$ plus terms
at strictly larger values. Descending through the
finite list proves the other inclusion. This argument needs no
finiteness of the number of cells at a level. In particular P2
suffices for product generation by Corollary~\ref{cor:fourinputs}.
\end{proof}

\subsection{Retaining the variables killed by specialization}\label{sub:retain}

The next comparison takes place before any monomial is set to one.
Let $\Lambda'$ be a free abelian group of finite rank and
$\chi:\Lambda'\to\Gamma$ a homomorphism to an ordered group.
Let $Y,Z$ be two total orders on $\Lambda'$ for which $\chi$
is weakly increasing. Use the same simple weights in $\Lambda'$
in both algebras. They have the same standard basis over
$A=\Z[\Lambda']$. Write $B=\Z[\ker\chi]$. A coefficient of primary
degree $e$ means the sum of all monomials projecting to $e$.
After removal of one fixed monomial of that degree it belongs
to $B$. We denote extraction of the homogeneous part by $P_e$.
The operation $P_e$ itself retains the monomials with their exponents.
For $h=\sum_z r_z C_z$ in any of these canonical bases we use
\[
 P_e(h)=\sum_z P_e(r_z) C_z,\qquad
 P_0\tau(P_e(h))=\sum_z P_e(r_z)P_{-e}(\tau(C_z)).
\]
Thus the pairing of the two homogeneous parts takes values in $B$.

\begin{theorem}[Comparison before specialization]\label{th:relative}
Assume {\rm(T)} for $Y,Z$.
For every $b\in\Gamma$ we have an equality of $B$-lattices
in the common Hecke algebra given by
\begin{equation}\label{eq:relative}
 \bigoplus_{\chi(\ba_Y(w))\ge b}B C^Y_w
       =\bigoplus_{\chi(\ba_Z(w))\ge b}B C^Z_w .
\end{equation}
In particular $\chi(\ba_Y(w))=\chi(\ba_Z(w))$. The assertion
uses no cell hypotheses at the primary weight.
\end{theorem}
\begin{proof}
Each basis is triangular in the standard basis with primary
degrees at most zero. The transition and its inverse have the
same bound, and are bar invariant. Thus their entries belong to
$B$. Call the left side $U$. It has primary trace degree at most
$-b$. Its $A$-span is an ideal. For $u\in U$, take a left
product $C^Z_xu$, extract the primary part of degree $e$ in
$Z$-canonical coordinates and divide by a monomial of primary
degree $e$. The result belongs to $U$, since the change of
coordinates has entries in $B$. Consequently for $e<b$,
\begin{equation}\label{eq:primaryvanish}
       P_0\tau\big(P_e(C_x^Z u)\big)=0 .
\end{equation}
The monomial division was used only to obtain membership in $U$.
Before division the trace has primary degree at most $e-b<0$,
which explains extraction at total degree zero.

Write $u=\sum_y u_y C_y^Z$ with $u_y\in B$. For nonzero $u$
let $e$ be the least $\chi(\ba_Z(y))$ with $u_y\ne0$.
Suppose $e<b$. Among the terms at that primary level
choose $z$ with $\deg_Z u_z$ maximal,
and call the maximum $m$. Use $x=z^{-1}$ in
\eqref{eq:primaryvanish}. Only outputs of primary value $e$
can contribute, by the two degree bounds. If an input $y$
has higher primary value it cannot give such an output.
All remaining coefficients have degree at most $m$.
The coefficient at exponent $m$ in~\eqref{eq:primaryvanish}
is then the leading coefficient of $u_z$. Indeed a term of
that exponent requires both the product and trace bounds in
the full $Z$-order to be equalities. The leading trace identity
gives $\delta_{zy}$, and the contributing product exponent for
$y=z$ projects to $e$. This contradiction proves containment.
Interchanging $Y,Z$ proves equality, and comparison of triangular
leading indices proves the last assertion.
\end{proof}

\subsection{Specialization}\label{sub:spec}
For a weak specialization $Y\to X$ with group map $\psi$ write
$b_w=\spc(C_w^Y)$ in the canonical coordinates at $X$, and
$B_I=\bigoplus_{w\in I}\Z b_w$. By~\eqref{eq:trans} the map
$p_I:B_I\to M[I]$ is an isomorphism for every $I$. Its inverse
has finite columns by induction in lower Bruhat intervals.

Let $Y'$ have the same simple weights in the same lattice
as $Y$, with the order on $\ker\psi$ reversed and the
order of the quotient unchanged. Thus $Y'$ is another
refinement of $X$, possibly with negative simple values.
Signs can be changed as in Section~\ref{sub:weight}.
The statements on degrees and cyclic symmetry are
unchanged by the sign character.

For a separated character cut in finite type $B$ see
\cite[round~8, \texttt{p15\_mechanism.md}, \S4.1, (4.5)]{TangNotes}.
There the defining ideal of a free two-parameter quotient specializes
to the corresponding ideal at the wall. Here we compare degree cuts
in finite rank by reversing the order in the kernel.
\begin{theorem}[Exact specialization of the degree filtration]\label{th:height}
Suppose {\rm(T)} holds at $Y,Y'$. Then it holds at $X$,
and for every $w$ and $b\in\Gamma_X$ one has
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge b}=\bigoplus_{\psi(\ba_Y(w))\ge b}\Z b_w .
\end{equation}
The second formula also holds with $>$ in place of $\ge$.
In particular the integral hypothesis on the zero set of
$Y$ alone suffices for these conclusions.
\end{theorem}
\begin{proof}
Put $\alpha(w)=\psi(\ba_Y(w))$. Theorem~\ref{th:relative}
gives the same function using $Y'$. It also identifies
the two lattices for each cut $I=\{\alpha\ge b\}$ over
$B=\Z[\ker\psi]$, and likewise for strict cuts by unions.

\smallskip
\noindent\emph{Standard coordinates of primary degree zero.}
In either basis take $P_0$ in the standard coordinates.
The images of the cut lattices agree in
$\bigoplus_{x\in W} B T_x$. Each image basis is
unitriangular in its leading indices $w\in I$. For each
$w\in I$ eliminate all its lower terms indexed by $I$.
The resulting vector is unique, since projection onto the
$I$-coordinates is an isomorphism on the image. In the
$Y$ calculation all remaining corrections have strictly
negative exponents in the order of the kernel. In the
$Y'$ calculation they have strictly positive exponents in
that same order. Thus there are no corrections at all.
We have proved
\begin{equation}\label{eq:zerocut}
   \bigoplus_{w\in I}B P_0(C^Y_w)
                   =\bigoplus_{w\in I}B T_w .
\end{equation}
The matrix on specializing $C_w^Y$ to the $X$-canonical
coordinates is exactly the augmentation of this primary
degree zero matrix on the full index set, by
\eqref{eq:trans} and strict negativity at $X$.
It follows that $B_I=M[I]$.

The specialized cuts are two-sided ideals after scalar
extension. Hence $\alpha$ is monotone at $X$. The trace
on the cut has degree at most $-b$, by specialization.
Each coefficient of exponent $g$ of a product in the
$b$-basis lies in $B_{\{\alpha\ge g\}}$ by the degree
bound at $Y$. The basis change being constant, the same
holds in the $X$-canonical basis. Thus~\eqref{eq:boundalpha}
holds at $X$. This proves the theorem for integral $X$
by Lemma~\ref{lem:bound}.

\smallskip
\noindent\emph{The norm at an arbitrary primary value.}
For ordered $X$ define $V_e,\mu_e,\sigma_e$ from $\alpha$
as in the proof of Lemma~\ref{lem:bound}. These definitions
require only~\eqref{eq:boundalpha} and monotonicity.
We first prove
\begin{equation}\label{eq:givenlevel}
      \sigma_e(\mu_e(t_x^*,t_y))=\delta_{xy}
                       \qquad(\alpha(x)=\alpha(y)=e).
\end{equation}
Work over $B$ on the common cut of Theorem~\ref{th:relative}
modulo the strict cut, with bases $c_w^Y,c_w^{Y'}$ given
by the two canonical bases at $\alpha(w)=e$.
On this quotient the map taking standard coordinates of
primary degree zero, then retaining just the indices of
value $e$, is an isomorphism by~\eqref{eq:zerocut}. Denote
the inverse images of the standard coordinate vectors by
$o_w$. In the $Y$-basis they are unitriangular with strictly
negative lower coefficients in the kernel order. In the
$Y'$-basis the lower coefficients are strictly positive
in that order.

Using representatives in the common weak cut, define
a $B$-valued pairing on the quotient by
\[
           (u,v)\longmapsto P_0\tau\big(P_e(u^*v)\big).
\]
The inner extraction uses $Y$-canonical coordinates,
equivalently $Y'$-canonical coordinates by the transition
over $B$. A change by a term from the strict cut changes
the inner result only in that cut after a monomial shift,
and the trace extraction then vanishes. In the $Y$-basis
the pairing has matrix equal to the identity plus strictly
negative kernel powers. Indeed in each summand the product
and trace bounds at the output add to zero and equality
is governed by~\eqref{eq:weakorth}. All its nonzero
leading contributions have primary value $e$ by P7 and P4.
The same estimate holds in the $o$-basis. The $Y'$-calculation
gives the identity plus strictly positive powers in the
$o$-basis. Thus the pairing there is exactly the identity.
At augmentation $o_w$ gives $t_w$ in $V_e$ by the first
part of the proof, and the pairing gives the left side
of~\eqref{eq:givenlevel}. This proves the formula.

\smallskip
\noindent\emph{Excluding higher outputs.}
We cannot assume descending induction through the primary
values. For a fixed $x$ consider those $e>\alpha(x)$
for which multiplication by $t_x$ or $t_x^*$ on either side
in $\mu_e$ is nonzero. This set is finite. In fact, if
$t_x t_y\ne0$ at $e$, then
\[
 0<\|t_x t_y\|^2=\sigma_e(t_y^*(t_x^* t_x)t_y),
\]
by~\eqref{eq:givenlevel} since the product belongs to $V_e$.
Thus $t_x^* t_x\ne0$ there. In all other cases we similarly
get $t_x^*t_x\ne0$ or $t_x t_x^*\ne0$. The outputs of
the two original products at $X$ supply only finitely
many such values.

If the set is nonempty take its largest $e$. For
$\alpha(z)=e$, the constant term of $\tau(C_x^* C_z)$
now gives $\sigma_e(t_x^*t_z)=0$. Indeed lower outputs
are excluded by monotonicity, and a higher contribution
at $f$ would require a nonzero product in $\mu_f$ by
\eqref{eq:boundalpha}. The same vanishing holds with
$t_x$ in place of $t_x^*$. For $p=t_x^*t_x\in V_e$
we obtain
\[
             \|p\|^2=\sigma_e(t_x^*(t_xp))=0 .
\]
Likewise $t_x t_x^*=0$, a contradiction. This excludes
all products with a lower input. Now cyclic symmetry
and attainment at every index follow from
\eqref{eq:givenlevel} exactly as in Lemma~\ref{lem:bound}.
The final assertion follows from Theorem~\ref{th:local}
since $Y,Y'$ have the same zero set.
\end{proof}

\begin{example}\label{ex:nonlinear}
Even on a single ray of walls one must distinguish the two
coordinates in a lift. Let $m_{st}=2k\ge4$ and $Y(t)=(a,1)$,
$Y(s)=(a,0)$ with $a>0$. The three alternating words $t$,
$st$ and $tst\cdots t$ of lengths $1,2,2k-1$ have values
$(a,1),(a,1),(a,k)$, respectively, by the dihedral formula of
Section~\ref{sub:markers}. They all have value $a$ after projection,
while the longest element has value $2ka$. At $a=0$ the analogous
lift with weights $(0,1)$ and $(0,0)$ instead puts every index
in primary degree zero.
\end{example}

\subsection{Tests on a dense set of directions}\label{sub:dense}

An integral direction is a ray through a nonzero integral
weight in the real parameter space. Density refers to the
ordinary topology after normalizing the sum of the positive
coordinates to one. For the trivial Coxeter group the
following assertions are immediate without a density test.

\begin{theorem}[Density for P1 and P4]\label{th:dense}
The following are equivalent for a finite-rank Coxeter
system.
\begin{enumerate}
\item On a dense set of strictly positive integral directions
the inequalities~\eqref{eq:chaintrace} hold.
\item P1 and P4 hold on a dense set of strictly positive
integral directions.
\item Every ordered weight satisfies {\rm(T)}, including at
zero coordinates. The identities~\eqref{eq:height} hold for
every weak specialization.
\end{enumerate}
Under these conditions the value at every element of
every standard parabolic is the same as in the ambient
group. Conditions {\rm(1)} and {\rm(2)} can also be imposed
in a coordinate face to obtain {\rm(3)} on that face
and its boundary, with sign changes in the remaining
coordinates allowed.
\end{theorem}
\begin{proof}
The first two tests are equivalent by Lemma~\ref{lem:bound}
and the observation following it. By a sign change, (T)
then holds on dense sets of integral directions in all
open orthants. Any injective ordered weight on $\Lambda$
satisfies (T) by Lemma~\ref{lem:weaksigns}. Indeed each
of its finite sign tests, omitting identically zero forms
and including the simple signs, specifies a nonempty open
cone by Lemma~\ref{lem:sign}. Scaling a realizing integral
weight does not affect any test or property.

For an arbitrary weight $X$ lift it lexicographically
by a weight injective on $\Lambda$. Both the lift and
its reversal on the kernel are injective. Apply
Theorem~\ref{th:height}. Once (T) is known everywhere,
a second application gives the specialization assertion.
The converse is immediate. To work in a coordinate
face simply kill the fixed zero coordinates in
$\Lambda$ throughout.

For $w\in W_K$ choose a nonzero term of
Lemma~\ref{lem:weaksigns}. Its index $z$ belongs to $W_K$.
Cyclic symmetry gives a product with inputs $w,z^{-1}$ and
output $w$ at degree $\ba(w)$. The canonical bases
restrict, so the same degree is attained in the parabolic.
This is the argument for P12 in
\cite[\S14.12]{LusztigBook} with existence in place of
uniqueness.
\end{proof}

\begin{example}\label{ex:dense}
With two independent simple weights $a,b$ it suffices
in Theorem~\ref{th:dense} to prove the inequalities for
coprime positive integers $a,b$ with $a+b$ prime. For
each prime $p$ the fractions $a/p$, $1\le a<p$, are
the interior grid points in the normalized interval.
Their union is dense. This test leaves out, for instance,
the whole direction $b=3a$ and both endpoints.
\end{example}

We record how much more is needed for the partitions.
On each level the multiplication graph of $J$ on the
left joins $y$ and $z$ if $t_xt_y$ has a nonzero
$t_z$-coefficient for some $x$. Use the analogous graph
on the right.

The multiplication graph also appears in \cite[round~3, highest layer,
\S6]{TangNotes}, where the algebra in the general argument is spanned
by its products. Here commutation with right multiplication and the
trace pairing separate components without a product-generation hypothesis.
\begin{proposition}\label{prop:multgraph}
At a weight satisfying {\rm(T)} and P15$'$, the connected components of the left and
right multiplication graphs are precisely
the corresponding cells. More precisely, on each level a left
arrow $y\to z$, meaning $h_{x,y,z}\ne0$ for some $x$, exists
if and only if there is a leading left edge $y\to z$.
The analogous assertion holds on the right. A comparison
at equal value implies equivalence on the given side,
including the two-sided case. No assertion about a unit
or distinguished idempotents is needed.
\end{proposition}
\begin{proof}
By cyclic symmetry every edge is reversible by a leading
coefficient, as in \cite[\S14.8]{LusztigBook}. Compare
\cite[Remark~2.13]{Giso} and the use of the unit in
\cite[\S10]{TangP}. For $y,z$ on a level with no leading left edge $y\to z$, one has $t_y t_z^*=0$.
Indeed every coefficient is the trace of $t_x t_y t_z^*$
for some $x$, hence a coefficient of $t_z$ in $t_x t_y$.
If $P$ is any left coefficient operator on the level,
then $P(t_y)t_z^*=P(t_y t_z^*)=0$ by P15$^{\prime}$. Taking the
leading trace gives $[t_z]P(t_y)=0$. Thus every ordinary left arrow within that level is a
leading edge. A leading edge is itself an ordinary arrow.
This proves the left assertion by P4. Use inversion
and take the join on the level for the others.
\end{proof}

For reductions from the full list at positive integral parameters
compare \cite[round~5, reduction, \S\S3--7, and round~6, final report,
\S\S3--4]{TangNotes}. Here we start with {\rm(T)} and separate the use
of P2 for local units from that of P15$^{\prime}$ for cells.
\begin{corollary}\label{cor:fourinputs}
At any weight satisfying {\rm(T)}, properties
{\rm(H1)--(H4)} are equivalent to P2 and P15 together, or equivalently to P2 and P15$'$ together.
Already under {\rm(T)} and P2 the leading ring has local
units. This means that on any finite list of elements
one idempotent acts as an identity on both sides.
\end{corollary}
\begin{proof}
By P2 and cyclic symmetry, right multiplication by $t_d$
for a distinguished $d$ is diagonal. Its adjoint for
\eqref{eq:weakorth} is right multiplication by
$t_{d^{-1}}$. These operators are equal, so $d=d^{-1}$.
Indeed the right regular action is faithful, since an
element $u$ with $u^*u=0$ vanishes. Now $t_d^2=c t_d$,
where $c n_d=1$ by the same norm identity. It follows
that $c=n_d=\pm1$.

The diagonal of right multiplication by $n_dt_d$ is
constant on each left multiplication component, by
associativity. It equals one on the component of $d$.
It vanishes on all other components, since
$t_y t_d\ne0$ implies that $t_y^*t_y$ has a $t_d$-term,
by cyclic symmetry and diagonality. Two distinguished
indices cannot select the same component by faithfulness.
Each component has such an index by
Lemma~\ref{lem:weaksigns}. Summing finitely many of the
selectors, including those for the inverses of the given
indices, gives the local units.

Under P15$'$, a left coefficient operator $P$ satisfies
$P(xy)=P(x)y$ on a level. Inversion gives $Q(xy)=xQ(y)$
for each right coefficient operator $Q$. Thus
\[
           PQ(xy)=P(x)Q(y)=QP(xy).
\]
Every element of the level is a product by the local unit
property, so (H4) follows. Even rational generation by
products would suffice here, since the integral level is
torsion-free. Conversely take a leading coefficient in (H4). This gives the comparison with
\cite[Lemma~4.7]{Giso} without a global identity.
Under P15 apply
Proposition~\ref{prop:multgraph} to identify the
components with cells. This proves the required
properties. Conversely (H3) and cyclic symmetry give P2,
and (H4) is P15. Compare the implications using P3
in \cite[\S\S14.5--14.13]{LusztigBook}.
\end{proof}

\subsection{The least operator degree of a lift}\label{sub:torlift}

For the multiplier degree and its adjoint identity compare
\cite[round~5, multiplier valuation, \S2, and original trace, \S6.1]{TangNotes}.
Lifts in \cite[round~6, strict lift, \S\S2--4, and higher layers,
\S\S5--6, 9]{TangNotes} keep a specified quotient element under further
hypotheses on higher levels.
For positive integral weights the finite lifts of canonical elements
by corrections at higher values already occur in
\cite[round~18, \texttt{main\_progress.md}, 14 November,
15:10 UTC, \S\S1--6 and 18:30 UTC, \S37.3]{TangNotes}, including an integral version.
That construction uses the higher ideals, the support of leading
multiplication and self-adjoint two-sided units on finite sets.
For a finite $*$-stable set with common right unit $u$, the element
$u+u^*-uu^*$ is such a unit. In the range of those hypotheses,
existence for prescribed residues also follows by dropping strictly
negative terms on the higher levels and combining the individual
lifts. Below we give a proof by powers of section operators.
In Section~\ref{sub:opfinite} this proof will yield support estimates.

In one-variable degree calculations at integral weights we may extend
scalars from $\Z[\Gamma_L]$ to $\Z[v,v^{-1}]$ and, when needed, to
$\Q[v,v^{-1}]$. This allows all integral powers of $v$, even for a
nonprimitive weight, without changing the degrees of existing entries.
Fix a nonnegative integral weight. For a Laurent polynomial
element $x$ of finite support with rational coefficients
write $\deg x$ for its largest standard coefficient degree,
and put
\begin{equation}\label{eq:opdef}
    \mu(x)=\max_{y\in W}\deg(x T_y).
\end{equation}
Both degrees are $-\infty$ at zero. We also use square
matrices of any fixed finite size, taking the largest
degree among the entries and combining the involution
with transposition. The operator is then left multiplication
on columns, or on matrices with the same result.
Write $B_0(L)=\max_{u,y}\deg(T_uT_y)$, which is finite by
\cite[Theorems~1.3--1.5]{CHbound} as recalled in Section~\ref{sub:properties}.
By the standard product bound and triangularity,
\begin{equation}\label{eq:opineq}
       \deg x\le\mu(x)\le\deg x+B_0(L).
\end{equation}
In both definitions one can use the canonical basis
instead. At degree $\mu(x)$ the two operator matrices
have identical coefficients, since the changes and
their inverses are the identity modulo strictly
negative powers.

We first record two facts about this degree. Left
multiplication by $x^*$ is the transpose of that by
$x$ in the standard basis, by the standard trace
pairing. In particular $\mu(x^*)=\mu(x)$ and
\begin{equation}\label{eq:opstar}
     \mu(x^*x)=2\mu(x),\qquad \mu(h^m)=m\mu(h)
            \quad(h^*=h,\ m\ge1).
\end{equation}
Indeed the leading matrix $P$ of a nonzero multiplier
has $P^{\rm tr}P\ne0$ by a diagonal entry. For a
symmetric $P$ the same argument applies to successive
squares, ruling out nilpotence. All compositions use
column finite matrices.

Suppose now that {\rm(T)} holds. Use the canonical
section of value $b$ from Section~\ref{sub:properties},
and write $M_b(x)$ for the left action of $x$ on it.
Then
\begin{equation}\label{eq:opmax}
                  \mu(x)=\max_b\deg M_b(x).
\end{equation}
For self-adjoint $x$ the leading matrix is symmetric
also in canonical coordinates. By P4 it is triangular
in blocks of increasing value, hence block diagonal.
For arbitrary $x$ use the self-adjoint matrix with
off-diagonal entries $x,x^*$ and zero diagonal.
Equivalently the two leading matrices for $x,x^*$
are transposes, and both are triangular in the same
direction.

Identify the constant vectors of the section with
$J_b^\Q=\Q\otimes J[b]$. For $u=\sum_z u_z t_z$
in the section write
\[
    \widehat u=\sum_z u_z C_z,\qquad L_u(y)=u y
                         \quad(y\in J_b^\Q),
\]
where $L_u$ uses leading multiplication. This
representation is faithful by~\eqref{eq:weakorth},
and $L_u$ has adjoint $L_{u^*}$. These assertions
extend to matrices, using the sum of the diagonal
traces. We have
\begin{equation}\label{eq:tororder}
 \deg M_b(C_z)\le b,\qquad
 [v^b]M_b(C_z)=
 \begin{cases}L_{t_z}&\ba(z)=b,\\0&\ba(z)\ne b.\end{cases}
\end{equation}
For $\ba(z)>b$ the entire matrix vanishes by P4.
For $\ba(z)<b$ the strict bound follows by cyclic
symmetry and P4.

\begin{theorem}[Minimum operator degree]\label{th:opminimum}
Assume P1 and P4, and suppose each rational leading
ring is right $s$-unital. For a nonzero finitely
supported family of rational numbers $c_w$,
\begin{equation}\label{eq:opminimum}
 \min_{\deg(x-\sum_w c_w T_w)<0}\mu(x)
                    =\max_{c_w\ne0}\ba(w).
\end{equation}
More generally let $e\ge0$ be an integer. If
$\deg x\le0$ and every degree-zero term of $x$
has value at most $e$, one can attain $\mu(x')\le e$
by a change
\begin{equation}\label{eq:opcorrect}
 x'=x+\sum_{\ba(z)>e}q_z C_z,\qquad
           \deg q_z<0 .
\end{equation}
The change can preserve self-adjointness. The same
statements hold over the integers when the leading
rings have integral local units, in particular under
P2. No coefficient commutation at independent
parameters is assumed.
\end{theorem}

\begin{proof}
We have {\rm(T)} by Lemma~\ref{lem:bound}. If
$e$ is the maximum on the right of~\eqref{eq:opminimum},
then the degree $e$ part of $M_e(x)$ is left
multiplication by the nonzero vector consisting
of the terms of value $e$, by~\eqref{eq:tororder}.
Faithfulness gives the lower bound.

For the change it suffices to take a self-adjoint
matrix, using the off-diagonal construction and
extracting the upper right entry at the end.
A right unit on a finite set in a matrix ring is
obtained by placing a common right unit for all entries
in each diagonal position. Start with $h=v^{-e}x$. We seek
$\mu(h)\le0$. By~\eqref{eq:tororder} the bounds
$\deg M_c(h)\le c-e$ hold at all $c\le e$.
Treat the finitely many values $b>e$ in increasing
order, maintaining $\deg h\le-e$ and leaving its
degree $-e$ terms unchanged.

Suppose $\deg M_c(h)\le0$ has been achieved for
$c<b$. For every $m\ge1$ the canonical coefficients
of $h^m$ on those levels have degree at most $-e$.
Indeed, induct on $c<b$. Terms of lower levels in
$M_c(h^m)$ have degree strictly less than $c-e$
by~\eqref{eq:tororder} and induction, and higher
levels do not act. The operator degree is at most
$m\min(0,c-e)\le c-e$. A largest coefficient
degree greater than $-e$ at $c$ would contradict
this by faithfulness of the leading multiplication.

If $a=\deg M_b(h)>0$ put $P=[v^a]M_b(h)$.
The degree $-e$ terms of $h$ have values at most $e$,
so~\eqref{eq:tororder} gives
\begin{equation}\label{eq:torstrict}
                          0<a<b-e .
\end{equation}
Taking degree $a+b$ in associativity on the level
gives, for vectors or matrices $u,u'$ over $J_b^\Q$,
\begin{equation}\label{eq:tormultiplier}
     P(u u')=P(u)u',\qquad
                     (P u)^*u'=u^* P(u').
\end{equation}
For the latter identity take the product
$(h\widehat u)^*\widehat{u'}=\widehat u^*h\widehat{u'}$
modulo strictly higher levels. Applying the leading
trace gives symmetry of $P$ for the ordinary positive
definite inner product.

Choose any integer $m$ with $ma\ge b-e$. In $M_b(h^m)$
the lower contributions have degree strictly less than
$b-e$. The largest scalar degree on level $b$ itself
is at most $ma-b$ by the same faithfulness argument.
Consequently
\[
         P^m=L_j,\qquad
     j=\sum_{\ba(z)=b}[v^{ma-b}][C_z]h^m\,t_z.
\]
This is a finite vector, or a matrix of finite vectors.
Choose $g$ with $j g=j$. Then $P^m(1-L_g)=0$.
For a symmetric operator $\ker P^m=\ker P$,
by comparison with the next power of two and
successive squared norms. Thus
\[
                    P=P L_g=L_{P(g)}
\]
by~\eqref{eq:tormultiplier}. Faithfulness and the
adjoint identity give $P(g)^*=P(g)$. Replace
\begin{equation}\label{eq:torchange}
                   h\quad\text{by}\quad
                   h-v^{a-b}\widehat{P(g)} .
\end{equation}
The change has degree below $-e$ and leaves all
earlier actions unchanged. It strictly lowers the
operator degree at $b$, so finitely many changes
suffice by integrality of the exponents. At the end
use~\eqref{eq:opmax} and multiply by $v^e$. If the
input and the right units are integral, so is every
change.
\end{proof}

\begin{example}\label{ex:opcorrect}
In $I_2(4)$ at weight one write $d=stst$.
The three values are $0,1,4$. In the section at four
the standard generators both act by $v$, and $C_d$
acts by $v^4+2v^2+2+2v^{-2}+v^{-4}$, from the formula
for the longest element. Hence
\[
 \mu(T_{st})=2,\qquad
 \mu(T_{st}-v^{-2}C_d)=1,\qquad
 \mu(T_{st}-T_{ts})=1 .
\]
Indeed the last two actions at four have degrees
zero and $-\infty$, respectively, and their degree-one
actions at one are nonzero by~\eqref{eq:tororder}.
The difference illustrates cancellation in a multiplier
with two prescribed terms.
\end{example}

\begin{corollary}\label{cor:torcount}
At a nonnegative integral weight satisfying P1, P2 and P4,
\[
                    |\ba_L(W)|\le c_{\rm tor}(W).
\]
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:bound} we have {\rm(T)}. By
Corollary~\ref{cor:fourinputs} each leading ring has integral local
units. For comparison with powers of bounded lifts
see the product estimate of \cite[round~18, 15:10 UTC, \S5]{TangNotes}.
We use the integral lift together with a congruence of degrees in
positive characteristic.

For each value $e$ choose a distinguished element $d$ on that
level as in the proof of that corollary. Put $f=n_dt_d$.
By the integral assertion of
Theorem~\ref{th:opminimum} there is an element
\[
 x_e=v^{-e}\Big(n_d C_d+\sum_{\ba(z)>e} q_z C_z\Big),
 \qquad \deg q_z<0,\qquad \mu(x_e)\le0 .
\]
Every positive power of $x_e$ has degree at most $-e$ and is supported
on levels at least $e$, by the operator bound and P4. On level $e$
the coefficient at degree $-e$ of the $r$th power represents $f^r=f$.
Indeed, multiply successively by $x_e$. Only pairs of terms on the
level $e$ at degree $-e$ can contribute there, and multiplication
at degree $e$ on that section is leading multiplication.
By P1, terms on higher levels contribute to the trace only below
degree $-2e$. Hence
\[
 \tau(x_e^r)=v^{-2e}+\text{terms of degree less than }-2e
 \qquad(r\ge1),
\]
since $n_d^2=1$.

Choose a prime $p>2B_0(L)$ and put $K=\mathbb F_p(v)$.
By \cite[Lemmas~3.1 and~7.2]{ZCoc}, the image of
$x\mapsto\tau(x^p)$ over $K$ lies in the $K^p$-span of the
$\tau(T_u^p)$ for one minimum-length representative of each
finite-order class. The degrees $-2e$ are pairwise distinct
modulo $p$, so the $\tau(x_e^p)$ are linearly independent over
$K^p$. Indeed $0\le e\le B_0(L)$, multiplication by a
nonzero $p$th power changes the degree by a multiple of $p$, and a
unique highest term cannot cancel.

\end{proof}
For an explicit bound, let $\mathcal F$ consist of the maximal
spherical subsets of $S$ and let $k(W_J)$ be the number of ordinary
conjugacy classes of $W_J$. Then
\[
 c_{\rm tor}(W)\le 1+\sum_{J\in\mathcal F}\big(k(W_J)-1\big).
\]
Indeed, each finite-order class meets at least one of these
parabolics by \cite[\S2.4]{ZCoc}, and the identity need be
counted only once.

\section{The largest degree and the lowest cell}\label{sec:lowest}

\subsection{The largest degree without cell hypotheses}\label{sub:largest}

Fix a zero set $I$. For $x\in W$ and a reduced word
$y=s_1\cdots s_m$, expand $T_xT_y$ from the left. At a right
descent one can either multiply the current group element by
$s_i$ or retain it with coefficient $v^{L(s_i)}-v^{-L(s_i)}$.
Call a retention a fold and omit zero contributions. Let
$\mathcal F_I$ be the set of the vectors
$\sum_{\text{folds }i}\overline{s_i}\in\Lambda$ over all
such paths and all $x,y$. It contains zero. The bound of
Chen and Hu recalled in Section~\ref{sub:properties} makes
$\mathcal F_I$ finite even though the path lengths are
unbounded.

The nonnegative bound and the top table are also given in
\cite[round~2, main proof, parts~C--E]{TangNotes}. For the convex hull
after dropping zero coordinates and the maximizing faces see the two
round~4 files beginning \texttt{00ed} and \texttt{2d95} in
Table~\ref{tab:notes}. We include the short argument by lexicographic
perturbation, since later we need the projection of the whole face.
\begin{proposition}\label{prop:top}
For every nonnegative ordered weight of finite rank with zero set
$I$ the largest degree in all canonical products is
\[
 M(L)=\max_{\lambda\in\mathcal F_I}L(\lambda)
     =\max_{J\ \mathrm{spherical}} L(w_J).
\]
At this degree the entire table in canonical coordinates is
the table in standard coordinates. Its entries are nonnegative
integers, constant on facets obtained by comparing the finitely
many forms in $\mathcal F_I$. The table defines an associative
multiplication on $\bigoplus_{w\in W}\Z t_w$. Its coefficient
at $t_{z^{-1}}$ in the product of $t_x,t_y$ is cyclically
symmetric in $x,y,z$. Modulo the coordinates in $I$,
the convex hull of the maximizing fold vectors is the
convex hull of the simple class sums of the maximizing
$w_J$.
\end{proposition}
\begin{proof}
A nonzero path has a unique top monomial with coefficient one.
No lower term can contribute at the global maximum.
For the second maximum, lift $L$ to the positive weight
$(L,\ell)$ in lexicographic order. Each available path
remains available. Projecting~\eqref{eq:tang} gives the
upper bound. For a spherical $J$ start at $w_J$ and
multiply on the right along a reduced expression of $w_J$,
crossing zero letters and folding at every positive letter.
The state has the form $w_J p$, $p\in W_{I\cap J}$, so
every positive letter in $J$ is a descent. This gives the
reverse inequality. Apply the formula also to
$(L,\eta)$ for every real linear functional $\eta$ on
the class lattice vanishing on $I$. The second maxima give equal
support functions of the two indicated convex hulls.

Both
triangular changes between $T$ and $C$ have strictly negative
off-diagonal exponents, so in a product of two basis elements
all corrections in the inputs and the output have degree
strictly below $M(L)$. Extract degree $2M(L)$ in associativity.
For cyclic symmetry extract degree $M(L)$ in $\tau(T_xT_yT_z)$
and use $\tau(T_u T_z)=\delta_{u,z^{-1}}$.
\end{proof}

\begin{example}\label{ex:fold}
In a universal Coxeter group, where all distinct generators have
infinite product order, at most one fold can occur. After a fold
the next letter differs from the terminal letter, and every
subsequent step increases length. Hence $M(L)=\max_s L(s)$
for $S\ne\varnothing$. If all weights vanish the entire table
is group multiplication.
\end{example}

\subsection{The inputs for one prescribed path}\label{sub:fixedpath}

Until Section~\ref{sub:lowestzero} take a strictly positive ordered
weight $L$, write $D=M(L)$, and call $J$ maximizing if it
is spherical and $L(w_J)=D$. In particular $J$ is maximal
among spherical subsets. Put
\[
 \Omega=\{x\cdot w_J\cdot y:J\text{ maximizing}\}.
\]
We make no assumption on the other values of $\ba$.
At an ordered weight, saying that an index has value $D$
means that some canonical coefficient with that output attains $D$. No maximum below
$D$ is being assumed. The top multiplication in
Proposition~\ref{prop:top} is denoted by juxtaposition of
the $t$'s.

Fix a reduced expression for a left multiplier $a$.
Prescribe the positions of the folds, and cross at all
other positions. A starting index is allowed if all the
prescribed folds are descents when they are taken. A
crossing is always possible. We keep the entire prescription
in the shortening argument of \cite[\S\S4--6]{TangSharp}.
We also keep the multiplier fixed. Write $\mathcal F(a)$
for the class sums at folds in products $T_aT_b$ on all
inputs $b$, and put $D_a=\max_{\lambda\in\mathcal F(a)}L(\lambda)$.
Regrouping a product preserves the polynomial in the
independent variables $\xi_j=v^{L(j)}-v^{-L(j)}$ for the
simple classes $j$, first taken formally. Transposition
in the standard basis shows
$\mathcal F(a)=\mathcal F(a^{-1})$.

For prescriptions attaining the global bound compare
\cite[round~2, principal cones, \S\S1--4, 6, and round~3, saturation,
\S\S2--5]{TangNotes}. In \cite[round~11, row bound,
\S\S5 and 8]{TangNotes} the cone argument already uses just the
bounds for the multiplier and its inverse. We apply it with $D_a$
and write out the two possible descent discrepancies.
The identity of class sums in the
second part will allow comparisons at other weights.
\begin{theorem}[Inputs for a maximal path]\label{th:pattern}
Suppose the prescription has class sum $\lambda$
with $L(\lambda)=D_a$ and there is an allowed input. The set of allowed inputs
has the form
\begin{equation}\label{eq:inputcone}
             \{u\cdot w_J\cdot c:c\in\mathcal C(w_J)\}
\end{equation}
for a spherical $J$ and $u\in W^J$. Its element of least
length $y=u\cdot w_J$ is unique. Starting at $y$, all
states have continuation cone $\mathcal C(w_J)$ and have right parabolic component
$w_J$. For input $yc$ the states are obtained from
these by appending $c$ with addition of lengths.
Writing $m(w)$ for the class sum of a reduced word
for $w$, we have
\begin{equation}\label{eq:roundtrip}
 2k\lambda=m(w_J)+\sum_{i=1}^{2k-1}\lambda_i,
 \qquad \lambda_i\in\mathcal F(a),\qquad
 1\le k\le\max(1,\ell(w_J)).
\end{equation}
The vector $\lambda_1$ can be taken from
$T_{a^{-1}}T_a$ itself, and
$\lambda\ge\sum_{j\in J}\bar j$ coordinatewise.
If every component of $J$ has type $A_1$ or $A_2$,
one may take $k=1$.
In particular $L(w_J)\ge D_a$. When $D_a=D$, $J$
is maximizing and every $L(\lambda_i)=D$.
\end{theorem}
\begin{proof}
Write $a=h\cdot k$ and let $y,d,z$ be the input, the state
at the cut and the output of the prescribed path. Its two
parts give $\deg f_{k,y,d}+\deg f_{h,d,z}=D_a$, since their
product contributes to $f_{a,y,z}$ without cancellation of top terms.
The endpoint argument of \cite[Lemma~4.1]{TangSharp} applies
with $D_a$, since transposition gives $D_{a^{-1}}=D_a$.
If $ys>y$ and $ds<d$, the extra fold in
$T_h((T_kT_y)T_s)$ contributes
$\xi_s f_{k,y,d} f_{h,d,z}$ to $f_{a,ys,z}$,
where $\xi_s=v^{L(s)}-v^{-L(s)}$.
If $ys<y$ and $ds>d$, we have $zs<z$ and
\[
 f_{k,y,d}=f_{k,ys,ds},\qquad
 f_{h,ds,z}=f_{h,d,zs}+\xi_s f_{h,d,z}
\]
by the right multiplication rule, as in
\cite[(4.2)]{TangSharp}. Now the intermediate state $ds$
contributes the same excess to $f_{a,ys,z}$.
Both alternatives contradict the bound for the fixed multiplier $a$.
Crossing a common right ascent in the two parts retains a contribution
of weight $D_a$, so this comparison iterates along each common
accepted prefix.
Thus all states have the same continuation cone.
The reflection and boundary arguments thereafter concern
only the cone and the fold states, as recalled in
Section~\ref{sub:tang}.

Choose an allowed $y$ of minimum length. All states
have a common continuation cone with boundary $B$, by
Section~\ref{sub:tang}. If $\gamma\in B$ is missing
among the fold roots, right multiplication of every
state by $r_\gamma$ preserves every crossing and every
fold, by the reflection test there. It decreases the
input length. Consequently every boundary root occurs,
and $B$ is the simple system of a spherical $J$. Write
$w=w_J$. Every state is $q\cdot w$, $q\in W^J$, and
$\mathcal C(y)=\mathcal C(w)$.

For another input $yc$, the prescribed states must be
the old states multiplied on the right by $c$. Thus
$c^{-1}$ must take every fold root to a positive root.
Since the fold roots include $B$, this implies
$c\in\mathcal C(w)$. Conversely, appending any such
$c$ adds lengths at every state and preserves every
left descent used by the path. This proves the cone
assertion, including uniqueness.

For the finite parabolic power argument compare
\cite[Lemmas~6.5 and~6.7, Proposition~6.6]{TangSharp}
and \cite[round~11, row bound, \S9]{TangNotes}.
For~\eqref{eq:roundtrip} we give the power argument
with each class counted separately. We must keep the
prescribed folds even if another path of weight $D_a$
has a shorter input.
Follow the path and then follow it backwards, retaining
the same folds in reverse order. This is a path for
$T_{a^{-1}}T_a$ from $y=u w$ back to $y$. Write each
state as $q w$ as above. For a letter $s$ there are two
possibilities by parabolic factorization.
\begin{itemize}
\item If $sq\in W^J$, a crossing changes $q$ to $sq$,
and a fold is possible precisely when $sq<q$. The
same choice works at $qh$ for every $h\in W_J$.
\item Otherwise $sq=qj$ for $j\in J$. The path at $qw$
must fold here, since a crossing would change its
parabolic component. Record $j$. The fold root is
$-w^{-1}\alpha_j$, and $L(s)=L(j)$.
\end{itemize}
Only the second case can account for a simple root of
$J$ among the fold roots. Indeed if
$-w^{-1}q^{-1}\alpha_s$ is such a root, then $q^{-1}\alpha_s$
is a simple root in $J$ by finite opposition. Hence the
recorded sequence already includes every letter of
$J$ on the forward path. As $s$ and $j$ are conjugate
this proves the coordinatewise bound.

Repeat this round trip $k$ times, starting now at $u$
with parabolic component $1$. Keep the first choices.
At a recorded letter $j$, replace $h$ by $jh$ if this
increases length and fold otherwise. The representative
$q$ follows its original itinerary. After sufficiently
many repetitions the component is $w$, since until
it is $w$ a repetition must increase its length. Exactly
the class sum $m(w)$ has been spent on these ascents,
and we can stop after $k\le\max(1,\ell(w))$ repetitions.
On a singleton the first visit suffices. On an $A_2$
component the forward sequence contains both letters.
Together with its reverse it contains an alternating
subsequence of length three. The ascent rule therefore
reaches the longest word on this component in one
round trip. Indeed at each step the current element
dominates the product of every reduced subword read
so far, by the lifting property. Different components
commute. This proves the assertion about $k=1$.

We compare fold monomials first in independent variables indexed
by the simple conjugacy classes. Their multiplicities are nonnegative.
Since each simple weight is strictly positive, all contributions at
the largest weight have positive leading coefficient after evaluation.
With $P=(T_{a^{-1}}T_a)^k$, the fold monomial of
exponent $2k\lambda-m(w)$ therefore occurs in
\[
                 [T_{uw}]P T_u=[T_{uwu^{-1}}]P .
\]
The equality follows from the trace, since
$u^{-1}\in\mathcal C(w)=\mathcal C(uw)$. Compute the
right side by applying the $2k$ factors of $P$ from
right to left, starting at the identity. The first
factor crosses throughout, so the vector $\lambda_1$ of the
second factor occurs in $T_{a^{-1}}T_a$. There is no cancellation
of fold monomials, so our exponent is a sum of $2k-1$
members of $\mathcal F(a)$. This proves~\eqref{eq:roundtrip}.
Applying $L$ gives $D_a\le L(w)\le D$ and the equality
assertions.
\end{proof}

\begin{example}\label{ex:pattern}
Let $r,t$ generate type $A_2$ and let $s$ have infinite
exponent with both. Take weight one and $w=rtr$.
For $a=sws$ cross the two occurrences of $s$ and fold
at the three other positions. The allowed inputs are
exactly the elements with prefix $sw$. If instead
$a=w$ and all three positions are folded, the shortest
input is $w$. For $a=rt$ the two folds
are again allowed exactly on the extensions of $w$.
Here $D_a=2$ whereas $L(w)=3$. The first round trip
already suffices in~\eqref{eq:roundtrip}. In fact
\[
             T_{tr}T_{rt}=1+\xi_tT_t+\xi_rT_{trt},
 \qquad 2D_a=3+1,
\]
where the last summand supplies the extra fold.
\end{example}

For the characterization of the support at the global maximum see
\cite[round~3, saturation, \S\S2--5, and highest layer, \S2]{TangNotes}.
The cone and the round trip give it in the following form.
\begin{corollary}\label{cor:topsupport}
A nonzero coefficient at degree $D$ requires both inputs
and the output to belong to $\Omega$. The indices having
value $D$ are precisely $\Omega$. If $J$ is maximizing,
$w=w_J$, $p\in W^J$ and $q^{-1}\in W^J$, then
\begin{align}
 p w q&=p\cdot w\cdot q,\label{eq:through}\\
 \deg(T_{p h}T_q)&\le D-L(h)\qquad (h\in W_J).\label{eq:nonstrict}
\end{align}
Here the degree of a vector is the greatest degree of
its standard coordinates.
\end{corollary}
\begin{proof}
The path theorem gives the input on the right. Use
inversion and cyclic symmetry for the other two indices.
Recall $\deg f_{w,w,h}=L(h)$ for $h\in W_J$
\cite[(2.7)]{XieLow}. Expand
\[
 T_{p w}T_{w q}=T_p T_w^2 T_q
        =\sum_{h\in W_J} f_{w,w,h}\,T_{p h}T_q.
\]
Since the leading terms of all nonzero summands are
positive, \eqref{eq:tang} gives~\eqref{eq:nonstrict}.
At $h=w$ no fold is possible, since the upper bound
is zero and weights are positive. This proves
\eqref{eq:through} and supplies a term of degree $D$
at $pwq$, as required.
\end{proof}

\subsection{The lowest two-sided cell at positive weights}\label{sub:xi}

Fix a maximizing $J$ and write $w=w_J$. Call $y=u\cdot w$
a minimal prefix in $\Omega$ if no proper prefix of $y$
is in $\Omega$. Every element of $\Omega$ has at least
one prefix of this kind. We first establish the strict
degree estimate used in the factorization method of
\cite{XieLow,GaoLow,XieComplete}.
For the affine equal-parameter factorization with a primitive first
factor and the corresponding length-additivity statement compare
\cite[Theorem~4.1 and Proposition~4.5]{Blasiak}.

In \cite[round~2, first-hit reduction, \S\S1--3, and critical branch,
\S5]{TangNotes} the right-extension identities and the strict estimate
are deduced from $t_{y^{-1}}t_y=t_w$. The latter identity for a minimum
in a component is treated in \cite[round~3, highest layer, \S3.3]{TangNotes}.
We prove it directly for a minimal reduced prefix. The proof keeps the
positions of the folds, which will matter for multiplicities.
\begin{lemma}\label{lem:isometry}
For a minimal prefix $y=u w$ and $q^{-1}\in W^J$ we have
\begin{align}
 t_{y^{-1}}t_y&=t_w,\qquad
 t_y t_{wq}=t_{yq},\qquad t_{y^{-1}}t_{yq}=t_{wq},\label{eq:partial}\\
 \deg(T_{u h}T_q)&<D-L(h)\qquad (h\in W_J,\ h\ne w).
 \label{eq:strict}
\end{align}

\end{lemma}
\begin{proof}
By cyclic symmetry the coefficient of $t_a$ in
$t_{y^{-1}}t_y$ equals that of $t_{y^{-1}}$ in
$t_a t_{y^{-1}}$. Indeed the two standard traces are
cyclic translates up to $*$. A path contributing to the
latter is closed. Its crossed letters multiply to the
identity, so it is closed at every allowed input.
By Theorem~\ref{th:pattern} its shortest input is a
prefix of $y^{-1}$ of the form $p\cdot w_K$ with $K$
maximizing. Then $w_K\cdot p^{-1}$ is a suffix of $y$.
If $p\ne1$, deleting $p^{-1}$ gives a proper prefix
of $y$ in $\Omega$. Thus $p=1$ and
$K\subseteq\mathcal R(y)=J$, so $K=J$.
Consequently every such path already contributes at
input $w$, where
\[
 [t_w]t_a t_w=[t_a]t_w^2=\delta_{a,w}.
\]
The full fold for $a=w$ does occur at $y^{-1}$, proving
the first assertion.

Give the $t$-basis the orthonormal inner product.
Cyclic symmetry identifies the adjoint of left
multiplication by $t_y$ with left multiplication by
$t_{y^{-1}}$. Left multiplication by $t_w$ is the
coordinate projection onto indices beginning with $w$.
Indeed all letters must fold, which requires precisely
the descents in $J$. Thus the product $t_y t_{wq}$ has
squared norm one. The $h=w$ term in the proof of
Corollary~\ref{cor:topsupport} already supplies $t_{yq}$
with coefficient one. Nonnegativity gives the second
identity and the strict bound for all remaining summands.
The third identity follows by associativity.
\end{proof}

For $w=w_J$ put
\[
 H_J=h_{w,w,w}=\sum_{h\in W_J}v^{2L(h)-D}.
\]
This follows from the finite formula in
Section~\ref{sub:parind}. We say that a two-sided cell
is lowest if it is below every element in the two-sided
preorder.

For extended affine Weyl groups with positive ordered weights,
see \cite[Theorem~3.4, Corollary~3.7 and Proposition~4.1]{XieAffLow}
for factorization, the left cells and the leading identities on the lowest cell.
The positive-weight multiplication and the top-level properties in
the next theorem have antecedents in \cite[round~3, highest saturation
and unit chain, and highest layer, \S\S2--7]{TangNotes}.
We give a path proof including the description by minimal prefixes.
\begin{theorem}[The lowest cell]\label{th:lowest}
For every finite-rank system and every positive ordered
weight the following assertions hold.
\begin{enumerate}
\item The lowest two-sided cell is $\Omega$.
The right cells in it are in bijection with the minimal
prefixes $y=u w$ in $\Omega$. The cell and its unique
distinguished element are
\begin{equation}\label{eq:cone-cell}
 R_y=\{y\cdot q:q^{-1}\in W^J\},\qquad d_y=u w u^{-1}.
\end{equation}
The left cells are the inverses. The sign $n_{d_y}$ is one.
\item For any $p,q^{-1}\in W^J$ one has
\begin{equation}\label{eq:kr-product}
 C_{p w} C_{w q}
   =H_J\sum_z \big([t_z]t_{p w}t_{w q}\big) C_z .
\end{equation}
For $p=u$ the sum is the single element $C_{yq}$.
In particular $C_{wq}\mapsto C_{yq}$ is an isomorphism
of right ideals with their indicated bases.
\item The leading product, distinguished elements and
commutation on this level satisfy {\rm(H2)--(H4)}.
One has $\ba\le\Delta$ there, and on every side
a predecessor of an element of $\Omega$ is equivalent
to it on that side. The value of an element of
$\Omega\cap W_K$ is the same in $W_K$ and in $W$.
\end{enumerate}
\end{theorem}
\begin{proof}
We give the details of the passage from the estimates
to the cell statements, following the factorization
argument of \cite[\S\S6--7]{XieComplete} and
\cite[\S8]{GaoLow}. The two induced ideals on $C_w$
from Section~\ref{sub:parind} give
\[
 C_{p w}=E_p C_w,\qquad C_{w q}=C_w F_q .
\]
Here $E_p$ is $T_p$ plus a sum on shorter representatives
$r\in W^J$ with coefficients of strictly negative degree.
Indeed the coefficient at $T_r$ is the standard
coordinate at $T_{r w}$ in $C_{p w}$. The inverse
statement gives $F_q$. The product
$E_p C_w F_q=C_{p w} C_{w q}/H_J$ lies in the algebra
and is bar invariant. Each $T_r C_w T_b$ in its expansion
has degree at most zero by~\eqref{eq:nonstrict} and the
formula for $C_w$. Thus all canonical coefficients of
$E_p C_w F_q$ have degree at most zero. Being bar invariant
they are integers, determined by taking degree $D$ in
the product before division. This proves~\eqref{eq:kr-product},
and Lemma~\ref{lem:isometry} gives its single-term case.

The ideal $C_w\HH_L$ has basis $C_{wq}$.
Each $wq$ is right equivalent to $w$. In fact the
full fold gives $t_w t_{wq}=t_{wq}$, whence
$[t_w]t_{wq}t_{(wq)^{-1}}=1$ by the adjoint relation,
and the opposite comparison follows by length.
Multiplication by $E_u$ identifies this ideal with
the span on $R_y$. This proves that $R_y$ is a whole
right cell, with unique shortest element $y$, and in
particular distinct minimal prefixes have disjoint
cones. This also proves that each $R_y$ is a right
lower set. Inversion gives its left counterpart.

To see directly the lowest-cell assertion of
\cite[Theorem~1.5]{XiComplete} and
\cite[Theorem~2.1]{XieLow}, write any $x=p h$,
$p\in W^J$, $h\in W_J$. Then $p w$ has prefix $x$,
and $p w\sim_L w$, whence $w\le_{LR}x$.
All maximizing longest elements therefore belong
to one two-sided cell. The equality $C_{uw} C_{wq}
=H_J C_{uwq}$ and $uwq\sim_R uw\sim_L w$ place
all of $\Omega$ there. Since $\Omega$ is lower on
both sides it is precisely that cell.
For $x\in W_K$ having a maximizing factor, that
factor is in $W_K$ by the word property, so
Corollary~\ref{cor:topsupport} inside $W_K$ gives
the same value.

For $z=yq$ take the trace in~\eqref{eq:kr-product}.
The standard pairing gives
\[
       H_J\tau(C_z)=\tau(C_y C_{wq})
              \ \in\ \delta_{q,u^{-1}}+
                    \bigoplus_{g<0}\Z v^g .
\]
This proves the trace bound, the formula for $d_y$
and its sign. In the top table
$t_y t_{y^{-1}}=t_{d_y}$ by~\eqref{eq:partial}.
Left multiplication by this element is the projection
onto $R_y$. Indeed left multiplication by $t_y$
is isometric on the span of indices beginning with
$w$, is zero on its orthogonal complement, and has
image the span on $R_y$. These projections and their
right analogues give the support and trace identities
of {\rm(H2)--(H3)} by associativity and adjointness.
For example
$[t_{d_y}]t_x t_{z^{-1}}=\delta_{xz}1_{R_y}(x)$.
The two-sided ideal in this leading ring generated
by the finitely many $t_{w_J}$ is the whole level,
since $t_{u w} t_w t_{w q}=t_{u w q}$.

Finally use the integral map from the tensor product
of the free groups on $p w$ and $wq$ to the free group
on $\Omega$ sending
\[
                p w\otimes wq\longmapsto t_{p w}t_{wq}.
\]
Use the coefficient operators on the two induced
ideals, on the first factor for the left action and
on the second for the right action. By associativity
and~\eqref{eq:kr-product}, after cancelling $H_J$ the
map intertwines each action separately, hence each
of its coefficient operators. The two families commute
on the source. Summing the maps over maximizing $J$
gives a surjection by~\eqref{eq:partial}. This proves
{\rm(H4)} as in \cite[Proposition~6.16]{XieComplete}.
\end{proof}

\subsection{The coefficient question in Xi's remark}\label{sub:xi-mu}

Take $L=\ell$. The inverse of our minimal prefix is
precisely an element of $D'$ in \cite[Remark~1.8]{XiComplete}.
Indeed any suffix beginning in a maximizing longest
element has exactly its simple left descents. Thus the
single-letter deletions in that remark test all proper
suffixes. Theorem~\ref{th:lowest} gives the cell,
distinguished-involution and product assertions of the
remark. We next compare the coefficients
$\mu(a,b)=[v^{-1}][T_a]C_b$, taken to be zero unless
$a<b$. Inversion preserves these coefficients. Our
formulas use right cells, so invert both arguments to
obtain the convention in that remark.

\begin{theorem}[Correction and a finite test]\label{th:mu}
Let $y=u w$, $w=w_J$, be a minimal prefix as above, and
$q^{-1},r^{-1}\in W^J$. Then
\begin{equation}\label{eq:correction}
 \mu(yr,yq)-\mu(wr,wq)
   =[v^{D-1}]f_{y,wq,yr}\ \ge 0 .
\end{equation}
For fixed $y$ the following statements are equivalent.
\begin{enumerate}
\item All the differences in~\eqref{eq:correction} vanish.
\item They vanish for $r=1$.
\item The coefficient of $v^{D-1}$ in $T_{y^{-1}}T_y$
has no standard coordinate indexed by an element both
beginning and ending in $w$.
\end{enumerate}
In particular, if $u=s$ is simple and
$K=\{j\in J:sj=js\}$, equality holds for all $r,q$
if and only if $D-\ell(w_K)>2$. When this difference
is two, the correction is one for $r=1$, $q=s w_K w$.
\end{theorem}
\begin{proof}
Compare the $T_{yr}$-coordinates at degree $D-1$ in
$C_y C_{wq}=H_J C_{yq}$. The coefficient of $v^{D-1}$
in $H_J$ vanishes. A lower input in $C_y$ cannot
contribute, since the top output $yr$ would require
that input to belong to $R_y$, where $y$ is shortest.
A lower input in $C_{wq}$ contributes just $\mu(wr,wq)$
by~\eqref{eq:partial} and the projection onto the
indices beginning in $w$. This proves the formula.
A path contributes at its leading degree or at least
two degrees below it, so the indicated coefficient
counts paths of weight $D-1$.

Put $b_a=[v^{D-1}] f_{y^{-1},y,a}$ and denote the
left side of~\eqref{eq:correction} by $e_{rq}$.
By the trace $e_{1q}=b_{(wq)^{-1}}$. Thus the second
condition implies the third. To prove sufficiency,
extract degree $2D-1$ at $T_{wr}$ in the two associations
of $T_{y^{-1}}T_y T_{wq}$. By~\eqref{eq:partial} and
adjointness this gives
\[
       e_{rq}+e_{qr}=\sum_a b_a [t_{wr}]t_a t_{wq}.
\]
Indeed the extra term $[v^{D-1}]f_{w,wq,wr}$ vanishes
by expanding $T_w^2T_q$ in parabolic coordinates.
Since $t_w$ projects onto the indicated prefixes and
on the right onto the corresponding suffixes, only
$a$ beginning and ending in $w$ contribute. Apply
nonnegativity on the left.

Now let $u=s$. Put $k=w_K$, $c=s k w$. We have
$c^{-1}\in W^J$. For $j\in K$ this follows by commuting
$j$ past $s$ and using minimality of $k w$ on the left.
For $j\in J\setminus K$ the positive coefficient of
$\alpha_s$ in $s\alpha_j$ remains positive under $w k$.
We have
\[
 T_{y^{-1}}T_y=T_w^2+(v-v^{-1})T_w T_s T_w,\qquad
 T_w T_s T_w=T_w T_k T_c .
\]
The second product has degree $\ell(k)$ with unique
top term $T_{wc}$ of coefficient one, by the full
fold and parabolic length additivity. The index
$wc=w s k w$ is an involution beginning and ending
in $w$, distinct from $w$. Hence $1+\ell(k)<D$ by
\eqref{eq:partial} and the global bound. The first
summand $T_w^2$ has no degree $D-1$ in the required
coordinates. The test and the asserted witness follow.
\end{proof}

\begin{example}[A rank-three failure]\label{ex:mufail}
Take $m_{rt}=3$, $m_{sr}=2$, $m_{st}=\infty$ and
$w=rtr$. The diagram (unjoined vertices commute) is
\[
\begin{tikzpicture}[baseline=(current bounding box.center)]
\node[circle,draw,inner sep=1.5pt,label=below:$s$] (s) at (0,0) {};
\node[circle,draw,inner sep=1.5pt,label=below:$t$] (t) at (1.7,0) {};
\node[circle,draw,inner sep=1.5pt,label=below:$r$] (r) at (3.4,0) {};
\draw (s)--node[above]{$\infty$}(t)--node[above]{$3$}(r);
\end{tikzpicture}
\]
The only maximizing subset is $\{r,t\}$,
so $D=3$ and $y=sw$ is minimal. Indeed a shorter
prefix in $\Omega$ would have to be $w$ itself, and
$t$ is not a left descent of $sw$ by the root test
above. Here $K=\{r\}$ and $q=str$. To give both
coefficients explicitly, put $A_i=C_{w q_i}$ for
the prefixes $q_i$ of lengths $i$ of $q$. Directly
from the quadratic relations,
\[
 A_1=A_0 C_s,\qquad A_2=A_1 C_t-A_0,\qquad
 A_3=A_2 C_r-A_1 .
\]
In fact, expansion in the induced basis gives
\[
       A_i=\sum_{j=0}^i v^{j-i} C_w T_{q_j}.
\]
The recursive expressions are bar fixed and this expansion
is triangular.
For a direct check put $b=wstr$. The displayed expansion for $A_3$
gives $[T_w]C_b=v^{-3}$ and $[T_{sw}]C_b=v^{-2}$.
For the latter coefficient only the term $T_rT_{str}$ contributes.
The only lower indices with nonzero coefficient at $v^{-1}$ are
$rtstr,trstr,rtrst$, and each has a left $s$-ascent.
The equal-parameter multiplication rule therefore gives
$C_s C_b=C_{sb}$. Taking the $T_{sw}$-coordinate yields
\[
 [T_{sw}]C_{sb}
     =[T_w]C_b+v[T_{sw}]C_b=v^{-3}+v^{-1}.
\]
Thus $\mu(w,wstr)=0$ and $\mu(sw,swstr)=1$.
This disproves the last coefficient prediction of
\cite[Remark~1.8, p.~76]{XiComplete}. In the notation of \cite[Remark~1.8]{XiComplete}, take
$x=ws\in D'$, $z'=1$ and $z=q^{-1}=rts$. In Xi's order the
two coefficients are $\mu(ws,rtsws)=1$ and $\mu(w,rtsw)=0$.
The example has a commuting pair and does not affect the complete-graph
theorem \cite[Proposition~3.1(d)]{XiComplete}.
The product formula still gives the isomorphism of
based right ideals. Its simple-generator matrices do
not determine every $\mu$-coefficient.
\end{example}

\subsection{The number of one-sided cells in the lowest cell}
\label{sub:lowestfinite}

We return to arbitrary positive ordered weights. For the rank-three count
see \cite[Proposition~8.4]{GaoLow}. The following lemma
is independent of the weight.

\begin{lemma}\label{lem:cosetzone}
Suppose $W$ is irreducible, infinite and nonaffine.
Prescribe the signs of $x^{-1}\beta$ for finitely many
roots $\beta$. If the resulting subset of $W$ is infinite,
then for every spherical $J$ it contains a whole coset
$zW_J$.
\end{lemma}
\begin{proof}
Change signs of the roots so that the conditions are
$x^{-1}A\subset\Phi^+$ for a finite set $A$. Choose
distinct solutions $x_n$. After passing to a subsequence,
for every $\beta\in A$ the sequence $x_n^{-1}\beta$
is constant or leaves every finite set. Write $B$ for
the set of constant values and $U$ for its real span.
All $x_1^{-1}x_n$ fix $U$ pointwise, and also the
radical $E_0$. Hence $U+E_0\ne E$ by faithfulness.

There is $g\in W$ such that $g\Phi_J\cap U=\varnothing$,
where $\Phi_J$ is the finite parabolic root system.
Indeed choose a nonzero linear form $l$ on $E/E_0$
annihilating the image of $U$. On the identity component
of the real orthogonal group each function
$g\mapsto l(g\bar\alpha)$, $\alpha\in\Phi_J$, is analytic
and not identically zero. Here bars denote images in the
quotient. The orbit of the unit vector $\bar\alpha$
contains a neighbourhood in the unit quadric. For
example the infinitesimal isometries
$x\mapsto (x,\bar\alpha)b-(x,b)\bar\alpha$ give every
tangent vector $b\perp\bar\alpha$. An open piece of the
quadric spans the space. The finite product of these
functions is therefore nonzero somewhere. Apply the
density statement of Section~\ref{sub:fininputs}.

Choose such a $g$ of least length. For $\gamma\in B$
the reflection $r_\gamma$ preserves $U$, so
$g^{-1}\gamma>0$ by minimality. This root is outside
$\Phi_J$, hence stays positive under $W_J$. All the
escaping positive roots stay positive under the inverses
of the finitely many elements of $gW_J$ for large $n$,
since inversion sets are finite. Now $x_n gW_J$ is
contained in the prescribed set, as claimed.
\end{proof}

\begin{lemma}\label{lem:avoid}
Let $T$ be inclusion-minimal with $W_T$ infinite, and
$|T|\ge3$. Then infinitely many elements of $W_T$ have
no factor $w_J$ attaining the maximum of $L(w_J)$ on
proper subsets $J$ of $T$.
\end{lemma}
\begin{proof}
Work in $W_T$. Its diagram is connected and all its
pairwise exponents are finite. Positivity implies that
each maximizing $J$ omits just one vertex. Suppose
first that some such $J$ is a commuting set. Then the
diagram is a star with centre $s$ outside $J$. If an
edge $st$ has odd exponent, replace $t$ by $s$ in $J$.
The new parabolic is finite and noncommutative, and
$L(s)=L(t)$. Its longest element has weight strictly
greater than the sum of its simple weights, a contradiction.
Thus all edges have exponent at least four. Two leaves
with the centre already generate an infinite subgroup,
so $|T|=3$. Write $r,t$ for the leaves. All powers of
$s r s t$ have unique reduced expressions, since neither
a braid nor a deletion is available. They avoid the
commuting pair as well as both dihedral longest elements.

Henceforth all the maximizing sets are noncommutative.
Their longest elements contain full braids of length
at least three. If infinitely many fully commutative
elements exist we are done. The remaining diagrams
are the three in Section~\ref{sub:fininputs}.

For $\widetilde E_8$ and $\widetilde F_4$ the unique
maximizing subset is the finite diagram obtained by
deleting the affine vertex. In the first case the
weights are equal and the length $120$ of the $E_8$
longest element exceeds those for the other deletions.
In the second case number the chain $0,\ldots,4$ in
order with edge labels $3,3,4,3$ and weights $a,a,a,b,b$.
The finite positive roots, counted by the two simple
classes, give the following table.
\begin{center}
\begin{tabular}{@{}c*{5}{c}@{}}
\toprule
Deleted vertex & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
Finite type & $F_4$ & $A_1 B_3$ & $A_2 A_2$ & $A_3 A_1$ & $B_4$\\
Longest weight & $12a+12b$ & $4a+6b$ & $3a+3b$ & $6a+b$ & $12a+4b$\\
\bottomrule
\end{tabular}
\end{center}
A gallery for the finite longest element crosses a
hyperplane of each finite root direction. The same
holds for any translate of that gallery by the affine
group. Take a nonzero translation vector orthogonal
to a finite root in the sense of
Section~\ref{sub:affinput}. Such a lattice vector exists
since the rank is at least two. Its multiples cross
no hyperplane of that direction and therefore avoid
the required factor.

It remains to treat $H_5$. Label its nodes in order
$1,\ldots,5$, with exponent five at the first edge,
and write $\alpha_i$ for the corresponding unit roots.
All weights are equal and the only maximizing subset
is $\{1,2,3,4\}$, of type $H_4$ with longest length
$60$. Put $\phi=(1+\sqrt5)/2$. In the first four
simple coordinates a root of $H_4$ is given by
\[
          \theta=(3\phi+2,\,4\phi+2,\,3\phi+1,\,2\phi).
\]
For example, apply the word $4321234123121234212312$
to $\alpha_1$, acting by its rightmost letter first.
We have $(\theta,\alpha_1)=0$ and
$(\theta,\alpha_5)=-\phi$. Consequently
$g=r_\theta s_5$ has infinite order and fixes $\alpha_1$.
The form has signature $(4,1)$, since it is positive
definite on the first four coordinates and indefinite
on the plane of $\theta,\alpha_5$.

For $x=g^n$, $n\ge1$, each $\beta\in\operatorname{Inv}(x)$
satisfies
\begin{equation}\label{eq:angleH}
                |(\alpha_1,\beta)|<1 .
\end{equation}
Indeed $s_1 x=x s_1$ is length-additive. The two reduced products $s_1x=xs_1$ give
\[
 \operatorname{Inv}(s_1x)
 =\{\alpha_1\}\sqcup s_1\operatorname{Inv}(x)
 =\{\alpha_1\}\sqcup\operatorname{Inv}(x).
\]
Its inversions include $\alpha_1,\beta,s_1\beta$. Applying the inversion
inequality of Section~\ref{sub:weight} with $\alpha_1$
gives both bounds. If $x$ contained the longest $H_4$
factor, its inversions would include a translate of
all the positive roots of $H_4$. Thus some root
$\delta$, the corresponding inverse translate of
$\alpha_1$, would pair in absolute value strictly below
one with every $H_4$ root. Move $\delta$ by $W(H_4)$
to have all four simple pairings nonnegative. At least
one is positive, since the orthogonal complement is
negative definite.

For any such positive pairing put $b=2(\delta,\alpha_i)$.
The reflection formula gives $b\in\Z[\phi]$. Its algebraic
conjugate has absolute value at most two, by Cauchy--Schwarz.
Indeed the conjugate Gram matrix is positive definite,
as its off-diagonal absolute values are bounded by those
of the type $A_5$ matrix. Apply the latter quadratic form
to the absolute values of the coordinates. Since $0<b<2$,
writing $b=m+n\phi$ gives $|n|\sqrt5<4$. If $n=0$ then
$b=1$. For $n=1$ one has $m\ge-1$, whereas for $n=-1$ one
would have $m\ge2$ and conjugate $m+\phi-1>2$.
Thus $b\ge\phi-1$. Every coefficient of $\theta$ is at least
$2\phi$. Hence $(\delta,\theta)\ge\phi(\phi-1)=1$,
a contradiction. The distinct powers of $g$ suffice.
\end{proof}

In the notation of the next criterion, when the weights are
positive integers and $W_K$ is finite in the nonaffine case, the
enumeration also follows from the cell decompositions of
\cite[Theorems~4.3--4.4]{ShiYangU} for $|K|\le1$ and
\cite[Theorem~2.11]{ShiYangF} for $|K|\ge2$. Indeed each letter
of $H$ has infinite product order with every other letter, since
a finite pair would give weight strictly larger than $D$. In the
latter case $K$ contains no universal letter and $L(w_K)\le D$.
The necessity argument below treats arbitrary irreducible infinite
nonaffine groups.

The next criterion concerns just the lowest cell. We will relate it
to the question on the full partition in \cite[\S4.2]{BelGun}.
\begin{theorem}[Finiteness at the largest value]\label{th:fintop}
Let $W$ be irreducible. The number of left cells in
$\Omega$ is finite exactly in the following cases.
\begin{enumerate}
\item $W$ is finite or affine.
\item $W$ is infinite nonaffine and $W_K$ is finite, where
\[
             H=\{s\in S:L(s)=D\},\qquad K=S\setminus H .
\]
\end{enumerate}
In the second case $H\ne\varnothing$. With
$\epsilon=1$ if $L(w_K)=D$ and $\epsilon=0$ otherwise,
the number is
\begin{equation}\label{eq:counttop}
              |H|\big(|W_K|-\epsilon\big)+\epsilon .
\end{equation}
The same is true for right cells and for distinguished
elements in $\Omega$. In particular at equal parameters
the additional infinite nonaffine cases are exactly the
universal groups, as proposed in
\cite[Remark~1.8]{XiComplete}.
\end{theorem}
\begin{proof}
It suffices to count minimal prefixes by
Theorem~\ref{th:lowest}. In affine type the prefix order
has no infinite antichain. Indeed, for each direction
record the two numbers of parallel hyperplanes separating
the base alcove from the given alcove on each side.
In each direction the crossed hyperplanes are consecutive
from the base. Thus componentwise comparison of the
vectors gives inclusion of inversion sets. Apply Dickson's
lemma \cite{Dickson}. Finite type is immediate.

In the remaining case, finitely many minimal prefixes
would make $W\setminus\Omega$ a union of finitely many
sets defined by root signs, namely those used to test
the prefixes. If the complement were infinite,
Lemma~\ref{lem:cosetzone} would give in it a whole
coset for a maximizing $J$. The longest member of
the coset ends in $w_J$, which is impossible.
If $W_K$ is infinite, choose $T\subseteq K$ minimal
with $W_T$ infinite. For $|T|=2$ the alternating words
in $T$ avoid $\Omega$. For $|T|\ge3$ use
Lemma~\ref{lem:avoid}. Every reduced expression of an
element of $W_T$ uses only letters of $T$, and any
globally maximizing factor in it must also be maximizing
there. In either case the complement is infinite.

Conversely every $s\in H$ has infinite exponent with
each other letter, since a finite pair would have
longest weight greater than $D$. When $W_K$ is finite,
a minimal prefix either ends at the first such letter
and has the form $p s$ for $p\in W_K$, $s\in H$, or
equals $w_K$ if $\epsilon=1$. In the former case one
must omit $p=w_K$ exactly when $\epsilon=1$.
There are no further braids across that first letter.
This proves~\eqref{eq:counttop}. At equal parameters,
$H\ne\varnothing$ in an infinite group is equivalent
to the absence of any finite pair.
\end{proof}

\begin{example}\label{ex:finlowest}
Take a free product of $W(A_2)$ of weight one with the
universal group on two generators of weights $b,c$,
where $b\ge c>0$. The lowest cell has infinitely many
right cells for $c<3$. If $b=c=3$ it has $11$, and for
$b=c>3$ it has $12$. If $b>c\ge3$ the generator of
weight $c$ belongs to $K$, making $W_K$ infinite, so
the number is again infinite.
\end{example}

\subsection{The lowest cell on every coordinate face}\label{sub:lowestzero}

Let $X$ be nonnegative, with zero set $I$. Use
Section~\ref{sub:zero} and write $x=\pi_I(x)g$ with
$\pi_I(x)\in\widetilde W$, $g\in G=W_I$.
Here $\pi_I$ is a projection of sets. In a concatenation the
second projected block is conjugated by the $G$-component
accumulated to its left.
Denote by $\mathcal M(X)$ the spherical subsets $P$
of $S$ maximizing $X(w_P)$. For a spherical $P$ put
\[
     J_P=\{h s h^{-1}:h\in W_{P\cap I},\ s\in P\setminus I\}
                 \subseteq\widetilde S .
\]
For the rest of this subsection $R_y$ refers to a
right cell in the positive system $\widetilde W$ as
in~\eqref{eq:cone-cell}.

For affine Weyl groups the lowest cell and its left cells at
nonnegative parameters are described in \cite[Theorem~5.4]{BGAsym}.
For positive weights on extended affine Weyl groups the
independence of the lowest leading constants is observed
in \cite[Remark~5.5]{XieAffLow}.
We first pass through the positive reflection subgroup in finite rank,
allowing that subgroup to have infinite rank.
\begin{theorem}[The first level on all faces]\label{th:alltop}
For every nonnegative ordered weight $X$ the indices
of value $D=M(X)$ constitute the lowest two-sided
cell $V_X$. The following assertions hold without
hypotheses on any other level.
\begin{enumerate}
\item In $\widetilde W$ take all $G$-translates by
conjugation of the longest elements
$\pi_I(w_P)=w_{J_P}$, $P\in\mathcal M(X)$.
The preimage under $\pi_I$ of the elements containing
one of them as a factor is $V_X$. Its right cells are
$R_y G$ for the minimal prefixes determined by these
factors. Use inversion for left cells.
\item The level satisfies the properties in
Theorem~\ref{th:lowest}{\rm(3)}. Its leading ring is
generated as a two-sided ideal of itself by the
$t_{w_P}$, $P\in\mathcal M(X)$.
\item If $Y\to X$ is a weak specialization of nonnegative
weights, then $V_Y\subseteq V_X$, and each one-sided
$Y$-cell in $V_Y$ lies in a single $X$-cell on that side.
At a fixed zero set the family $\mathcal M(X)$ determines
$V_X$, all three partitions there, the distinguished
elements and the entire degree-$D$ table. The family is
itself determined by $V_X$, through $w_P\in V_X$ for
spherical $P$.
\end{enumerate}
The one-sided cells in $V_X$ are finite in number on either side precisely
when $\widetilde S$ is finite and every irreducible
factor of $\widetilde W$ satisfies the finiteness test
of Theorem~\ref{th:fintop}.
\end{theorem}
\begin{proof}
The case $I=S$ follows from group multiplication, so
suppose $D>0$. Applying Section~\ref{sub:zero} to $W_P$
gives $W_P\cap\widetilde W=\widetilde W_{J_P}$ and
$\pi_I(w_P)=w_{J_P}$. Indeed the projection has maximal
positive length since every element of $W_P$ is a
prefix of $w_P$. The global upper bound $D$ applies
in every finite-rank standard parabolic of $\widetilde W$
by~\eqref{eq:zero}. The preceding longest elements for
$P\in\mathcal M(X)$ attain it. We may therefore apply
Theorem~\ref{th:lowest} throughout the directed family
of finite-rank standard parabolics containing one fixed
such $J_P$. The factor tests agree on intersections
by the word property. Each prefix, lower-set comparison,
product and finite cell path takes place in one member
of the family. Consequently the theorem holds on this
level in the whole positive system.

We check that the indicated list gives all maximizing
spherical subsets of $\widetilde S$. For such a subset
$J$, the finite group $\widetilde W_J$ is conjugate in
$W$ into some finite $W_P$ by Section~\ref{sub:weight}.
Split the conjugator into a member of $G$ followed by
one of $\widetilde W$, and replace $J$ by the first
translate. A shortest representative $b$ of the resulting
double coset in $\widetilde W_{J_P}\backslash
\widetilde W/\widetilde W_J$ still satisfies
$b\widetilde W_J b^{-1}\subseteq\widetilde W_{J_P}$.
For $s\in J$, writing $bs=tb$ gives $t\in J_P$
by shortestness on the two sides. Thus $b w_J b^{-1}$
has length $\widetilde\ell(w_J)$, since conjugation
identifies the corresponding simple systems.
But~\eqref{eq:through} gives length
$2\widetilde\ell(b)+\widetilde\ell(w_J)$. Hence $b=1$.
Positivity and the bound give $J=J_P$ and
$P\in\mathcal M(X)$.

Apply the crossed product formulas of
Section~\ref{sub:zero} at this level. They give the
partitions, the projections, the leading trace and
coefficient commutation. The same value on a standard
parabolic follows by the positive parabolic assertion
inside $\widetilde W$ and the formula for its positive
subsystem just used. This proves also that $w_P\in V_X$
if and only if $P\in\mathcal M(X)$. For the assertion
about generators, in the crossed product write
$t_{xg}=t_x[g]$. The ideal generated by $t_{w_P}$
contains $e=t_{\pi_I(w_P)}$. In fact $e^2=e$ and if
$t_{w_P}=e[h]$ then $e[h]([h^{-1}]e)=e$.
For any $g\in G$, $[g]e$ and $e[g^{-1}]$ are themselves
elements of the ring. Their product through $e$ supplies
$[g]e[g^{-1}]$. The last product in the proof of
Theorem~\ref{th:lowest} now gives all basis elements,
with an arbitrary final group component. This uses no
global identity in the leading ring.

For specialization let $I'$ be the zero set of $Y$,
so $I'\subseteq I$ and $\mathcal M(Y)\subseteq\mathcal M(X)$.
A reduced expression in the positive system for $I'$
projects to the positive system for $I$ by dropping
the new zero letters and conjugating subsequent
letters by their accumulated product. The resulting
word is reduced. Its length is the count of letters
positive at $X$, a weight on the first positive system
which agrees with $\widetilde\ell\circ\pi_I$ there
by the count on reduced expressions in $S$.
More explicitly, any reduced expression in $S$ gives
a reduced expression for its first projection, and the
two-stage count on that expression is the original
count outside $I$. The word property then gives the
same count on every expression of the first projection.
Since $\pi_I\pi_{I'}=\pi_I$, a maximizing factor in the
first system projects, up to conjugation by $G$, to
$\pi_I(w_P)$ for $P\in\mathcal M(Y)$. Thus a common
prefix containing a maximizing factor projects to
such a prefix at $X$. This proves the cell containment.
For a fixed zero set the cell data follow from the list,
and the table follows from Proposition~\ref{prop:top}.
Indeed the maximizing fold vectors are precisely the
fold vectors lying in the specified maximizing convex
hull modulo the zero coordinates.

If $\widetilde S$ is finite, use direct products
and Theorem~\ref{th:fintop}. Otherwise fix a maximizing
$J$ and take any $s\in\widetilde S\setminus J$. A
minimal prefix of $s w_J$ must involve $s$. Indeed a
prefix not involving $s$ belongs to $\widetilde W_J$
and would have to equal $w_J$. That would give
$s w_J=w_J t$ for some simple $t$. The word property
gives $t=s$, so $s$ would commute with $w_J$.
Equivalently $w_J$ fixes $\alpha_s$ since $s\notin J$.
The finite longest element sends the positive
$J$-roots to negative ones, while $(\alpha_s,\alpha_j)
\le0$ for all $j\in J$. Hence every such pairing
would vanish, contradicting maximality of $J$.
Infinitely many $s$ therefore require infinitely many
minimal prefixes.
\end{proof}

\begin{example}\label{ex:zerotop}
If $W$ is universal, $I\ne S$ and $W_I$ is infinite, every positive
simple letter has infinitely many conjugates in the
positive simple system. There are then infinitely many
one-sided cells at the top value.
\end{example}

\subsection{Prefixes in the original generating set}\label{sub:ambtop}

Continue with $X\ge0$ and $I$ as above. For a spherical
$P$ write
\[
 A=P\cap I,\qquad G_P=W_A,\qquad d_P=w_P w_A,\qquad
 \ell_+(x)=\widetilde\ell(\pi_I(x)).
\]
The notation $\ell_+$ refers to $X$. It counts letters
outside $I$. The shortest element of $w_P G_P$ is $d_P$.
Both longest elements normalize $G_P$ by finite opposition,
since $I$ is a union of simple classes. In particular
$d_P$ is an involution if nontrivial, has no descents
in $I$ on either side and has every letter of
$P\setminus I$ as a descent on both sides.
We have $\pi_I(d_P)=\pi_I(w_P)$.

We now express the answer using only reduced words in $S$. In the
affine case compare the description via special points in
\cite[Theorem~5.4]{BGAsym}, with inversion to exchange sides.
\begin{theorem}[Ambient prefixes]\label{th:ambient}
For every nonnegative ordered weight,
\[
 V_X=\bigcup_{P\in\mathcal M(X)}
                 \{p\cdot d_P\cdot q:p,q\in W\}.
\]
Every right cell in $V_X$ has a unique shortest element
$a$, and consists of all reduced extensions of $a$ in
$W$. These $a$ are precisely the elements of $V_X$
without proper prefix in $V_X$. If $a=p\cdot d_P$ for
$P\in\mathcal M(X)$ then $p\in W^P$ and
\begin{equation}\label{eq:acone}
                   \mathcal C(a)=\mathcal C(d_P).
\end{equation}
In particular every such $d_P$ is itself a shortest
element. Its right cell consists of all $z$ whose
parabolic prefix in $W_P$ belongs to $d_P G_P$.
\end{theorem}
\begin{proof}
In $W_P$ the elements of weight $X(w_P)$ are exactly
$w_P G_P$. Indeed the complementary factor in the
longest element must have weight zero. Thus a word
for $d=d_P$ of minimum length cannot have a proper
reduced subword of the same weight.

A reduced factor $d$ in a word for $z$ gives, after
projection, a factor $w_{J_P}$ up to $G$-conjugacy.
For the converse, if the projected factor is
$g w_{J_P}g^{-1}$ with preceding part $u\in\widetilde W$,
write $z=p d q$ with $p=u g$. The three positive lengths
add by the projected factorization and the semidirect
product rule. Concatenate reduced expressions and
apply deletion until reduced. No positive letter can
be lost. The remaining subword of $d$ is then reduced
and still of weight $X(w_P)$, so the entire factor
survives. Theorem~\ref{th:alltop} proves the formula.

Take a minimal prefix $y$ in the positive system and
let $a$ be shortest in $yG$. A factorization of $a$
just obtained must end at $d$, since after that factor
only zero letters are possible by minimality of $y$,
and $a$ has no right descent in $I$. Thus $a=p\cdot d$.
A right descent of $p$ in $P\setminus I$ contradicts
additivity. One in $A$ moves through $d$ by opposition
and gives a right descent of $a$ in $I$. Hence $p\in W^P$.

If $z\in R_yG$, the product $a(a^{-1}z)$ adds positive
lengths. Apply deletion again. As before $d$ survives.
The surviving prefix $p'\cdot d$ projects to a prefix
of $\pi_I(z)$ containing a maximizing factor and of
length $\widetilde\ell(y)$. It must be $y$, since
every prefix containing such a factor has the unique
minimal prefix $y$ by Theorem~\ref{th:lowest}.
Shortestness in $yG$ precludes any deletion from $a$.
The other word was reduced. Thus $a$ is a prefix of $z$.
Every extension conversely projects to an extension of
$y$. This proves the description and the minimality test.

If $d q$ adds lengths, its projection is a reduced
extension of $w_{J_P}$. After conjugation by the group
component of $p$, formula~\eqref{eq:through} in the
positive system shows that $\pi_I(aq)$ is an extension
of $y$. Therefore $a$ is a prefix of $a q$,
giving~\eqref{eq:acone}. Finally $w_{J_P}$ is minimal
in the positive system and $d$ is shortest in its
$G$-coset. A parabolic prefix in $W_P$ extends $d$
exactly when it has weight $X(w_P)$, and $d$ is a
prefix of an element exactly when it is a prefix of
that parabolic component, by parabolic factorization.
\end{proof}

\begin{example}\label{ex:ambient}
Let $P=\{s,i\}$ with $m_{si}=4$, $X(i)=0<X(s)$.
Then $d_P=sis$ while $\pi_I(w_P)=sisi$ in the
subsystem with generators $s,isi$. In $W_P$ the
right cell in question is $\{sis,sisi\}$. Adjoin
a letter $t$ of weight strictly between zero and
$2X(s)$, with both new exponents infinite. The cell
through $t sis$ consists of the extensions of $t sis$,
with exactly the continuations of $sis$.
\end{example}

Here is a first consequence for specialization across
coordinate faces. For $Y\to X$ write $\psi$ for the
homomorphism of value groups. A monomial $v^\gamma$
has \emph{primary degree} $\psi(\gamma)$, keeping the
monomials distinct. Write $P_0$ for extraction at primary
degree zero in standard coordinates. Put
$\HH_Y[F]=\bigoplus_{x\in F} A_Y C_x^Y$ for $F\subset W$.

\begin{proposition}[Induced rows across coordinate faces]\label{prop:baserow}
Let $Y\to X$ be a weak specialization of nonnegative
weights. For $P\in\mathcal M(X)$ put $d=d_P$ and
$F=\{d\cdot b:b\in\mathcal C(d)\}$.
Then $F$ is right lower at $Y$ and
\[
 \HH_Y[F]=C_d^Y\HH_Y,\qquad
 \spc(C_d^Y)=C_d^X,\qquad P_0(C_d^Y)=T_d .
\]
The standard products $C_d^Y T_b$ for $b\in\mathcal C(d)$
form a basis of this ideal. It specializes to the right
cell module of $F$ at $X$. The left assertions follow by
inversion.
\end{proposition}
\begin{proof}
Work first in $W_P$. By Theorem~\ref{th:alltop} the
largest level at $X$ there is $D_P=dG_P$.
By Theorem~\ref{th:height} and~\eqref{eq:zerocut}, $D_P$ is two-sided lower at $Y$ and
$P_0(C_z^Y)$ is supported on $D_P$ for every $z\in D_P$.
Here we use only the finite-type hypothesis of
Section~\ref{sub:affinput}, with Section~\ref{sub:zero}
for a zero set. The proof of Theorem~\ref{th:height}
uses neither this assertion nor the results on the
lowest cell. Shortestness of $d$ gives $P_0(C_d^Y)=T_d$.
After specialization the negative primary degrees
remain strictly negative, giving $C_d^X$ by bar
invariance.

Projection onto the standard coordinates on $D_P$ is
an isomorphism from the ideal on $D_P$ to the free
module on these coordinates, by triangularity.
The standard complement in $\HH_{Y,P}$ is stable under
right multiplication by $\HH_{Y,A}$, since it consists
of the other right cosets. Thus $C_d^Y T_g$ for
$g\in G_P$ project to $T_{dg}$ and give a basis.
Induce this right ideal to $W$ by
Section~\ref{sub:parind} and apply Theorem~\ref{th:ambient}.
Indeed $b\in\mathcal C(d)$ is precisely $g\cdot r$
with $g\in G_P$, $r^{-1}\in W^P$. At $X$ the same
basis identifies the specialization with the whole
cell ideal.
\end{proof}

\subsection{When the full partition is finite}\label{sub:count}

The question of finiteness of the one-sided partition
can be decided on the largest level alone. At a signed
weight use the absolute values on simple classes.

In particular this settles the question in \cite[\S4.2]{BelGun}
in the equal-parameter, irreducible infinite nonaffine case. At weight
one a finite exponent between distinct generators makes $D\ge2$,
so every generator then has weight strictly less than $D$.
\begin{theorem}[One-sided finiteness at a given weight]\label{th:count}
For every finite-rank system and nonnegative ordered
weight $X$ the following are equivalent.
\begin{enumerate}
\item There are finitely many right cells in $W$.
\item There are finitely many right cells in $V_X$.
\item In each irreducible infinite nonaffine factor on
which the weight is nonzero, the following parabolic
is finite. Use $S$ and $D=M(X)$ locally in that factor
and put
\[
           H=\{s:X(s)=D\},\qquad K=S\setminus H .
\]
The required parabolic is $W_K$.
\end{enumerate}
The same test applies to left cells. In such a nonaffine
factor with $W_K$ finite, write
\[
 A_s=K\cap s^\perp\quad(s\in H),\qquad
 \epsilon=\begin{cases}1&X(w_K)=D,\\0&X(w_K)<D.\end{cases}
\]
Then $A_s\subseteq I$, and the respective numbers of
right cells in $V_X$ and in $W$ are
\begin{align}
 n_{\rm top}&=\epsilon+
       \sum_{s\in H}\frac{|W_K|-\epsilon|W_I|}{|W_{A_s}|},
       \label{eq:topcount}\\
 n(W,X)&=n(W_K,X)+n_{\rm top}-\epsilon .
       \label{eq:totalcount}
\end{align}
\end{theorem}
\begin{proof}
Take direct products using Section~\ref{sub:affinput}.
A zero weight gives one cell. Finite type is immediate,
and we turn to the affine case.
For an affine system the integral hypothesis holds on every zero set
by Section~\ref{sub:affinput}. The bound in Corollary~\ref{cor:torcount} passes to
ordered weights by Theorem~\ref{th:local} and Lemma~\ref{lem:sign},
applied simultaneously to any finite list of distinct values.
We now use the Noetherian argument in the proof of
\cite[Theorem~18.2, part~(e) of the proof]{LusztigBook}.
After augmentation each level is a subquotient of $\Z W$,
a finitely generated module over the Noetherian group ring
of the finite-index translation lattice. By {\rm(H1)} it is
a direct sum of nonzero right-cell modules. Thus only finitely
many such summands occur on each of the finitely many levels.

Let $W$ now be irreducible infinite
nonaffine and $D>0$.

Suppose (2) holds. By Theorem~\ref{th:ambient},
$W\setminus V_X$ is specified by a Boolean combination
of finitely many root signs. If it is infinite, one
sign pattern occurs infinitely often. Apply
Lemma~\ref{lem:cosetzone} to a maximizing $P$.
The resulting coset contains an element ending in
$w_P$, a contradiction. Thus the complement is finite,
which already gives (1).

If $W_K$ were infinite, $W_I$ would have to be finite
since it is disjoint from $V_X$. The positive system
of $W_K$ from Section~\ref{sub:zero} is then infinite
of finite rank. It is a standard parabolic of
$\widetilde W$ since $I\subseteq K$, and all its simple
weights are strictly smaller than $D$. Choose a minimal
infinite subset $T$ of its simple system. For $|T|=2$
the alternating words avoid all maximizing factors.
For $|T|\ge3$ the same avoidance for infinitely many
elements follows from Lemma~\ref{lem:avoid}, since
the maximum on the proper subsets of $T$ is at most
$D$. The word property excludes factors involving
letters outside $T$. This contradicts finiteness of
the complement by Theorem~\ref{th:alltop}, proving (3).

Suppose (3) holds. A letter $s\in H$ has infinite
exponent with each other positive letter. With a zero
letter it has exponent two or infinity, since a longer
finite braid would contain at least two copies of $s$.
Thus $A_s\subseteq I$. The only braid moves involving
$s$ are commutations with $A_s$. Every element outside
$W_K$ belongs to $V_X$. Within $W_K$ the intersection
with $V_X$ is empty for $\epsilon=0$, and equals
$d_K W_I$ for $\epsilon=1$, by the factor criterion
and the finite longest element. Here $d_K=w_K w_I$.

A shortest prefix in $V_X$ outside $W_K$ must end at
its first letter of $H$. The complete list is
\begin{equation}\label{eq:shortH}
            p s,\qquad s\in H,\quad
 p\in W_K\cap W^{A_s},\qquad p\notin V_X .
\end{equation}
Indeed a terminal descent of $p$ in $A_s$ could move
past $s$. Conversely, in the absence of such a descent
no word for $ps$ moves $s$ to an earlier position,
and a prefix of $p$ cannot belong to $V_X$.
If $\epsilon=1$ the other shortest prefix is $d_K$.
The discarded representatives for each $s$ in this
case count the cosets of $W_{A_s}$ in $W_I$.
This proves~\eqref{eq:topcount}. Cell restriction
to $W_K$ in Section~\ref{sub:parind} now proves
\eqref{eq:totalcount}, as $d_K W_I$ when present is
one parabolic right cell. This also proves the remaining
implications.
\end{proof}

\begin{example}\label{ex:topcount}
Let $m_{ti}=4$, $m_{si}=2$ and $m_{st}=\infty$.
Set $X(i)=0$, $X(t)=1$, $X(s)=b>0$. In $W_{\{t,i\}}$
there are four right cells by the positive system
$A_1\times A_1$. The following counts use
$|W_{A_s}|=2$ for $b\ge2$.
\[
\begin{array}{c|ccc}
 b & b<2&b=2&b>2\\ \hline
 n_{\rm top}&\infty&4&4\\
 n(W,X)&\infty&7&8
\end{array}
\]
In particular the two finite cases have the same
number at the largest value but different total numbers.
\end{example}

\subsection{A uniform neighbourhood of the lowest cell}\label{sub:topref}

The containment in Theorem~\ref{th:alltop} concerns
$V_Y$, which can be a proper subset of $V_X$. We
will control all cells at $Y$ that meet $V_X$, without
any hypothesis on the other levels. The comparison
only needs finitely many strict inequalities. In
particular it can be used when no map between the
two value groups is given.

For nonnegative $X,Y$ with the same zero set $I$,
$X\ne0$, use the fold vectors of
Proposition~\ref{prop:top} and put
\begin{equation}\label{eq:margin}
 \begin{aligned}
 D&=M(X),&
 \theta&=\max\{Y(\lambda):\lambda\in\mathcal F_I,\
                                   X(\lambda)<D\},\\
 &&\nu&=\min\{Y(w_P):P\in\mathcal M(X)\}.
 \end{aligned}
\end{equation}
The zero vector occurs in the maximum defining
$\theta$. We require
\begin{equation}\label{eq:separated}
                         \theta<\nu .
\end{equation}
This holds for every weak specialization $Y\to X$ with
the same zero set, and for all real $Y$ sufficiently
near a real $X$ within its coordinate face. Furthermore
$\mathcal M(Y)\subseteq\mathcal M(X)$ since each
spherical longest element gives a fold vector after
omitting zero coordinates. Thus the comparison leaves
all ties between the old maximizers free to change.

Take first $X>0$, so also $Y>0$. In what follows
maximizing and minimal refer to $X$, and $V=V_X$.
For $z\in V$ let $y(z)$ be its unique minimal prefix
in $V$, and put $k(z)=\ell(y(z))$.
Use $R_y$ for the right $X$-cell of a minimal prefix
$y$, with the span notation of Section~\ref{sub:ambtop}.

\begin{theorem}[Uniform comparison at positive weights]\label{th:topref}
Let $X,Y>0$ satisfy~\eqref{eq:separated}.
Put $U_k=\{z\in V:k(z)\le k\}$ for $k\ge0$,
$U_{-1}=\varnothing$.
\begin{enumerate}
\item The set $V$ is two-sided lower at $Y$, and
$U_k$ is right lower. There is an internal direct sum
of right modules
\begin{equation}\label{eq:rowsplit}
  \HH_Y[U_k]=
    \bigoplus_{\substack{y=p w_J\ \mathrm{minimal}\\\ell(y)\le k}}
                         T_p C_{w_J}^Y\HH_Y .
\end{equation}
Each row of length $k$ can be added to $U_{k-1}$
in any order, with the based isomorphism
\begin{equation}\label{eq:row-section}
 \bigoplus_{\substack{y=p w_J\ \mathrm{minimal}\\\ell(y)=k}}
      C_{w_J}^Y\HH_Y
        \ \longrightarrow\ \HH_Y[U_k]/\HH_Y[U_{k-1}],
 \qquad
 C_{w_J q}^Y\longmapsto C_{y q}^Y\bmod\HH_Y[U_{k-1}].
\end{equation}
In particular every right $Y$-cell meeting $V$ lies
in one right $X$-cell. Deleting $p$ transports the
right $Y$-preorder in that row to the one on $R_{w_J}$.
There are left analogues by inversion.
\item For $y=p w$, $w=w_J$, left multiplication by
$T_y$ has degree at most $Y(w)$ in both the standard
and the canonical basis. At that degree its matrix
sends the index $w q$ to $y q$ with coefficient one,
and is zero on the other indices. For $T_{y^{-1}}$
the matrix there is the transpose. In particular
$y q\sim_L^Y w q$.
\item At every output $z\notin V$ all canonical
structure constants at $Y$ have degree at most
$\theta$. At each $z=y q\in V$ some canonical
structure constant has degree at least $Y(w)\ge\nu$.
Thus the cut between $\theta$ and $\nu$ detects $V$
even without existence of $\ba_Y$ at every index.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $w=w_J$. In the proof of Lemma~\ref{lem:isometry}
we saw that at degree $D$ left multiplication by
$T_y$ at $X$ has precisely the indicated matrix.
Every entry there counts paths with positive leading
coefficient. The unique path at $w q$ crosses the
letters of $p$ after folding all of $w$, so its
weight at $Y$ is $Y(w)$. All paths of smaller
$X$-weight have $Y$-weight at most $\theta$. By
strict negativity off the diagonal, changing the
input and output to the canonical basis preserves
this leading matrix. For the inverse multiplier
use transposition in the standard basis, then
change bases. This proves (2) and the lower bound
in (3), since $T_y$ is a combination of canonical
elements with coefficients of nonpositive degree.

For $h\in W_J\setminus\{w\}$, $q^{-1}\in W^J$,
every fold vector for $T_{p h}T_q$, increased by
the class sum of $h$, belongs to $\mathcal F_\varnothing$.
Indeed in $T_{p w}T_{w q}$ use the term through $h$
in the proof of Corollary~\ref{cor:topsupport}.
The top vector for $[T_h]T_w^2$ is the class sum
of $h$, by the full fold and cyclic symmetry.
These statements can be read in the polynomial
variables $\xi_s=v^{L(s)}-v^{-L(s)}$, one per simple
class. All coefficients are nonnegative, and the
variables are algebraically independent for formal
parameters. Thus no term is lost on regrouping.
By~\eqref{eq:strict} each increased vector has
$X$-weight strictly less than $D$. Consequently
\[
                  \deg_Y(T_{p h}T_q)+Y(h)
                       \le\theta<Y(w).
\]
By the longest element formula this gives
\begin{equation}\label{eq:rowcoeff}
       T_p C_w^Y T_q=T_{y q}
                        +\text{terms of strictly negative degree}.
\end{equation}
The lower terms have smaller length. The same
congruence holds with $T_p C_{w q}^Y$ on the left,
by the expansion on $C_w^Y T_b$ in
Section~\ref{sub:parind}. In particular these vectors
over all $y,q$ are independent.

We prove (1) by induction on $k$. Suppose the earlier
rows span the indicated right ideal $N$ in the canonical
basis at $Y$. For $y=p w$ of length $k$ the element
$(\overline{T_p}-T_p)C_w^Y$ is in $N$. Indeed it is a
combination of $T_r C_w^Y$ for $\ell(r)<\ell(p)$.
Removing parabolic suffixes and using the induced left
ideal on $C_w^Y$ expresses these in $C_{r' w}^Y$,
$r'\in W^J$, $\ell(r')<\ell(p)$. Every $r'w$ belongs
to $V$ and has length less than $k$. Hence
$\overline{T_p C_{wq}^Y}-T_p C_{wq}^Y$ also lies
in $N$, which is a right ideal. Modulo $N$ the vector
$T_p C_{w q}^Y$ is bar invariant. Its difference from
$C_{y q}^Y$ has strictly negative canonical coefficients
by~\eqref{eq:rowcoeff}. Each such coefficient outside
$N$ is bar invariant and therefore zero. This proves
both module formulas by induction. The sum is direct
by the independence above. The union is right lower
and stable under inversion. A right path between
indices of one row cannot leave that row and return,
by the order of addition of the rows. Thus the
preorder on the section gives the restricted preorder.

Finally pass to the quotient by $\HH_Y[V]$. By
\eqref{eq:rowcoeff} the standard elements outside
$V$ give a basis there. Removing a standard index
in $V$ replaces it by shorter terms of negative
degree. The two transitions to and from the remaining
canonical basis have nonpositive degrees. In the
product of two remaining standard elements all
paths have $X$-weight less than $D$, by
Corollary~\ref{cor:topsupport}. The resulting bound
$\theta$ survives the reductions and both transitions.
Products with a canonical input in $V$ vanish in
the quotient. This proves (3).
\end{proof}

\begin{corollary}[Uniform comparison on a coordinate face]\label{cor:topref}
Let $X,Y$ be nonnegative with the same zero set $I$,
$X\ne0$, and suppose~\eqref{eq:separated}. Use Theorem~\ref{th:alltop}
and write $y=p w$ for a minimal prefix in the
positive system, $w$ a maximizing longest element
there.
\begin{enumerate}
\item Every $Y$-cell meeting $V_X$ lies in a single
$X$-cell on the same side, and $V_X$ is two-sided
lower at $Y$. The right preorder at $Y$ on $R_y G$
is transported from $R_w G$ by $w q g\mapsto y q g$.
The section of this row is $\widetilde C_w^Y\HH_Y$.
It specializes to the right cell module of $R_y G$
at $X$ under a weak specialization $Y\to X$, and the
two modules agree after augmentation for arbitrary
$Y$ as above. In either case a finite filtration in
the row by right $Y$-lower sets with successive
differences consisting of incomparable cells gives
a filtration by the corresponding sums of specialized
modules.
\item The cell $R_y G$ stays a single right $Y$-cell
if and only if $w$ still maximizes at $Y$. In that
case the cell belongs to $V_Y$.
\item For $z=p w q g\in R_y G$ one has
\begin{equation}\label{eq:trimboth}
       z\sim_L^Y w q g,\qquad
       z^{-1}\sim_R^Y (w q g)^{-1}.
\end{equation}
The degree separation in Theorem~\ref{th:topref}{\rm(3)}
holds on $W$ with the same $\theta,\nu$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the positive system collect the letters by their
original simple classes. Its fold vectors occur in
$\mathcal F_I$. Indeed the standard multiplication
there is the restriction of the multiplication in
$W$ by Section~\ref{sub:zero}, also with independent
variables $\xi_s$ for the positive classes. All
its maximizing longest elements at $X$ have class
sums given, modulo $I$, by the maximizing $w_P$
by Theorem~\ref{th:alltop}. Hence the strict
inequalities used in the preceding proof hold with
the same bounds. Each argument takes place in a
finite-rank parabolic containing a fixed maximizer
at $Y$ and hence at $X$. One can use the directed
union since the conditions on reduced factors and
minimal prefixes agree on intersections.

Apply Theorem~\ref{th:topref} and adjoin $G$ on
the right by~\eqref{eq:zero}. The length in the
row filtration is taken in the positive system.
Each summand extends freely over $g\in G$. The
section is induced from the line on which the
generators of the maximizing finite parabolic act
by $v^{Y(s)}$, first within the positive system and
then to $W$. Thus specialization, or augmentation
at both weights, identifies the module with the
one given by Theorem~\ref{th:lowest} at $X$. The
filtration assertion follows since each section on
a canonical subset is free over the coefficient
ring. Formula~\eqref{eq:trimboth} follows from
part (2) of the theorem and~\eqref{eq:zero}, which
also preserves the bounds on the structure constants.

If $w$ still maximizes, the prefix $y$ remains minimal
since the set of maximizing factors can only shrink.
Conversely if $R_yG$ stays a cell, so does $R_wG$
by (1). Complete $w$ to the longest element of its
coset modulo a maximizing parabolic at $Y$ in the
positive system. The result has prefix $w$ and lies
in $V_Y$. Thus $w\in V_Y$, proving (2).
\end{proof}

\roomfor{5}
\begin{corollary}[Generation tests for the first level]\label{cor:topgen}
Consider all refinements of $X$ with the same zero
set $I$ which are injective on the lattice of the
remaining simple classes. In taking the join of their
right cell equivalences on $V_X$, it suffices to test
generation on the finitely many right cells
$R_{w_{J_P}}G$, $P\in\mathcal M(X)$. A test can fail
only if the simple class sum of $w_P$, modulo the zero
classes, is a nonvertex of the convex hull in
Proposition~\ref{prop:top}. In a failing cell a shortest
element of the positive system outside the generated
class of $w=w_{J_P}$ begins in $w$ and ends in a
maximizing longest element. No proper prefix of that
element contains a maximizing factor with vertex
class sum.
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:topref}(1) simultaneously for
all the refinements. Conjugation by $G$ on the positive
system preserves each weight. Thus one representative
per listed type suffices. A vertex can be strictly
exposed by a real linear functional on the remaining
classes, chosen injective on the lattice by perturbation.
Use that functional lexicographically after $X$ and
apply Corollary~\ref{cor:topref}(2).

For the last assertion invert a shortest counterexample,
take its minimal prefix in the positive system and apply
\eqref{eq:trimboth}. Unless the original word already
ends in a maximizing longest element, this removes a
nonempty suffix without changing its right cell in any
refinement. If a proper prefix contains a vertex factor,
choose a refinement preserving that factor. The prefix
and the word are then in the lowest cell at that refinement
and are right equivalent there. Both shortenings contradict
minimality, since by (1) the shorter word remains in the
same right cell at $X$.
\end{proof}

When $I=\varnothing$ and A(a) holds, the join just used
is the join of the incident chamber relations. In fact
a generic refinement specifies an incident chamber by
the signs of its defining forms. Conversely, follow $X$
by a generic point of each incident chamber in lexicographic
order. With nonempty $I$ the test stays within the
coordinate face and does not claim generation by the
ambient chambers.

\subsection{Turning on zero parameters}\label{sub:newpositive}

We next let $X\ge0$ be nonzero with zero set $I$ and
consider an arbitrary positive weight $Y$. Write
$m_j(w)$ for the number of occurrences of a simple class
$j$ in a reduced word. The new condition is
\begin{equation}\label{eq:once}
              m_j(w_P)\le1
       \qquad(P\in\mathcal M(X),\ j\in\bar I),
\end{equation}
where $\bar I$ consists of the classes in $I$. In
particular the zero letters in any such $P$ commute
with every other letter of $P$. In fact a finite braid
of length at least three is a prefix of $w_P$ and
may begin with either letter. Put $K=P\setminus I$.
Then $d_P=w_K$. The elements of $P\cap I$ are
pairwise in different simple classes, also in $W$.

For a subset $A\subseteq\bar I$ write $\epsilon_A$
for the weight which is one on its classes and zero
elsewhere. Write
\[
         Z_A=(X,\epsilon_A)
\]
in the lexicographic order. A fold vector in the next
lemma counts all folds, including at letters in $I$.
It is computed with all parameters positive.

\begin{lemma}[The classes at the additional folds]\label{lem:additional}
Assume~\eqref{eq:once}. Suppose a path in
$T_u T_v$ with output $z$ has fold vector $\lambda$
with $X(\lambda)=D=M(X)$. Then the coordinates of
$\lambda$ on $\bar I$ belong to $\{0,1\}$. Let $A$
be the set on which they are one.
\begin{enumerate}
\item One has $M(Z_A)=(D,|A|)$. Each of $u,v,z$
lies in $V_{Z_A}\subseteq V_X$. If $A\ne\varnothing$
none of them can be a minimal prefix in $V_X$.
\item Project onto the classes outside $I$ and write
$\lambda^+$ for the projection of $\lambda$. Then
$\lambda^+$ lies in the convex hull
\begin{equation}\label{eq:activepoly}
       \mathcal P_X=\operatorname{conv}
       \{m^+(w_P):P\in\mathcal M(X)\},
       \qquad m^+(w)=(m_j(w))_{j\notin\bar I}.
\end{equation}
If $\lambda^+$ is a vertex, choose $\eta$ vanishing
on $I$ and strictly exposing this vertex on $\mathcal P_X$.
For $Z=(X,\eta,\epsilon_A)$ the three indices lie
in $V_Z$. Each has a factor $w_U$ with
$U\in\mathcal M(X)$ and class sum $\lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a class $j\in\bar I$ first use the positive weight
$(X,\epsilon_{\{j\}},\ell)$. The second component of
its maximum is at most one by~\eqref{eq:once}. This
proves the coordinate bound. At $Z_A$ the path is
still available, since every letter of weight zero
there was crossed. The second component is at most
$|A|$ and the path attains it. Use
Proposition~\ref{prop:top}, Theorems~\ref{th:lowest}
and~\ref{th:alltop}, and the crossed product
\eqref{eq:zero} for all three indices. Any maximizing
$P$ at $Z_A$ maximizes at $X$ and contains one letter
in every class of $A$. Its shortest representative at
$Z_A$ is
\[
       w_{P\setminus I}\prod_{\substack{i\in P\\\bar i\in A}}i .
\]
For $A\ne\varnothing$ a word containing this factor
has a proper prefix in $V_X$ by Theorem~\ref{th:ambient}.

For every linear form $\eta$ on the remaining classes
use $(X,\eta,\ell)$ and the sharp bound. This gives
$\eta(\lambda^+)\le\max_{\mathcal P_X}\eta$, proving
membership. When $\eta$ exposes $\lambda^+$, use $Z$
as in (2). The same path attains the maximum since it
attains the first two coordinates and uses all $|A|$
available folds in the last one. The formula for the
shortest representative at a maximizing $P$ is the same
as above. Its letters outside $I$ have class sum
$\lambda^+$. Deleting the remaining zero generators
from $P$ gives the required $U$. Apply
Theorem~\ref{th:ambient} again.
\end{proof}

For the rest of this subsection take the bounds
\begin{equation}\label{eq:zeromargin}
 \theta=\max\{Y(\lambda):\lambda\in\mathcal F_\varnothing,\
                                      X(\lambda)<D\},
 \qquad \nu=\min_{P\in\mathcal M(X)}Y(d_P).
\end{equation}
Thus the minimum is taken before appending any letters
from $I$. Again $\theta<\nu$ for weak refinements and
for all positive real weights sufficiently close to a
real $X$.

Bonnaf\'e and Guilhot \cite[\S6]{BGAsym} study the affine transition
from a zero parameter to small positive parameters. Our hypotheses
below are a multiplicity restriction and a strict inequality between
two weights. They also give a comparison of the row modules.
\begin{theorem}[Refinement across coordinate faces]\label{th:once}
Under~\eqref{eq:once} and $\theta<\nu$ the conclusions
of Theorem~\ref{th:topref} hold for $V_X$ with its
ambient minimal prefixes $y=p w$ of
Theorem~\ref{th:ambient}, using $w=d_P$.
In particular all three partitions refine on $V_X$.

The right ideal attached to a row, as a section of
\eqref{eq:rowsplit}, specializes to the corresponding
$X$-cell module if $Y\to X$. The same holds for the
whole two-sided ideal on $V_X$, with both actions
and its multiplication. For arbitrary $Y$ satisfying
the inequalities these comparisons hold after
augmentation at both parameters.
\end{theorem}
\begin{proof}
Fix $y=p w$, $w=w_K=d_P$. At $X$, degree-$D$ left
multiplication by $T_y$ is the partial permutation
sending $w q$ to $y q$ for $q\in\mathcal C(w)$ and
zero elsewhere. Here are details for the possible
zero letters in $p$. Write $y=\pi_I(y)g$. The
minimal prefix $\pi_I(y)$ in the positive system
ends in $g w g^{-1}$ by the proof of
Theorem~\ref{th:ambient}. Since $w$ has no zero
letters, Lemma~\ref{lem:isometry} and the crossed
product give
\[
                 t_{y^{-1}}t_y=t_w .
\]
Left multiplication by $t_w$ is projection onto
elements beginning with $w$, by the full fold.
The full fold on $w$ followed by crossing $p$ gives
the coefficient one at $y q$ by~\eqref{eq:acone}
and the norm identity. This proves the assertion.

In the positive calculation any path of $X$-weight
$D$ with input $y$ has no fold on $I$, by
Lemma~\ref{lem:additional}(1). Thus these paths
are precisely the ones just counted, and their
$Y$-weights are $Y(w)$. Every other path has weight
at most $\theta$. The same holds for the transpose.
Also, every path with an input outside $V_X$ has
weight at most $\theta$ by that lemma.
For $h\in W_K\setminus\{w\}$ use the term through
$h$ in $T_{p w} T_{w q}$ as in the proof of
Theorem~\ref{th:topref}. The contribution through
$w$ already gives the unique path of $X$-weight $D$.
Thus the vectors increased by the class sum of $h$
all have $X$-weight less than $D$, and
\[
                    \deg_Y(T_{p h}T_q)+Y(h)\le\theta .
\]
This proves~\eqref{eq:rowcoeff} with the present $w$.
The bar induction, the module formulas and the
quotient argument in Theorem~\ref{th:topref} now
apply unchanged. The only parabolic used for the
induction is $W_K$, on which $X$ and $Y$ are positive.

The same direct sum and basis hold at $X$ itself.
Indeed the argument for~\eqref{eq:rowcoeff} uses
just the unique path at $X$ and the strict bound on
all other contributions. The basis
$T_p C_w^Y T_q$ of each summand specializes to that
at $X$ by the longest element formula, or to the same
basis at augmentation. This gives the assertions on
the entire ideal and on its sections. Each row at
$X$ is already a right cell and is right lower, by
Theorem~\ref{th:alltop} and~\eqref{eq:zero}.
\end{proof}

\begin{corollary}[A partial change of zero set]\label{cor:outside}
Suppose $Y$ is nonnegative with zero set $I'\subseteq I$. It suffices
to impose~\eqref{eq:once} on classes in $I\setminus I'$
only. Replace $\mathcal F_\varnothing$ by
$\mathcal F_{I'}$ in~\eqref{eq:zeromargin}, and in
$\nu$ count just the letters outside $I$, so that
\[
           \nu=\min_{P\in\mathcal M(X)}
                     \sum_{j\notin\bar I}m_j(w_P)Y(j).
\]
If $\theta<\nu$, $V_X$ is two-sided lower at $Y$,
all three partitions refine there, and the bounds
$\theta,\nu$ in Theorem~\ref{th:topref}{\rm(3)}
separate the two parts of the group. The module
comparisons in Theorem~\ref{th:once} hold as well.
They hold for all nonnegative weak refinements subject to
the stated multiplicity condition and, at real $X$, for all
sufficiently close nonnegative real weights satisfying that condition.
\end{corollary}
\begin{proof}
First pass to the positive system for $I'$ and work
there with the two induced weights. The simple
generators are conjugated by $W_{I'}$, so retain
their original class labels. The sharp bound for
$(X,\epsilon_{\{j\}})$ in $W$, for $j$ newly
positive, implies the same bound on the positive
system for $I'$, by~\eqref{eq:zero}. Consequently
every spherical longest element there of $X$-weight
$D$ has at most one occurrence of each newly positive
class. Indeed its weight for this pair of parameters
is attained by the finite parabolic calculation.
The letters positive at $X$ in such a maximizing
parabolic belong to the final positive simple system
for $I$, and its other letters commute with them.
The longest element on the positive letters thus
maximizes there. Its class sum is one of the ones in
\eqref{eq:activepoly} by Theorem~\ref{th:alltop}.
The fold vectors lie in $\mathcal F_{I'}$ as in
Corollary~\ref{cor:topref}.

Apply Theorem~\ref{th:once} on finite-rank parabolics
of the first positive system containing a fixed
maximizing factor for $X$. In this use we may group
simple classes according to their original labels,
since the occurrence bounds are on the grouped
counts. The factor descriptions and the shortest
prefixes agree on these parabolics. Take their union
and use the crossed product by $W_{I'}$ as in
Corollary~\ref{cor:topref}.
Here the row sections are first formed in the positive system
for $I'$, using its own length, and then extended by $W_{I'}$.
For the entire ideal the identification in standard coordinates
is $W_{I'}$-equivariant, so the crossed product also preserves
the specialized multiplication.
All the strict comparisons
hold under weak refinement. For real weights use
finiteness of all the comparison lists over the
possible zero sets.
\end{proof}

\roomfor{6}
The nonnegativity restriction is needed for the degree bounds.
In $I_2(\infty)$ take $(X(s),X(t))=(1,0)$ and
$(Y(s),Y(t))=(1,-\varepsilon)$ with $0<\varepsilon<1$.
The fold vectors are zero and the two single letters, giving
$\theta=0<\nu=1$. Yet $t\notin V_X$ and
$(C_t^Y)^2=-(v^\varepsilon+v^{-\varepsilon})C_t^Y$,
of coefficient degree $\varepsilon>\theta$.

\begin{example}\label{ex:actual}
Let $W$ be the free product of an $A_2$ on
$r,t$, an $A_1$ on $s$ and an $A_1$ on $i$.
Put $X(r)=X(t)=1$, $X(s)=3$ and $X(i)=0$.
The maximizers are $\{r,t\}$ and $\{s\}$.
For positive $Y$ set $a=Y(r)=Y(t)$, $b=Y(s)$,
$c=Y(i)$. Each path folds in at most one free
factor. Indeed after a fold the corresponding block
cannot disappear during that block. For an input
syllable $x$ and a multiplying syllable $y$, the
identity coefficient is $\delta_{x,y^{-1}}$. When
nonzero it is already supplied by the path with no
fold, so every folded path leaves a nonidentity
syllable by positivity. All subsequent blocks then cross with
addition of lengths. Thus $\theta=\max(2a,c)$,
$\nu=\min(3a,b)$. Throughout
$\max(2a,c)<\min(3a,b)$ the old highest layer
is lower, even when $c>0$ and $b\ne3a$.
The whole argument allows infinitely many one-sided
cells in that layer.
\end{example}

\subsection{A bounded number of chamber steps}\label{sub:topgenerate}

Keep~\eqref{eq:once}. For each vertex $\alpha$ of
$\mathcal P_X$ put
\begin{equation}\label{eq:alphalist}
 \mathcal B_\alpha=
 \left\{\{\bar i:i\in P\cap I\}: P\in\mathcal M(X),\
                               m^+(w_P)=\alpha\right\},
 \qquad b_\alpha=|\mathcal B_\alpha|.
\end{equation}
This family contains the empty set and is closed
under subsets, by commutation. Choose a real form
$\eta_\alpha$ as in Lemma~\ref{lem:additional}(2)
and a positive real weight $\zeta$ injective on
$\Lambda$. For $A\in\mathcal B_\alpha$ set
\[
          Z_{\alpha,A}=(X,\eta_\alpha,\epsilon_A),
    \qquad Y_{\alpha,A}=(Z_{\alpha,A},\zeta).
\]
In particular each $Y_{\alpha,A}$ is positive and
injective. For any $x$ let $\mathcal B_\alpha(x)$
consist of those $A$ in~\eqref{eq:alphalist} for
which $x$ has a factor $w_P$ as there. Then
\begin{equation}\label{eq:betafactor}
       A\in\mathcal B_\alpha(x)
               \quad\Longleftrightarrow\quad
                     x\in V_{Z_{\alpha,A}} .
\end{equation}
Indeed the maximizers at this weight have positive
class sum $\alpha$ on the old positive coordinates
and include every class in $A$. Their shortest
representatives omit precisely the old zero letters
outside $A$, by Theorem~\ref{th:ambient}.

\begin{theorem}[Generation on rows with a vertex class sum]\label{th:genvertex}
Let $y=p d_P$ be a minimal prefix at $X$ with
$\alpha=m^+(w_P)$ a vertex. Every element of its
right cell can be joined to $y$ using at most
$b_\alpha$ right cell equivalences, each at one of
the $Y_{\alpha,A}$, and at most $b_\alpha-1$ right
translations by $W_I$. The intermediate endpoints
can all be taken to be prefixes of the initial
element. Use inversion for left cells.

If every $m^+(w_P)$ in~\eqref{eq:activepoly} is a
vertex, the three generation equalities hold on
$V_X$ using positive injective refinements and zero
translations. It suffices to take the displayed list
of at most $\sum_\alpha b_\alpha$ weights. At real
$X$ they can be replaced by positive injective real
weights in any prescribed neighbourhood, avoiding
any prescribed finite set of proper rational
hyperplanes.
\end{theorem}
\begin{proof}
Fix $x$ in this row. We have
$\varnothing\in\mathcal B_\alpha(x)$.
Choose an inclusion-maximal $A\in\mathcal B_\alpha(x)$
and abbreviate $Z=Z_{\alpha,A}$, $Y=Y_{\alpha,A}$.
By~\eqref{eq:betafactor} and Theorem~\ref{th:ambient}
write $x=a\cdot q$ where $a=r\cdot w$ is its minimal
prefix at $Z$, with $w=w_U$ having class sum
$(\alpha,1_A)$ in the old positive and zero coordinates.
Here $1_A$ is the indicator vector of $A$.
We claim
\begin{equation}\label{eq:singleA}
                           x\sim_R^Y a .
\end{equation}
The hypotheses of Theorem~\ref{th:once} hold also
for $Z,Y$, since $\mathcal M(Z)\subseteq\mathcal M(X)$.
The row isomorphism reduces the claim to
$w q\sim_R^Y w$.

Consider right multiplication by $T_{(w q)^{-1}}$
on all standard elements. Every path has $Z$-weight
at most $M(Z)=Z(w)$. In a path attaining this bound,
the old positive part is $\alpha$ and the newly
folded classes include all of $A$. These assertions
use Lemma~\ref{lem:additional} and strict exposure.
If a larger set $A'$ occurs, the same lemma gives
a corresponding factor in $(w q)^{-1}$, hence in
$x$, contrary to the choice of $A$. Therefore all
paths at the bound have the class sum of $w$, and
the whole operator has degree at most $Y(w)$.
At input $w q$ the coefficient of $v^{Y(w)}$
in the coordinate of $T_w$ is one by cyclicity
and the unique full fold in $T_w T_{w q}$.
This leading coefficient survives the change
to canonical bases. This gives the return
to $w$, proving~\eqref{eq:singleA}.

If $A=\varnothing$, the original $y$ belongs to
$V_Z$ and has no shorter prefix there since
$V_Z\subseteq V_X$. Hence $a=y$. Otherwise commute
the letters in $A$ to the end of $w$ and remove
them by one right translation. The result $a'$
is a proper prefix of $a$ still in $V_X$. It lies
in the original row and has
$\mathcal B_\alpha(a')\subsetneq\mathcal B_\alpha(x)$,
since membership of $A$ would contradict minimality
of $a$ at $Z$. This proves the bounds by induction.

If all the indicated sums are vertices, the row
comparisons give the two one-sided equalities by
Theorem~\ref{th:once}. The lowest two-sided cell at
$X$ is generated by its one-sided relations by
Theorem~\ref{th:alltop}. This proves the two-sided
claim as well. For the real version, every comparison
in the proof is among the finitely many fold vectors
and spherical class sums, including those with the
temporarily zero letters omitted. Preserve the signs
of their differences at each $Y_{\alpha,A}$ by small
successive real perturbations of $X$. The inequalities
for both uses of Theorem~\ref{th:once} and the operator
bound in~\eqref{eq:singleA} are then unchanged.
The open conditions permit a final injective choice
off the additional hyperplanes.
\end{proof}

In particular when A(a) holds this proves the corresponding
part of A(b) on the stated rows. An injective refinement
determines an incident chamber, and conversely the
lexicographic lift from an incident chamber in the
positive orthant suffices, with signs changed on the
original zero coordinates when needed.

\begin{example}\label{ex:twoadded}
Take $r,s$ with $m_{rs}=3$, and $i,j$ commuting
with $r,s$ but having $m_{ij}=\infty$. Add $t$ with
exponent four with each of these generators. Give
$r,s$ weight one, $t$ weight $1/4$ and $i,j$ weight
zero. A triple through $t$ and two of the other
letters is infinite by the rank-three classification
in \cite[\S\S1.11--1.15]{LusztigBook}. The pairs
through $t$ have longest weight at most $5/2$.
Writing $w=rsr$, the maximizing longest elements
are therefore
\[
                      w,\qquad w i,\qquad w j .
\]
There is one vertex $\alpha$, with $b_\alpha=3$.
The three choices give priority to neither new letter,
to $i$, or to $j$. The bounds on the numbers of
steps are independent of the initial word length
and of the row. There are infinitely many such rows
by Theorem~\ref{th:count}. Indeed the diagram is
irreducible of infinite nonaffine type and no simple
reflection has weight three.
\end{example}

\subsection{All the levels into which the lowest cell separates}\label{sub:upper}

A further finite condition lets us recover the complete
cell structure near $X$ on $V_X$, including the layers
strictly below the new maximum in numerical value.
Keep~\eqref{eq:once}. For $\lambda$ as in
Lemma~\ref{lem:additional} write $F(\lambda)$ for the
smallest face of $\mathcal P_X$ containing $\lambda^+$.
In particular the polytope itself is allowed as a face.
Set
\[
 \mathcal D_X=\{\lambda\in\mathcal F_\varnothing:X(\lambda)=D\}.
\]
For $U\in\mathcal M(X)$ put $\sigma(U)=\sum_{s\in U}\bar s$
and $\mu_U=m(w_U)$. We impose the following test only
on those $U$ having some irreducible component other
than $A_1$ or $A_2$. In the test $\sigma(U)\le\lambda$
means the coordinatewise inequality. For
$\lambda,\beta\in\mathcal D_X$ put $\mu=\mu_U$ and require
\begin{equation}\label{eq:vertexcondition}
 \begin{gathered}
   \sigma(U)\le\lambda,\qquad \mu\ne\lambda,\qquad
   \lambda|_{\bar I}=\beta|_{\bar I}=\mu|_{\bar I},\qquad
   \mu^+,\beta^+\in F(\lambda)\\
    {}\Longrightarrow\quad
     \beta^+\text{ is a vertex of }\mathcal P_X
     \quad\text{or}\quad
     \beta-\lambda\in\mathbb Q_{\ge0}(\mu-\lambda).
 \end{gathered}
\end{equation}
For a test using only the finite parabolics one may
replace $\mathcal D_X$ by all vectors with projection
a lattice point of $\mathcal P_X$ and omitted
coordinates in $\{0,1\}$. It suffices, for example,
that the lattice points other than vertices lie in the
relative interiors of distinct faces, no one of these
faces containing another. Indeed a vertex $\lambda^+$
forces $\mu=\lambda$ in the first line, and for any
other $\lambda^+$ the only possible nonvertex
$\beta^+$ in its face is $\lambda^+$ itself.
If all the maximizing $U$ are products of $A_1$
and $A_2$, the test is empty regardless of how many
nonvertices occur. We use the first two factors
in the power argument of Theorem~\ref{th:pattern}
to prove this assertion.
Use the region $\mathscr U_X$ of all nonnegative $L$
positive off $I$ and satisfying
\begin{equation}\label{eq:upperregion}
 \theta_L=\max_{\substack{\lambda\in\mathcal F_\varnothing\\
                              X(\lambda)<D}} L(\lambda)
               <\min_{P\in\mathcal M(X)} L(d_P).
\end{equation}
This is a neighbourhood in the nonnegative orthant
for real $X$, and contains every nonnegative weak
refinement for ordered $X$. Use the full fold list
also for $L$ with some zero coordinates. For $x\in V_X$
put
\begin{equation}\label{eq:upperfactor}
 f_L(x)=\max\{L(w_P):P\in\mathcal M(X),\
                    w_P\text{ a factor of }x\}.
\end{equation}
Put $f_L(x)=0$ on the complement. In the maximum one
may require $L|_P>0$, since letters of $L$-weight zero
in $P$ commute with all the others and can be omitted.
Every $x\in V_X$ has at least one factor $d_P$ by
Theorem~\ref{th:ambient}. Thus $f_L>\theta_L$ there.
The function is invariant under inversion and weakly
increasing on passing from a factor to the whole word.

\begin{lemma}[A comparison for two inputs]\label{lem:upperpair}
Assume~\eqref{eq:once} and~\eqref{eq:vertexcondition}.
Let $\lambda\in\mathcal D_X$ occur in $T_aT_b$ with
output $z$. Then all three indices belong to $V_X$.
There is a longest factor $w_U$ of $b$, $U\in\mathcal M(X)$,
with class sum $\mu$, such that
\begin{equation}\label{eq:mixture}
       n\lambda=r\mu+\sum_{i=1}^{n-r}m(w_{P_i}),
  \qquad w_{P_i}\text{ a factor of }a,\qquad
              P_i\in\mathcal M(X),\quad n\ge r\ge1 .
\end{equation}
All summands agree with $\lambda$ on $\bar I$.
The same statements hold after interchanging the
inputs, by inversion. Consequently, if
$f_L(a),f_L(b)\le N$ and $L(\lambda)\ge N$, then
\[
          L(\lambda)=f_L(a)=f_L(b)=L(w_U)=N.
\]
\end{lemma}
\begin{proof}
Let $A$ be the set of additional folds of
Lemma~\ref{lem:additional}. Work at $Z_A=(X,\epsilon_A)$.
Our path is maximal at this weight and all three
indices belong to $V_{Z_A}\subseteq V_X$. Use the
positive system with zero group $G'$ generated by the
letters in $I$ outside the classes $A$. Denote its
projection by $\pi'$. Write $a=a_0 g$ with $a_0=\pi'(a)$,
$g\in G'$. The standard product in~\eqref{eq:zero} uses
\[
                  T_{a_0}T_{g\pi'(b)g^{-1}}
\]
in this system, with the original class labels. This
holds as an identity of fold polynomials on the retained
classes. Indeed a fixed reduced expression projects
to a reduced expression, crossing all letters of
$G'$ and conjugating the other letters as in
Section~\ref{sub:zero}. The prescriptions with these
fold counts correspond with multiplicities.

Apply Theorem~\ref{th:pattern} to this prescription,
in a finite-rank parabolic containing the two inputs.
Its maximum is the global maximum at $Z_A$, because
our path already attains it. The shortest allowed input
is $u w_J$. By Theorem~\ref{th:alltop} the element
$w_J$ is a $G'$-conjugate of a longest element $w_U$
with $U\in\mathcal M(X)$, including exactly the classes
$A$ from $\bar I$. Here the remaining zero letters
were omitted using~\eqref{eq:once}. The factor of the
projected input lifts to a factor $w_U$ of $b$ by
the deletion argument in Theorem~\ref{th:ambient}.
The number of letters outside the zero set of $Z_A$
preceding this factor is $\widetilde\ell(u)$, where
length is taken in the present positive system.

In~\eqref{eq:roundtrip} each $\lambda_i$ is maximal
at $Z_A$. It occurs for the original multiplier $a$
by~\eqref{eq:zero}, since the conjugated input runs
through the whole positive system. Each $\lambda_i$
therefore belongs to $\mathcal D_X$ and has the same
indicator $1_A$ on $\bar I$ by~\eqref{eq:once} and
Lemma~\ref{lem:additional}. The same holds for
$\mu=m(w_U)$. The projected identity is a convex
combination in $\mathcal P_X$, so all summands lie
in $F(\lambda)$ after projection. We will keep
the first term $\lambda_1$ of the sum separate.
For a fixed $a$ and indicator $1_A$ let
$\mathcal W(a)$ be the class sums $m(w_P)$ of
maximizing longest factors of $a$ with this indicator.
Let $\mathcal Q(a)$ be the vectors of $\mathcal D_X$
with the same indicator occurring in either
$T_{a^{-1}}T_a$ or $T_a T_{a^{-1}}$. Both sets are
unchanged under inversion. We have
\[
        \sigma(U)\le\lambda,\qquad \lambda_1\in\mathcal Q(a).
\]
Indeed $J$ is the conjugate simple system on $U$.
In the crossed product for $Z_A$ write $a=a_0g$ as above. Then
\[
 T_{a^{-1}}T_a
   =T_{g^{-1}}\widetilde T_{a_0^{-1}}\widetilde T_{a_0}T_g .
\]
Here a tilde denotes the standard basis in the positive system.
Every omitted letter is crossed and conjugation by $g^{-1}$ preserves
the original class labels. Thus the vector $\lambda_1$ from the first
square in Theorem~\ref{th:pattern} occurs in the indicated original
square, with the same fold counts.

We claim that $\lambda$ is a rational convex
combination of $\mu$, members of $\mathcal W(a)$
and $\lambda_1$, with strictly positive coefficient
on $\mu$. If $\mu=\lambda$ this is immediate.
For $U$ with only components $A_1,A_2$ use $k=1$
in~\eqref{eq:roundtrip}, so $2\lambda=\mu+\lambda_1$.
Otherwise consider each $\lambda_i$ with $i>1$.
When its projection is a vertex it belongs to
$\mathcal W(a)$ by Lemma~\ref{lem:additional}(2).
In the remaining cases~\eqref{eq:vertexcondition}
gives $\lambda_i=(1-t_i)\lambda+t_i\mu$ with
$t_i\ge0$ rational. Moving the terms in $\lambda$
to the left leaves coefficient $1+\sum t_i>0$
on $\mu$ and coefficient one on $\lambda_1$.
Division by the sum of the coefficients gives the claim.

Now apply the claim to \emph{each} element of
$\mathcal Q(a)$, using the square in which it occurs.
In that application $\mu$ itself belongs to
$\mathcal W(a)$, since the second input is $a$ or
$a^{-1}$. Thus
\[
             \mathcal Q(a)\subseteq
                      \operatorname{conv}\mathcal W(a).
\]
Indeed if the left side is nonempty so is the right
side. A linear functional strictly exceeding its
maximum on $\mathcal W(a)$ somewhere on $\mathcal Q(a)$
would contradict the claim at a maximizing element
of the latter finite set. The convex coefficients
can be taken rational by using an affinely independent
subset. Substituting for $\lambda_1$ in the original
combination and clearing denominators proves~\eqref{eq:mixture}.
In the equality test every summand has value at most
$N$. The positive coefficient on $\mu$ forces
$L(\mu)=f_L(b)=N$, and the interchanged statement
gives the assertion for $a$.
\end{proof}

\begin{lemma}[A longest factor at each upper degree]\label{lem:upperfactor}
Let $L\in\mathscr U_X$ and $f=f_L$. Under the same
assumptions, whenever $f(a),f(b)\le N$ with
$N>\theta_L$, all fold vectors of $T_aT_b$ have
$L$-weight at most $N$, even if folds at $L$-zero
letters are counted formally. Equality requires
$f(a)=f(b)=N$.

Suppose $f(y)=N$ and every proper prefix of $y$ has
smaller value. Then $y=p\cdot w$ for a unique
$w=w_K$, $K\in\mathcal M(X)$, with $L(w)=N$ and
$L|_K>0$. At degree $N$ left multiplication by
$T_y$ on standard inputs of value at most $N$ is
\begin{equation}\label{eq:upperpartial}
        w q\longmapsto y q
             \quad(q\in\mathcal C(w),\ f(wq)=N),
       \qquad\text{zero on the remaining inputs}.
\end{equation}
All the displayed products add lengths. The unique
path at equality has class sum $m(w)$, even counting
formal zero folds.
\end{lemma}
\begin{proof}
The first assertion follows from
Lemma~\ref{lem:upperpair} and~\eqref{eq:upperregion}.
Any attaining factor in $y$ must end the word.
None can contain a letter of $L$-weight zero, since
commuting it to the end would give an earlier
attainment. Two distinct attaining sets would have
spherical union inside the right descents of $y$.
Its longest element would still maximize at $X$
and give a strictly larger value at $L$, proving
uniqueness.

Take a formal path of weight $N$ for $T_y T_b$ with
$f(b)\le N$. Invert the product and consider a
prescription with the same class sum $\lambda$
for $T_{b^{-1}}T_{y^{-1}}$. The preceding proof
gives a shortest allowed input $u w_J$ in the
positive system for $Z_A$. The corresponding factor
of $y^{-1}$ has value $N$ by~\eqref{eq:mixture}.
It must therefore be the initial $w$. In particular
$u=1$ by the count preceding that factor. The same
prescription works with projected input $w_J$ alone.
To identify the shortened input, observe that $w_J$ and the
conjugated projection of $w$ are maximizing longest prefixes of
the same projected input. Both simple sets lie in its spherical
left descent set. Strict positivity in the projected system forces
both to equal this descent set, since a proper inclusion would
increase the weight of the longest element. Lifting back therefore
gives the product $T_{b^{-1}}T_w$ at $Z_A$.
Every letter in $w$ is positive
at $Z_A$, and $Z_A(w)=M(Z_A)$. Thus the only possible
top contribution is the full fold of $w$, requiring
$b=w\cdot q$, with coefficient one at $T_{b^{-1}}$.
In particular $\lambda=m(w)$. The anti-involution preserves the
coefficients in the independent fold variables, so that counting
prescriptions for the inverted product gives the original multiplicities.
To compare multiplicities, fix a
single reduced word for $b^{-1}$ and the class sum $\lambda$.
All positions deleted on projection to the positive system for
$Z_A$ must be crossed, since their classes have zero coefficient
in $\lambda$. Thus two different prescriptions have different
sets of folds in the projected word. Each of them remains
admissible on the same shortened input $w_J$, without any
change of its fold positions. The multiplicity on the original
input is therefore bounded by that on $w_J$, which is one by
the full-fold calculation above.

Conversely at $b=w\cdot q$ fold all of $w$ and
cross $p$ in $T_y T_b$. This gives the stated weight.
If a crossing of $p$ decreased length, folding there
instead and crossing the remaining letters would
give a strictly larger weight or a second formal
path at equality. Both are impossible. This proves
additivity and~\eqref{eq:upperpartial}.
\end{proof}

If every projected vector in $\mathcal D_X$ is
itself a vertex, there is a stronger bound with just
one input fixed. For $x\in V_X$ one has
\[
 f_L(x)=\max_{b,z}\deg_L[T_z]T_x T_b .
\]
Indeed Lemma~\ref{lem:additional}(2) gives the upper
bound for every path. For an attaining factor
$x=p\cdot w_K\cdot r$ on positive letters, start
at $r^{-1}w_K$, cross $r$, fold $w_K$, then cross
$p$. The two-input estimate suffices below.

The following argument uses the downward procedure
of \cite[\S\S3, 9]{XieComplete} and
\cite[\S3]{GaoXie}. Here the standard bound is
available before taking the quotient on every
surviving input, and the factors in question are
longest elements. We give the details to handle
zero weights and the absence of any hypothesis
below the indicated cut.

For a related construction with a bound on every row that remains
in the quotient, see \cite[round~11, row bound, \S\S1--3, 10--13]{TangNotes}.
The estimate of Lemma~\ref{lem:upperpair} imposes conditions on both
inputs. The distinction is illustrated in Example~\ref{ex:rawgap}.
\begin{theorem}[Cell structure throughout the region]\label{th:upper}
Assume~\eqref{eq:once} and~\eqref{eq:vertexcondition}.
For every $L\in\mathscr U_X$, the following assertions
hold without the integral hypothesis.
\begin{enumerate}
\item On $V_X$, $\ba_L=f_L$ as given in
\eqref{eq:upperfactor}. Outside $V_X$ all canonical
structure constants have degree at most $\theta_L$.
Each upper cut $\{f_L\ge N\}$, $N>\theta_L$, is
two-sided lower.
\item At a value $N>\theta_L$ take all the minimal
prefixes $y=p w$ of Lemma~\ref{lem:upperfactor}.
The right cells on that level are
\begin{equation}\label{eq:upperrows}
       \{y\cdot q:f_L(y q)=N\}
       =\{y q:q\in\mathcal C(w),\ f_L(w q)=N\},
       \qquad w=w_K .
\end{equation}
Use inversion for left cells and the join of the two
relations for two-sided cells. Each two-sided cell on
$V_X$ meets a finite standard parabolic in an element
$w_K$, $K\in\mathcal M(X)$. In particular there are
only finitely many such two-sided cells.
\item On each indicated level the conclusions
{\rm(H1)--(H4)} hold for its subquotient, with
distinguished element $p w p^{-1}$ and sign one
on the displayed right cell. There is no claim of
a numerical bound on the number of levels in the
complement.
\end{enumerate}
\end{theorem}
\begin{proof}
There are only finitely many values in~\eqref{eq:upperfactor}.
Descend through them. Fix $N$, write $f=f_L$, and
divide by the canonical span of $\{f>N\}$, already a
two-sided ideal by induction. Write a dot over a basis
element for its image. The $\dot T_u$ for $f(u)\le N$
form a basis, with both triangular changes having
strictly negative off-diagonal degrees. Every removed
standard index has strictly negative degree in this
basis, by eliminating the leading term of its
canonical element recursively in length.

For surviving inputs every standard product in the
original algebra has degree at most $N$ by Lemma~\ref{lem:upperfactor}. Consequently
the same holds in the quotient
in both bases. At degree $N$ the product there is
exactly the original standard table restricted to
surviving triples. Each nonzero entry requires all
three values to equal $N$, by cyclicity and
Lemma~\ref{lem:upperpair}. Write $t_x$ for the symbols at this
degree. Their product is associative and cyclic by
the same argument as in Proposition~\ref{prop:top}.
Removed inputs vanish in the canonical quotient, so
these bounds also apply to all original canonical
coefficients with surviving output.

Let $y=p w$ be minimal as in the lemma. We have
$f(w)=N$, by~\eqref{eq:upperfactor}. On the surviving
indices the degree-$N$ matrices for $y$ and $y^{-1}$
are transposes, by the standard trace. In particular
the row at $y$ in~\eqref{eq:upperpartial} has only
the input $w$, and the full fold for $w$ is a
projection. Thus
\[
    t_{y^{-1}}t_y=t_w,\qquad
    t_w t_{wq}=t_{wq}\quad(f(wq)=N,\ q\in\mathcal C(w)).
\]
Thus $t_y t_{wq}$ cannot vanish for such $q$, by
associativity. By~\eqref{eq:upperpartial} this forces
$yq$ to survive and $t_y t_{wq}=t_{yq}$. Conversely
$f(yq)=N$ implies $f(wq)=N$ for an additive extension,
since all the factors of $wq$ are present in $yq$.
Every word of value $N$ has a shortest prefix attaining
$N$ by~\eqref{eq:upperfactor}. This proves coverage
in~\eqref{eq:upperrows} and attainment of the canonical
degree $N$ at every output there.

For $r w,w q$ of value $N$ with $r,q^{-1}\in W^K$,
use the parabolic expressions $C_{r w}=E_r C_w$ and
$C_{w q}=C_w F_q$ as in Theorem~\ref{th:lowest}. These expressions follow from
Section~\ref{sub:parind}, since only the letters in $K$ need
have positive weight. With
$H_K=h_{w,w,w}$, in the quotient we have
\begin{equation}\label{eq:upperprod}
 \dot C_{r w}\dot C_{w q}
    =H_K\ \dot E_r\dot C_w\dot F_q
    =H_K\sum_{f(z)=N}([t_z]t_{r w}t_{w q})\dot C_z .
\end{equation}
Indeed $H_K$ has leading term $v^N$.
The coordinates of the middle product after removing
$H_K$ are integral Laurent polynomials of nonpositive
degree, and bar invariant by cancellation of $H_K$.
They are therefore integers, given by the degree-$N$
table. For $r=p$ there is just the one term at $y q$.

The right ideal on $\dot C_w$ has precisely the
surviving $\dot C_{w q}$ as basis, by parabolic
induction. In it all $wq$ are right equivalent to $w$.
The return follows from the coefficient at $t_w$ in
$t_{w q}t_{(w q)^{-1}}$, which is one by cyclicity.
The other direction follows by length. Left
multiplication by $\dot E_p$ identifies this ideal
with the span of the row of $y$ by~\eqref{eq:upperprod},
preserving the bases. Hence each row is right lower
and is one right cell in the quotient. Any intersection
would give the same row with the same unique shortest
element. Inversion gives the left assertion. Thus the
whole level is two-sided lower in the quotient, every
comparison within the level is an equivalence on the
indicated side, and the two-sided relation is the join.
The level consists of two-sided cells each meeting
some $w_K$, by the row description and the left
equivalence $p w\sim_L w$.

For the trace argument the omitted terms of the original
canonical product $C_y C_{wq}$ have trace of strictly
negative degree. At a removed output $z$ the degree of
its coefficient is strictly below $f(z)$ by the
support of the already proved higher tables, and
$\Delta(z)\ge f(z)$ by induction. Taking traces in
\eqref{eq:upperprod} thus gives
\[
       H_K\tau(C_{yq})\in
                 \delta_{q,p^{-1}}+\sum_{g<0}\Z v^g .
\]
Here $p^{-1}\in\mathcal C(w)$ and $w p^{-1}$ has
value $N$, so $y p^{-1}$ occurs in this row.
The same projection and tensor product arguments
as at the end of Theorem~\ref{th:lowest} give
{\rm(H2)--(H4)}. Explicitly, left multiplication by
$t_y$ is an isometry on the surviving row of $w$,
zero on its orthogonal complement, with image the
row of $y$. Thus $t_y t_{y^{-1}}=t_{y p^{-1}}$
projects onto this last row. The projections give
the trace and support identities. The maps
$p' w\otimes w q\mapsto t_{p' w}t_{w q}$ on the
surviving parabolic ideals are jointly surjective.
They intertwine each of the two coefficient actions
by~\eqref{eq:upperprod} and associativity after
cancelling $H_K$. Those actions commute on the
tensor products. This completes the induction.

Finally remove all of $V_X$. Surviving standard inputs
have bound $\theta_L$ by Lemma~\ref{lem:upperpair}
and~\eqref{eq:upperregion}.
The same transitions in the quotient give the asserted
bound on canonical outputs outside $V_X$.
\end{proof}

\begin{example}\label{ex:twoaddedlevels}
For Example~\ref{ex:twoadded}, write
$a=L(r)=L(s)$, $b=L(i)$, $c=L(j)$. For $L$ in the
region, every element of $V_X$ contains $w$, and
its value is
\[
  3a+\max\big(\{0\}\cup\{b:w i\text{ is a factor}\}
                         \cup\{c:w j\text{ is a factor}\}\big).
\]
The elements $w,wi,wj$ realize $3a,3a+b,3a+c$,
respectively, with possible coincidences.
For positive $b,c$ the two elements $w i$ and $w i\,j$
are right equivalent precisely when $b\ge c$.
Indeed $w$ commutes with $i,j$ and both $w i$ and
$w j$ are factors of $w i\,j$. This example has
infinitely many original right cells although there are at most three refined values on their union.
\end{example}

\subsection{Incidence and integral sections inside the region}\label{sub:upperinc}

Continue to assume~\eqref{eq:once} and~\eqref{eq:vertexcondition}.
Use the finite arrangement of the coordinates and
the comparisons of the forms in~\eqref{eq:upperregion}
and of all $w_P$, $P\in\mathcal M(X)$, adding their
sign images. In what follows take $L,Y\in\mathscr U_X$
with
\begin{equation}\label{eq:insideorder}
  L(s)>0\ \Longrightarrow\ Y(s)>0,\qquad
  L(w_P)<L(w_Q)\ \Longrightarrow\ Y(w_P)<Y(w_Q)
       \quad(P,Q\in\mathcal M(X)).
\end{equation}
These conditions hold in particular for incident
facets with $L$ in the closure of the facet of $Y$.
The next theorem is local to a specified union of
cells and needs no finite arrangement elsewhere.

Compare the affine lowest-cell comparison of \cite[\S6]{BGAsym}.
Here the set being compared is fixed at $X$, even when at a nearby
weight it contains several levels.
\begin{theorem}[Local semicontinuity]\label{th:upperinc}
Assume~\eqref{eq:once} and~\eqref{eq:vertexcondition}, and use the
arrangement just specified on $\mathscr U_X$. On $V_X$ all three
partitions are constant on the
facets in this region, and the partitions at $Y$
refine those at $L$ under~\eqref{eq:insideorder}.
The generation formula~\eqref{eq:join} holds on $V_X$
at every facet in $\mathscr U_X$. Here signs on the
zero coordinates can be handled by taking absolute
values.

For each $L$-cell $E\subseteq V_X$ on any of the
three sides, its augmented integral module has a
finite filtration with sections
\begin{equation}\label{eq:upperfiltration}
       \bigoplus_{\substack{B\subset E\ {\rm a}\ Y\text{-cell}\\
                                   f_Y(B)=b}}\widehat V_B^Y
\end{equation}
in decreasing order of $b$. If the weights induce
a homomorphism $A_Y\to A_L$ on the group rings by
evaluation of the simple parameters, this holds
before augmentation with $A_L\otimes_{A_Y}V_B^Y$
as the summands. All inclusions split over the
coefficient ring, and for two-sided cells the
comparisons also preserve multiplication.
\end{theorem}
\begin{proof}
Write $f=f_L$ and $g=f_Y$. On $V_X$, $f$ is a
weakly increasing function of $g$ by~\eqref{eq:upperfactor}
and~\eqref{eq:insideorder}. If two elements are
right equivalent at $Y$, they have a common prefix
of the same $g$-value. They have the same $f$-value
as that prefix and hence are right equivalent at $L$
by Theorem~\ref{th:upper}. Invert and take the join
for the other sides. On a facet use both directions.

For generation argue by induction on length in
each right $L$-cell. Every element should be joined
to the shortest element. Suppose $x$ differs from
it. A right descent of weight zero can be removed
by a translation. Otherwise all letters of
$K=\mathcal R(x)$ have positive $L$-weight. If $x$
has a shorter prefix in the same right cell in any
incident positive chamber, use refinement and induction.
If this never occurs, $x$ is minimal in its row
in every such chamber. Thus $x$ ends in $w_K$ and
has value $Y'(w_K)$ for each incident positive chamber
weight $Y'$. Indeed the attaining suffix in
Lemma~\ref{lem:upperfactor} must use all the descents,
since at positive weights a larger spherical set of
descents would strictly raise the value.

Choose a proper prefix $u$ in the right $L$-cell
of $x$ and $P$ attaining~\eqref{eq:upperfactor}
there at $L$. We have $L(w_P)=f(x)=L(w_K)$.
There is an incident positive chamber with
$Y'(w_P)\ge Y'(w_K)$. To see this, perturb the old
positive coordinates freely and the zero coordinates
positively. On the latter the difference of the two
forms has only nonnegative coefficients. If the forms
differ, one can thus make their difference positive,
and if they agree any generic perturbation suffices.
Use the lexicographic weight after $L$ for ordered
points. Now $g'(u)=g'(x)$ for $g'=f_{Y'}$, since $u$
is a prefix. This contradicts minimality in the chamber.
The left and two-sided conclusions follow as before.

\smallskip
\noindent\emph{Ideals for a cut.}
We give the module argument because neither weight
need be a specialization of the other. Put
$\mathcal H=\HH_Y$. Fix a value $N$ of $f$ in $V_X$
and put $J=\{f>N\}$, $J'=\{f\ge N\}$. Both are
two-sided lower at $Y$ as well as at $L$.
In $\mathcal H$ we have
\begin{equation}\label{eq:universalcuts}
   \mathcal H[J']=
      \sum_{\substack{P\in\mathcal M(X),\ L(w_P)\ge N\\
                              L|_P>0}}
                       \mathcal H C_{w_P}^Y\mathcal H ,
\end{equation}
and likewise for $J$ with strict inequality.
One inclusion follows from the lower set property.
For the other, descend through the $g$-values in
$J'$. For $x$ on a given level, formula~\eqref{eq:upperprod}
on a minimal row at $Y$ writes $C_x^Y$ modulo
higher levels as $E_p C_{w_K}^Y F_q$. Here
$K\in\mathcal M(X)$, $Y|_K>0$, and
$L(w_K)=f(x)$. If $K$ contains $L$-zero letters,
omit them to get $P$. The remaining longest element
is a prefix of $w_K$ and $C_{w_K}^Y$ lies in
$C_{w_P}^Y\mathcal H$. This proves the formula.
It holds also at $L$. The generators on the right
are given by the same longest element formulas.
Consequently the ideal at $Y$ maps onto the ideal
at $L$ on evaluation, or the two give the same ideal
after augmentation. All these statements identify
the base-changed modules since the original inclusions
are split on the canonical bases.

\smallskip
\noindent\emph{Individual rows.}
For the moment suppose $Y$ refines $L$ weakly.
For $y=p w$, $w=w_K$, minimal at the $L$-level $N$,
the same prefix is minimal at its $Y$-level, with
$g(y)=Y(w)$. Indeed any attaining positive suffix
or factor at $Y$ must have $L$-weight $N$. A proper
prefix of $y$ with that weight is impossible.
All right descents of $y$ have positive $L$-weight,
since deletion of a zero descent preserves the
right $L$-cell. Consequently $\mathcal R(y)=K$
and the attaining suffix is $w$.

Modulo $\mathcal H[J]$, filter the span on $J'$
by increasing length of these minimal $L$-prefixes.
The section at $y$ is
\begin{equation}\label{eq:upperinduced}
   (C_w^Y\mathcal H+\mathcal H[J])/\mathcal H[J],
   \qquad
             C_{w q}^Y\longmapsto C_{y q}^Y
                    \pmod{\text{earlier rows and }\mathcal H[J]} .
\end{equation}
Here $q\in\mathcal C(w)$ and $f(wq)=N$.
To verify it, use~\eqref{eq:upperpartial} at $L$,
counting all formal folds. The full fold gives the
only path at weight $N$ in $T_y T_{wq}$. Every other
path has $L$-weight strictly below $N$, hence
$Y$-weight strictly below $Y(w)$. The terms through
$h\in W_K\setminus\{w\}$ therefore give
$\deg_Y(T_{p h}T_q)<Y(w)-Y(h)$ as in~\eqref{eq:strict}.
This proves~\eqref{eq:rowcoeff} at $Y$ for
$f(wq)=N$.

To replace $C_w^Y T_q$ by $C_{wq}^Y$, write the
latter as $C_w^Y T_q$ plus a combination of
$C_{wb}^Y$ for shorter $b\in\mathcal C(w)$ with
strictly negative coefficients in degree. This
uses the inverse of the parabolic transition matrix.
After left multiplication by $T_p$ all columns with
$f(wb)>N$ vanish modulo $\mathcal H[J]$. The others
have $f(wb)=N$, so induction on $\ell(q)$ gives the
same congruence with strictly negative off-diagonal
canonical coefficients in that quotient.
The bar induction of Theorem~\ref{th:topref} applies
with $\mathcal H[J]$ included in the earlier rows.
Indeed each shorter $r w$ in that argument has
$f(r w)\ge N$. If $f(wq)>N$, the column $C_{wq}^Y$
is already in the two-sided ideal $\mathcal H[J]$.
In the other case the two row indices correspond
by~\eqref{eq:upperrows} at $L$. This proves
\eqref{eq:upperinduced}.

Formula~\eqref{eq:universalcuts} and the generator
$C_w^Y$ now identify the section on evaluation or
augmentation with the same section at $L$, which
is its right cell module. For the image in the
quotient this uses that $C_w^Y\mathcal H$ and
$\mathcal H[J]$ are both coordinate spans in the
canonical basis, so their sum, intersection and
quotient commute with base change. Inversion gives
the left assertion.

\smallskip
\noindent\emph{Two-sided cells.}
Work in $R=\mathcal H[J']/\mathcal H[J]$.
For each two-sided $L$-cell $E$ at $N$ let $R_E$
be the image in $R$ of the two-sided $\mathcal H$-ideal
generated by the $C_{w_P}^Y$ in~\eqref{eq:universalcuts}
with $w_P\in E$. For distinct $E,E'$ we have
$R_E R_{E'}=0$. Indeed $C_{w_P}^Y\mathcal H C_{w_Q}^Y$
is supported on words with prefix $w_P$ and suffix
$w_Q$, by the intersection of the two induced
ideals. Any such word of $f$-value $N$ would be
two-sided equivalent to both at $L$. Thus all its
indices belong to $J$.

There is no nonzero element in $R$ annihilating $R$
on the right. For a nonzero element take the smallest
$g$-value occurring and project the element to that
level, modulo larger $g$-values. On this level,
right multiplication in the leading table by the
distinguished element of a left cell selects that
cell by Theorem~\ref{th:upper}. Choose one meeting
the coefficients of greatest $Y$-degree of the
projected element. Multiplication by the corresponding
canonical element retains a nonzero coefficient at
the sum of that degree and the level. This proves
the assertion. Since $R$ is the sum of the $R_E$
by~\eqref{eq:universalcuts}, the pairwise zero
products make the sum direct.

Each $R_E$ is bar stable, so the projections of this
direct sum commute with bar. We claim that the images
of $C_x^Y$ for $x\in E$ belong to $R_E$. Induct on
the length of the minimal $L$-prefix $y=p w$ of $x$.
Write $x=y q$. Since $w\in E$, the vector
$T_p C_{wq}^Y$ maps into $R_E$. Its difference from
$C_x^Y$ in $R$ has strictly negative canonical
coefficients on earlier rows only, by the proof of
\eqref{eq:upperinduced}. Project onto any $R_{E'}$
with $E'\ne E$. By induction the projection on the
earlier rows simply retains some coordinates.
Thus the projection of $C_x^Y$ has strictly negative
coefficients and is bar invariant. It vanishes.
This proves the claim and identifies each $R_E$
with its coordinate span, since the sum is direct.

The generating description now specializes each
$R_E$ onto the two-sided $L$-cell section, or gives
the same section after augmentation, by the same
split inclusion argument. In all three cases filter
the identified section first at $Y$ by decreasing
$g$-value. Comparisons at equal value are equivalences
on the indicated side by Theorem~\ref{th:upper}.
The successive sections are therefore the direct
sums asserted in~\eqref{eq:upperfiltration} after
base change. All inclusions use subsets of the
canonical bases before base change.

\smallskip
\noindent\emph{Removing the weak specialization.}
In general put $Y'=(L,Y)$, in lexicographic order.
It belongs to $\mathscr U_X$ and refines $L$ weakly.
By~\eqref{eq:insideorder}, $Y'$ and $Y$ have the
same zero set and give exactly the same ordering,
including ties, of the maximizing longest elements.
Thus they give the same levels and cells on $V_X$.
There is a ring map $A_{Y'}\to A_Y$ by second
projection. We claim that each $Y'$-cell section
here gives the corresponding $Y$-section on this
base change.

Indeed apply~\eqref{eq:universalcuts} with $Y$ as
the coarse weight and $Y'$ as the fine one. The two
cuts at a common level are generated by identical
longest element formulas. In that level a right
cell section for either weight is isomorphic to the
image of the induced ideal on its terminal $C_w$,
by~\eqref{eq:upperprod}. These images correspond
under the projection, since sums and intersections
with the cuts are coordinate spans before evaluation.
For a two-sided cell use the generators at its own
level in~\eqref{eq:universalcuts}. The ideal in the
level that they generate is exactly that cell section,
by~\eqref{eq:upperprod} and the absence of comparisons
between distinct cells at equal value. This identifies
the internal products as well. The claim follows.
Augmentation therefore gives the desired filtration
from $Y'$. When the indicated map $A_Y\to A_L$ exists,
the projection to $A_L$ from $A_{Y'}$ factors through
it on the groups generated by the simple parameters.
The same argument then applies over $A_L$.
\end{proof}

\roomfor{5}
\begin{corollary}[An explicit radius]\label{cor:upperradius}
Let $X$ be a nonzero nonnegative real weight, $m=\max\{\ell(w_P):P\text{ spherical}\}$
and
\[
 \begin{aligned}
  d&=D-\max\{X(\lambda):\lambda\in\Z_{\ge0}[\bar S],\
               \textstyle\sum_j\lambda_j\le m,\ X(\lambda)<D\},\\
  \delta&=\min\bigl(\{d\}\cup\{X(s):s\in S,\ X(s)>0\}\bigr).
 \end{aligned}
\]
Every nonnegative $L$ with
$\max_{s\in S}|L(s)-X(s)|<\delta/(2m)$ belongs to
$\mathscr U_X$. One may use the list of all nonnegative
class sums of length at most $m$ in place of the fold
list to give a smaller explicit region and a finite
arrangement for Theorem~\ref{th:upperinc} there.
For integral $X$ one may take radius $1/(2m)$.
\end{corollary}
\begin{proof}
By the equal-weight sharp bound each path has at most
$m$ folds. The two sides of~\eqref{eq:upperregion} each
vary by less than $\delta/2$. The other terms defining
$\delta$ keep the old positive letters positive.
For integral weights all entries in this minimum
are at least one.
\end{proof}

\begin{example}\label{ex:localsections}
Continue Example~\ref{ex:twoaddedlevels}, taking
$b>c>0$. In the right $X$-cell of $w$, the three
nonempty sections occur in order
\[
 \begin{array}{c|l|l}
     \text{value}&\text{factor test in the row}&
                             \text{one member}\\ \hline
     3a+b & w i\text{ occurs}& w i\\
     3a+c & w j\text{ occurs and }w i\text{ does not}& w j\\
     3a & \text{neither occurs}& w .
 \end{array}
\]
At $b=c>0$ the first two tests combine. At $b=c=0$
the three sections give one right cell. The module
comparison applies for the two incidences separately
and for the direct comparison to the common face.
\end{example}

\begin{example}[An attaining midpoint]\label{ex:uppermid}
Use seven generators $r,s,t,u,v,p,q$. The four
letters $s,t,u,v$ commute in pairs, and the other
finite exponents are
\[
 m_{rs}=m_{rt}=4,\qquad
 m_{rp}=m_{pu}=m_{rq}=m_{qv}=3.
\]
At the equal weight one, the maximum is four.
Indeed $\{r,s,t\}$ is affine of type $\widetilde C_2$,
and neither $p$ nor $q$ belongs to a spherical triple.
The three maximizing sets give the following table.
Write $a,b,c$ for the weights of $r,s,t$. The odd
edges force $u,v,p,q$ to have weight $a$.
\[
\begin{array}{c|c|c|c}
 P & w_P & m(w_P) & L(w_P)\\ \hline
 \{r,s\} & rsrs &(2,2,0)&2a+2b\\
 \{s,t,u,v\}&stuv &(2,1,1)&2a+b+c\\
 \{r,t\}&rtrt &(2,0,2)&2a+2c
\end{array}
\]
The three vectors are all the lattice points of the
segment. The middle one belongs to $\mathcal D_X$
by the full fold, yet no weight makes its value
strictly larger than both others. Theorem~\ref{th:upperinc}
gives generation also in the middle row. In the
neighbourhood of Corollary~\ref{cor:upperradius},
the order of all three levels is determined by the
sign of $b-c$. For instance $stuv$ and $stuv\,rsr$
are right equivalent precisely when $b\le c$.
Indeed $stuv\,rsr=tuv\cdot srsr$ is reduced by
parabolic factorization, and its only maximizing
factors are $stuv$ and $srsr$. There cannot be
a factor $rtrt$, since the class of $t$ occurs only
once.
\end{example}

\begin{example}[Two interior points of one edge]\label{ex:edgetwo}
Start with $r_1,r_2,t_1,t_2$, all pairs commuting
except $m_{r_2t_2}=\infty$. Add two paths of exponent
three and one more bond
\[
 r_1\; \text{---}\; u\; \text{---}\; v\; \text{---}\; r_2 ,
 \qquad
 t_1\; \text{---}\; p\; \text{---}\; q\; \text{---}\; t_2 ,
 \qquad m_{r_1i}=4 .
\]
Every pair still unspecified has infinite exponent.
Let the classes of $r_1,t_1,i$ have weights $a,b,c$.
At $X=(2,2,1)$ the maximum is six, and all maximizing
types and class sums are as follows.
\[
\begin{array}{c|c|c}
 \text{type}& \text{class sums}&\text{weights}\\ \hline
 A_2 &(3,0,0),\ (0,3,0)&3a,\ 3b\\
 A_1^3 &(2,1,0),\ (1,2,0)&2a+b,\ a+2b\\
 I_2(4)&(2,0,2)&2a+2c
\end{array}
\]
Indeed each of the five added letters belongs to no
finite triple. The commuting triples give two nonvertex
points of $\mathcal D_X$ in the relative interior of
the same edge, by the full fold. Only $U=\{r_1,i\}$
requires a test in~\eqref{eq:vertexcondition}. Its
support requires $\lambda_i\ge1$. Since
$2\lambda_r+2\lambda_t+\lambda_i=6$ and
$\lambda_i\le2$ on the hull, necessarily
$\lambda_i=2$, hence $\lambda=\mu_U$.
Thus Theorem~\ref{th:upperinc} applies. In particular
on the indicated neighbourhood
\[
   r_1 t_1 r_2\sim_R^L r_1 t_1 r_2 t_2
                    \quad\Longleftrightarrow\quad a\ge b.
\]
The two triples occur as prefix and suffix, and
no other maximizing set occurs in the longer word.
\end{example}

\section{Operator degrees and finite tests}\label{sec:opdegree}
\subsection{The leading operator of one word}\label{sub:opsearch}

We return to arbitrary nonnegative ordered weights. The
distinction between the two inputs in Lemma~\ref{lem:upperpair}
suggests a separate question. For a fixed multiplier $a$,
how much of the infinite multiplication table is needed
to find
\[
                D_a(L)=\max_{b,z}\deg_L [T_z]T_a T_b
\]
and the entire matrix at this degree? We use the standard
basis throughout this subsection. No equality with a
canonical degree at $a$ is assumed.

For a linear bound on the minimum input length at the global
maximum compare \cite[round~2, linear bound, \S4]{TangNotes}.
We treat the maximum of each fixed word and describe all entries
at that degree. In the integral case $D_a(L)=\mu(T_a)$ in the
notation of Section~\ref{sub:torlift}. In that section
$B_0(L)=M(L)$ by Proposition~\ref{prop:top}.
\begin{theorem}[A finite description for each multiplier]\label{th:opsearch}
Fix a finite-rank Coxeter system. Let $r=|S|$,
$m=\max\{\ell(w_J):J\text{ spherical}\}$ and
$n=\ell(a)$. For every nonnegative ordered $L$,
\begin{equation}\label{eq:opball}
       D_a(L)=\max_{\ell(b)\le 2mn,\, z\in W}
                                    \deg_L [T_z]T_aT_b .
\end{equation}
For positive $L$ one can replace $2mn$ by $mn$.

There is a list of polynomial size in $1+n$, independent
of $L$, which gives $D_a(L)$ and the entire matrix at
that degree. For a fixed zero set the latter is a sum
of at most $\sum_{j=0}^m\binom{n}{j}$ partial permutations.
In the positive system each replaces a prefix by another
and leaves the continuation unchanged. The list is obtainable
in polynomial time for the fixed system. To use it at
an arbitrary ordered weight one only needs comparisons
of sums of at most $m$ simple weights.
\end{theorem}
\begin{proof}
Suppose first $L>0$. A prescription attaining $D_a$
has shortest input $y=u w_J$ as in
Theorem~\ref{th:pattern}. Its final state $y'$ has the
same continuation cone. On the extensions $yc$ its
contribution is $yc\mapsto y'c$. There are at most $m$
folds in any prescription, since the equal-weight sharp
bound counts all folds. Each leading contribution has
coefficient one. Repeated contributions are counted
with multiplicity.

Here is a way of finding the shortest inputs without
searching the whole ball. Number the steps from the
right in the reduced word for $a$. Let $x_i$ be the
product of letters crossed before step $i$, in the
order in which they multiply on the left. At a recorded
fold of letter $s_i$ in the proof of
Theorem~\ref{th:pattern}, the current representative
is $x_i u$ and
\[
            u j u^{-1}=x_i^{-1}s_i x_i
                                \qquad(j\in J).
\]
Every $j$ is recorded, with a position already in the
forward path since the reversed path retraces it. Thus
\[
       d=u w_J u^{-1}
       \quad\text{is a product of at most $m$ reflections
       from the folded positions}.
\]
The product $u\cdot w_J\cdot u^{-1}$ adds lengths by
the equality of continuation cones. If $n>0$, then
$\ell(d)\le(2n-1)\ell(w_J)$, giving
$\ell(y)\le n\ell(w_J)\le mn$. At $n=0$ take the
empty prescription and shortest input $1$.

For every choice of at most $m$ folded positions, form
the at most $\sum_{i=0}^m m^i$ products of at most $m$
of the indicated reflections, including the empty
product. List the prefixes of each resulting element
and test the prescription there, by length. Keep the
shortest successful input when one exists. A pattern
need not be maximal for any weight. Every success gives
a genuine lower bound and every maximal pattern has
its unique shortest input in the list. Consequently
selecting the greatest weight in the list is exact.
Only for these selected patterns do we use the prefix
description.

For a zero set $I$, write $a=a_0g$ as in
Section~\ref{sub:zero}. Project the word for $a$ to
the positive system. Apply the same construction to
$a_0$ there, with input $g\pi_I(b)g^{-1}$, and restore
the group component of the output by~\eqref{eq:zero}.
The number of folds is still at most $m$. Also any
spherical longest element of the positive system has
positive-system length at most $m$. Indeed use weight
one off $I$ and zero on $I$ in Proposition~\ref{prop:top}
and the full fold on that longest element. The positive
system can have infinite rank. One can work in a
finite-rank parabolic containing the multiplier and
any one successful input. For a globally maximal
pattern the preceding formula for $d$ places it in
the parabolic on the letters of the projected multiplier.
By the word property all its prefixes are there too.
Thus the same shortest input works in the directed union,
and the prescription has the asserted domain there.

For the ambient length bound, the power argument of
Theorem~\ref{th:pattern} places $T_d$ in the support
of $(T_{a_0^{-1}}T_{a_0})^k$ with $k\le m$, when
$D_a>0$. Hence $T_{g^{-1}dg}$ occurs in
$(T_{a^{-1}}T_a)^k$ and $\ell(g^{-1}dg)\le2mn$.
Project a reduced expression of $g^{-1}dg$ to the
positive system. The prefix $g^{-1}y g$ is given
by a subword of this projected expression by the
Bruhat subword property. Keep the corresponding
positive letters of the original expression and
all letters in $I$. This gives a word for an input
$b$ with $\pi_I(b)=g^{-1}yg$ of length at most $2mn$.
For $D_a=0$ the identity is sufficient.

Finally we justify the size of the prefix lists.
Suppose $r>0$. A word of length $h$ in the positive
system has $O((1+h)^{r-1})$ distinct prefixes in that
system, uniformly in $I$. Indeed the left inversion
sets of its prefixes are distinct subsets of its
$h$ left inversion reflections. For a reflection $t$
in this system and $v\in\widetilde W$,
\[
            \widetilde\ell(tv)<\widetilde\ell(v)
                         \iff \ell(tv)<\ell(v).
\]
For the reverse implication use strong exchange in
$W$. The deleted letter is conjugate to $t$ and
therefore outside $I$, so the positive length decreases.
The opposite comparison follows by considering $tv$.
The signs of the $h$ corresponding ambient positive
roots after applying the inverse of a prefix thus
determine its inversion set. They are signs of a
linear form, obtained by composing that inverse with
a form strictly positive on the ambient simple roots.
The bound now follows from Section~\ref{sub:tang}.

List these prefixes by appending one letter at a time,
testing length additivity to the target and identifying
equal words. The projected alphabet in use has size
at most $n$. Each of its letters is represented in
$W$ by a word of length at most $2n+1$. All tested
words have polynomial length in $1+n$. Length in the
positive system can be read from an ambient reduced
expression, obtainable by successively removing descents
using the length algorithm of Section~\ref{sub:tang}.
Thus for the $O((1+n)^m)$ prescriptions, both the number
and cost of all prefix and path tests are polynomial.
There are only finitely many zero sets for the fixed
system. The empty system is immediate.
\end{proof}

\begin{example}\label{ex:opsearch}
Let $r,t$ generate $I_2(2h)$, $h\ge2$, and put
$a=rt$. At positive weights both letters can fold.
The only shortest input is $w_{\{r,t\}}$ of length
$2h$, whereas the multiplier has length two. At
$L(t)=0<L(r)$ it suffices to start at $tr$. Cross
$t$ and fold $r$. No shorter input permits this
prescription. Thus the positive-system length can
be one even when the shortest ambient length is two.
\end{example}

\begin{example}[A multiplier degree exceeding the value at its index]\label{ex:rawgap}
A gap already occurs in equal-parameter type $A_3$
\cite[round~11, row bound, \S14]{TangNotes}. In the example below both
inputs belong to the same old lowest cell. We compute the full
coefficient at one output.
Let $m_{rs}=m_{rt}=4$, $m_{st}=2$, take equal
weight $X=100$, and set $(L(r),L(s),L(t))=(100,100,101)$.
For
\[
                  a=rsrstrsr,\qquad b=rsrstrt
\]
one has
\[
              \ba_L(a)=400,\qquad D_a(L)=401,\qquad
              \ba_L(b)=402 .
\]
Indeed at $X$ the two maximizing vectors are $(2,2,0)$
and $(2,0,2)$ in the order $r,s,t$. Their segment has
only the midpoint as an extra lattice point. We have
$\theta_L\le303$ in~\eqref{eq:upperregion}. The word
$a$ contains $rsrs$ and has only one $t$, while
$b=srs\cdot rtrt$. These expressions are reduced. For
instance the braid orbit of $a$ consists of
$rsrstrsr,rsrtrsrs,rsrtsrsr,srsrtrsr$, and that of
$b$ consists of $rsrstrt,rsrtsrt,srsrtrt,srstrtr,srtsrtr$.
Theorem~\ref{th:upper} gives the canonical degrees.

The global degree $402$ cannot occur for the multiplier
$a$, by Corollary~\ref{cor:topsupport} at $L$.
For the remaining assertion read $a$ from the right
in $T_a T_b$. Here are the successive states.
\[
\begin{array}{c|cccccccc}
 \text{letter}&r&s&r&t&s&r&s&r\\
 \text{choice}& F&C&C&F&F&C&C&F\\
 \text{state after the step}&b&b_1&b_2&b_2&b_2&b_1&b&b
\end{array}
\]
Here $F$ is a fold, $C$ is a crossing,
$b_1=rsrtrt$ and $b_2=srtrt=tsrtr$.
The four folds have weight $401$. In fact the full coefficient is
\[
         [T_b]T_aT_b=\xi_s\xi_t(1+\xi_r^2),\qquad
               \xi_j=v^{L(j)}-v^{-L(j)} .
\]
To see this, write $a=u\cdot st\cdot u$ with $u=rsr$ and put
$P=T_uT_b$. The coefficient is the standard inner product
$\langle P,T_{st}P\rangle$, since $u=u^{-1}$. The three successive
simple products give support
\[
       U=\{tsrt,rtsrt,b,tsrtr,rtsrtr,srtsrt\}.
\]
By the braid relations $tU$ and $stU$ are disjoint from $U$, so the
$t$-step must fold. Only $tsrt$ and $tsrtr$ admit this fold, with
coefficients $1$ and $\xi_r$ in $P$. Both also have left descent
$s$ and leave $U$ on crossing $s$. This proves the formula.

Every Bruhat subword of $a$ has at most one occurrence of
$t$. Corollary~\ref{cor:topsupport} therefore excludes degree
$402$ for every such left input. All off-diagonal terms in
either unitriangular basis change have strictly negative
degree. Hence the degree-$401$ coefficient at $b$ survives
the changes of both inputs and the output, so that
$\deg h_{a,b,b}=401$ as well. The smaller value $\ba_L(a)$
concerns $a$ as an output. Thus a bound by the longest factor value on one input alone fails
even at distance one from an integral equal weight.
\end{example}

\subsection{Recovering the leading ring from standard products}
\label{sub:opresidue}

Return to a nonnegative integral weight and the operator degree
of Section~\ref{sub:torlift}. Set
$t=v^{-1}$ and use finite Laurent polynomials over
$\Q$ throughout this subsection. Put
\[
 \mathcal L=\{x:\deg x\le0\},\qquad
 \mathcal O=\{x:\mu(x)\le0\},\qquad
 \mathcal P=\mathcal O/t\mathcal O .
\]
Here $\mathcal L$ is a lattice with basis $T_w$
over $\Q[t]$, and $\mathcal O$ is the subalgebra
of elements preserving the lattice by multiplication.
Write $\operatorname{res}x$ for the vector
of degree-zero coefficients of $x\in\mathcal L$
in the standard basis. Identify such vectors with
the vector space $\Q[W]$. For each $j\ge0$ define
\[
 U_j=\{\operatorname{res}x:x\in\mathcal L,\ \mu(x)\le j\},
 \qquad
 \mathcal P_j=\im(\mathcal O\cap t^j\mathcal L
                                \longrightarrow\mathcal P).
\]
Set $U_{-1}=0$. These spaces require no cell data.

For a short exact sequence of leading operators at positive integral
weights compare \cite[round~18, 15:10 UTC, \S4]{TangNotes}. We first
give the vector space statement without cell assumptions.
\begin{proposition}\label{prop:opresidue}
The $\mathcal P_j$ are decreasing two-sided ideals
stable under $*$, zero for $j>M(L)$. The action of
$\mathcal P$ on $\Q[W]$ is faithful, preserves
each $U_j$, and $\mathcal P_j$ annihilates $U_{j-1}$.
There is a canonical vector space isomorphism
\begin{equation}\label{eq:opresidue}
 U_j/U_{j-1}\longrightarrow\mathcal P_j/\mathcal P_{j+1},
 \qquad \operatorname{res}x\longmapsto[t^j x],
                       \quad \mu(x)\le j .
\end{equation}
Under the hypotheses of Theorem~\ref{th:opminimum},
$U_j$ is the coordinate span of the indices of value
at most $j$, and the displayed map identifies the
basis of value $j$ with the leading ring $J_j^\Q$,
including its product and involution. The same holds
integrally under P1, P2 and P4.
\end{proposition}
\begin{proof}
Inversion and transposition identify the left and
right operator degrees. This proves the ideal and
involution assertions, with vanishing by
\eqref{eq:opineq}. The kernel of the action of
$\mathcal O$ on the residue vectors is exactly
$t\mathcal O$ by~\eqref{eq:opdef}. Subadditivity of
$\mu$ gives stability of $U_j$. For
$h\in\mathcal O\cap t^j\mathcal L$ and $\mu(x)<j$,
the right operator bound gives $\deg(hx)<0$,
as required.

Two lifts with the same residue differ by an element
of $t\mathcal L$, so the map is well defined and
surjective. Its kernel on $U_j$ contains $U_{j-1}$.
Conversely if $t^jx=h+t y$ with $h\in t^{j+1}\mathcal L$
and $y\in\mathcal O$, then $t^{1-j}y$ has the same
residue as $x$ and operator degree at most $j-1$.
This gives the kernel.

The coordinate assertion is~\eqref{eq:opminimum}.
For lifts $x,y$ at $j$ the product corresponds to
$\operatorname{res}(t^jxy)$ modulo $U_{j-1}$.
In canonical coordinates at level $j$, strictly
negative changes of the inputs cannot contribute
at degree $j$. By cyclic symmetry and P4, only the
two value-$j$ parts of the residues contribute there,
and the product is precisely leading multiplication.
The involution is immediate on standard coordinates.
\end{proof}

In particular the action of $\mathcal P$ on the
orthogonal difference of $U_j$ and $U_{j-1}$, with
the standard indices orthonormal, recovers the
leading multiplication graphs under these hypotheses.
Both $h$ and $h^*$ for $h\in\mathcal O$ preserve $U_{j-1}$
and $U_j$ at degree zero, so they preserve the orthogonal difference.
The top left action of $h\in\mathcal O$
on that coordinate space commutes with leading
right multiplication by associativity at degree $j$.
In fact it adds no edges. If there is no leading left edge
from $u$ to $v$, then $\tau_J(t_x t_u t_v^*)=0$ for every
index $x$ of that level. The trace pairing gives $t_u t_v^*=0$.
For any induced operator $P$ commuting with right multiplication,
\[
 [t_v]P(t_u)=\tau_J(P(t_u)t_v^*)
           =\tau_J(P(t_u t_v^*))=0 .
\]
Conversely the degree-zero actions of $\mathcal P_j$
there give all leading left multiplications by
\eqref{eq:opresidue}. Use inversion for the right
graph. Under P15$^{\prime}$ the components are the cells
by Proposition~\ref{prop:multgraph}.

\subsection{Finite tests with a prescribed input length}\label{sub:opfinite}

Fix a nonnegative integral weight and put
\[
 B=M(L)=\max_{J\ {\rm spherical}}L(w_J),\qquad
 \mathcal B_n=\{w\in W:\ell(w)\le n\}.
\]
Support in $\mathcal B_n$ is the same condition in
canonical and standard coordinates by triangularity.
The following test applies also to multipliers with
cancellations between different words.

\begin{lemma}\label{lem:opballall}
If $x$ is supported in $\mathcal B_n$, then
\begin{equation}\label{eq:opballall}
             \mu(x)=\max_{y\in\mathcal B_{Bn}}\deg(x T_y),
\end{equation}
where the degree on the right is the largest standard
coefficient degree. The test requires no cell hypothesis.
\end{lemma}
\begin{proof}
Take $x\ne0$ and write $d=\mu(x)$. An alternating
product $Z$ of $k$ factors $x,x^*$ starting on the
left with $x$ has $\mu(Z)=kd$. Indeed the corresponding
product of length $2k$ has operator degree $2kd$ by the
adjoint identity for $xx^*$ and its powers, so equality
holds for each half by subadditivity. Consequently
$\deg Z\ge kd-B$, since $\mu(Z)\le\deg Z+B$
by Proposition~\ref{prop:top}.

Take $k=B+1$. If every stated input failed to
attain $d$, then on applying the $k$ factors from
right to left to $T_1$, every matrix entry used
would have degree at most $d-1$. For a factor $x$
this follows because the input length is at most
$(k-1)n$. For a factor $x^*$ use transposition.
Its output has length at most $(k-1)n$ since the
last factor applied is $x$. Thus
$\deg Z\le k(d-1)<kd-B$, a contradiction.
\end{proof}

One can reduce this radius by first dividing the
weights and all exponents of $x$ by any common
positive divisor. The test for the rescaled
multiplier then uses the resulting smaller $B$. For a fixed finite
list of possible support indices and exponents
one may also treat every ordered weight by the same
finite list of balls. Indeed each entry is a sum
over subwords of a multiplier word. Every summand
uses a coefficient of $x$ and at most $n$ factors
$v^{L(s)}-v^{-L(s)}$. All comparisons, including
the equalities needed for cancellations, are
therefore comparisons of one fixed finite set
of exponents. For each realizable sign pattern
choose an integral realization as in
Lemma~\ref{lem:sign} and use the maximum of its
radii. This applies when the exponents are given
by forms on the weight lattice.

We next bound the support needed in the correction
procedure of Theorem~\ref{th:opminimum}. For $j\ge0$
write
\[
             K_j=\prod_{i=1}^j(2i+3),\qquad K_0=1,
 \qquad r_e=\max\{0,B-e-1\}.
\]
The bound will depend on $B-e$, even if the number
of basis elements at a single value is infinite.

\begin{lemma}\label{lem:oplocal}
Assume {\rm(T)} and P2. If $\ell(w)\le n$ and
$\ba(w)=e$, there is a multiplier of the form
\begin{equation}\label{eq:oplocal}
 x_w=C_w+\sum_{i=1}^{r_e}v^{-i}
       \sum_{\substack{\ba(u)\ge e+i+1\\
                        \ell(u)\le K_i n}}
                          a_{i,u} C_u,\qquad
             a_{i,u}\in\Z,\qquad \mu(x_w)\le e .
\end{equation}
\end{lemma}
\begin{proof}
Use the procedure of Theorem~\ref{th:opminimum}
on the self-adjoint matrix starting at
\[
             v^{-e}\begin{pmatrix}0&C_w\\ C_{w^{-1}}&0\end{pmatrix}.
\]
Denote the current matrix by $h$. When the positive
operator degree on a level $b>e$ is $a$, the change
on that level has scalar degree $-e-i$ with
$i=b-e-a\ge1$. In particular $i\le r_e$ and
$b\ge e+i+1$. We prove, at each successive change,
that its support lies in $\mathcal B_{K_i n}$.
One must allow earlier changes on smaller levels
to have used indices larger than $i$.

Keep in $y$ only the terms of $h$ of scalar degree
strictly greater than $-e-i$ in canonical coordinates.
Thus $y$ is self-adjoint and has support in
$\mathcal B_{K_{i-1}n}$ by the bounds already proved.
The degree $a$ coefficient $P$ of $M_b(h)$ is still
the degree $a$ coefficient of $M_b(y)$, with no
higher term. Indeed the discarded terms at scalar
degree $-e-i$ are on earlier levels and act in
degree less than $a$ by~\eqref{eq:tororder}.
Changes on $b$ itself so far have had strictly
larger scalar degree. On every $c<b$ we have
\[
              \deg M_c(y)\le\max\{0,c-e-i\}
\]
by the established bound on $h$ and the degree
of the discarded terms.

Put $m=\lceil(b-e)/a\rceil\le i+1$. In $y^m$ every
coefficient on a level $c$ with $e\le c\le b$ has
degree at most
\[
              g(c)=\max\{-e,m(c-e-i)-c\}.
\]
Indeed $g$ is nondecreasing, and the contributions
from lower levels to $M_c(y^m)$ have degree strictly
less than $g(c)+c$ by induction and
\eqref{eq:tororder}. The operator degree is at most
$g(c)+c$ by the preceding bounds on $M_c(y)$.
Faithfulness on $c$ gives the claim, starting at $e$
since there are no lower terms by P4. At $b$ one
has $g(b)+b=ma$. Thus $P^m$ is left multiplication
by the degree $ma-b$ coefficient matrix $j$ on this
level, supported in $\mathcal B_{mK_{i-1}n}$.

For every $t_u$ in an entry of $j$, the right
selector of $t_u$ is indexed by a distinguished
element occurring in $t_{u^{-1}}t_u$, by the
proof of Corollary~\ref{cor:fourinputs}. Its
length is at most $2\ell(u)$. Use the sum of the
distinct selectors on each diagonal as a right
unit $f$ on $j$. Thus $f$ is supported in
$\mathcal B_{2mK_{i-1}n}$. The symmetric operator
$P$ has $\ker P^m=\ker P$ for any positive $m$,
by comparison with the next power of two. As in
\eqref{eq:tormultiplier} we get $P=L_{P(f)}$.
Since $P$ can be read from $y$, the support of
$P(f)$ has length at most
\[
           (2m+1)K_{i-1}n\le(2i+3)K_{i-1}n=K_i n .
\]
This proves the bound for the change. Extract the
upper right entry after multiplying the final matrix
by $v^e$ to obtain~\eqref{eq:oplocal}.
\end{proof}

A candidate for the values can be computed without
maximizing over two arbitrary multipliers. Use the
notation $D_L(w,z)$ of Theorem~\ref{th:local} and put
\begin{equation}\label{eq:opcandidate}
 \alpha(w)=\max_{D_L(w,z)\ne0}\deg h_{w^{-1},w,z}.
\end{equation}
The summands $D_L(w,z)$ add to one already by
standard trace orthogonality and triangularity. The
maximum is therefore taken over a nonempty finite
set, with $\ell(z)\le2\ell(w)$. The coefficients
$h_{w^{-1},w,z}$ are bar invariant, so
$0\le\alpha(w)\le B$. Under {\rm(T)} we have
$\alpha=\ba$ by Lemma~\ref{lem:weaksigns}.

\begin{theorem}[Tests at each word length]\label{th:opfinite}
At a nonnegative integral weight, P1, P2 and P4 hold
if and only if the following tests succeed for each
$n\ge1$.
\begin{enumerate}
\item For $w\in\mathcal B_n$ require
$\alpha(w^{-1})=\alpha(w)\le\Delta(w)$, and
$\alpha(z)\ge\alpha(w)$ whenever $C_z$ occurs in
$C_s C_w$ for a simple $s$.
\item For each such $w$, with $e=\alpha(w)$,
solve~\eqref{eq:oplocal} with $\alpha$ in place of
$\ba$. Use rational unknowns $a_{i,u}$. Test the
degree bound only on $T_y$ with
$\ell(y)\le B K_{r_e}n$.
\item For $x,y\in\mathcal B_n$ and $C_z$ occurring
in $C_x C_y$ with $\alpha(z)=\Delta(z)$ require
\[
       [v^{\alpha(z)}]h_{x,y,z}\ne0
                        \quad\Longrightarrow\quad y=x^{-1}.
\]
\end{enumerate}
One can replace rational solvability in {\rm(2)}
by integral solvability. Adding commutation of all
simple left and right coefficient operators on the
$\alpha$-sections at the inputs in $\mathcal B_n$
gives an equivalent test for {\rm(H1)--(H4)}.
For the commutation test project after each simple multiplication
onto the coordinates of the initial $\alpha$-value. This defines
the test even before the sections are known to be ideal quotients.
All tests at $n$ use only elements of length at most
$(B+4)K_{r_0}(n+1)$. This is a sequence of finite
tests, with no claim that one length suffices.
\end{theorem}
\begin{proof}
Under P1 and P4 use Lemma~\ref{lem:bound}
and~\eqref{eq:opcandidate}. Assuming P2 as well,
Lemma~\ref{lem:oplocal} gives integral solutions.
This proves necessity.

Conversely suppose that {\rm(1)} and {\rm(2)} hold
at every length. Inversion gives the simple right
inequalities as well. Thus the upper cuts of
$\alpha$ are two-sided ideals in canonical coordinates.
Choose one solution $x_w$ for each $w$.
Lemma~\ref{lem:opballall} gives $\mu(x_w)\le\alpha(w)$
on the whole algebra. Each $C_x$ is a finite sum
of the $x_w$ with scalar coefficients of nonpositive
degree. Indeed in the substitutions of~\eqref{eq:oplocal}
every new canonical term has strictly larger
$\alpha$ and only the integers $0,\ldots,B$ occur.
In the product $x_w C_y$ a coordinate $C_z$ can
occur only if $\alpha(w)\le\alpha(z)$. Its coefficient
has degree at most $\alpha(w)$ since the two triangular
basis changes preserve the largest coefficient degree.
Consequently
\[
                 \deg h_{x,y,z}\le\alpha(z)\le\Delta(z).
\]
Lemma~\ref{lem:bound} proves $\alpha=\ba$ and {\rm(T)}.
Now {\rm(3)} gives P2. The extra tests give P15,
since the coefficient operators of all products
are sums of compositions of those for generators,
allowing also scalar coefficients. Apply
Corollary~\ref{cor:fourinputs}.

For effectiveness, fix a reduced expression for
each of the finitely many indices being tested.
All canonical coefficients required here are
obtained by triangularity on finite intervals.
Test {\rm(2)} is a finite system of linear equations,
obtained by setting the standard coefficients above
degree $e$ equal to zero on the indicated inputs.
For these products the indices have length at most
$(B+1)K_{r_e}n$. In the other tests the input
indices for~\eqref{eq:opcandidate} have length at
most $\max\{2n,n+2,K_{r_0}n\}$ and the detector
at most doubles that length. This gives the stated
radius.
\end{proof}

In particular a sufficient test for P1 and P4 alone
is given by {\rm(1)} and {\rm(2)}. The support
bound for necessity used P2. At a word of candidate
value $B$ or $B-1$ no correction is allowed in
{\rm(2)}. More generally the uncorrected word
already passes if $\mu(C_w)\le\alpha(w)$.

\subsection{Using the degrees of the standard multipliers}\label{sub:opraw}

One can use Theorem~\ref{th:opsearch} to reduce
the number of unknowns. Recall $D_u=\mu(T_u)$.
In particular the next test need not introduce any
unknowns at a word $w$ for which $D_w\le\alpha(w)$.

\begin{corollary}\label{cor:opraw}
In Theorem~\ref{th:opfinite}{\rm(2)} one may
instead use the standard basis and ask for
\begin{equation}\label{eq:opraw}
 x_w=T_w+\sum_{i=1}^{r_e}v^{-i}
        \sum_{\substack{D_u\ge e+i+1\\\ell(u)\le K_i n}}
                    b_{i,u} T_u,\qquad \mu(x_w)\le e,
                      \qquad e=\alpha(w).
\end{equation}
The test for this degree uses the same ball.
The $D_u$ themselves can also be computed on
that ball by Lemma~\ref{lem:opballall}.
\end{corollary}
\begin{proof}
For necessity expand~\eqref{eq:oplocal} in the
standard basis. The coefficient of $v^{-i}$ is
supported in $\mathcal B_{K_i n}$ for $1\le i\le r_e$,
since the $K_i$ increase. Discard all terms
$v^{-i} b_{i,u}T_u$ with $i>0$ and $D_u-i\le e$,
including all $i>r_e$. This does not increase
the degree beyond $e$.

Conversely fix $y,z$ for which some $h_{x,y,z}$
is nonzero, and choose $w$ maximizing its degree
over $x$. This maximum exists by the integral
bound. By test {\rm(1)} we have
$\alpha(w)\le\alpha(z)$. The difference $x_w-C_w$
has strictly negative canonical coefficients.
Thus the coefficient of $C_z$ in $x_w C_y$ retains
the maximizing degree, which is therefore at most
$\alpha(w)$. The proof of Theorem~\ref{th:opfinite}
now applies. This direction only uses the strict
negativity of the changes and the operator bound.
\end{proof}

When $D_w$ is close to the candidate value,
one can also use a different support bound.
The reason is that a correction in the standard
basis at a higher value can be made using a
multiplier already treated at that value.

\begin{proposition}\label{prop:opgap}
Assume {\rm(T)} and P2. Let $\mathcal E$ be the
finite set of values. For $e\in\mathcal E$ choose an integer
$d_e$ with $d_e\ge D_w$ whenever $\ba(w)=e$, taking
$e\le d_e\le B$. Here $D_w\ge\ba(w)$ follows by taking the
leading action on its own level in~\eqref{eq:tororder}.
In decreasing order define
\begin{equation}\label{eq:opgap}
  R_e=\prod_{d=e+1}^{d_e}
            \ \prod_{\substack{b\in\mathcal E\\ b>d}}
                      \big((2b-2d+3)R_b\big) ,
\end{equation}
with empty products equal to one. For a single
$w$ of value $e$, $d_e$ in this formula can be
replaced by $D_w$ in computing the bound for $w$.
In~\eqref{eq:opraw} the support condition can
be replaced by $\ell(u)\le R_e\ell(w)$. With an integral support
radius $R$ for the entire multiplier, take the input ball
$\mathcal B_{BR}$ in Lemma~\ref{lem:opballall}.

If $D_w-\ba(w)\le\delta$ for all $w$, one may
use the common support multiplier
\begin{equation}\label{eq:oprawpoly}
              (2B+1)^{(1+\delta)^{|\mathcal E|-1}-1}.
\end{equation}
For a fixed Coxeter system this is bounded by a polynomial
in $B$ for fixed $\delta$, since Corollary~\ref{cor:torcount}
gives $|\mathcal E|\le c_{\rm tor}(W)$.
\end{proposition}
\begin{proof}
Prepare a multiplier with leading standard term
$T_u$ and operator degree at most $\ba(u)$ for
all higher values first. At value $e$ start with
the self-adjoint matrix with upper right entry
$T_w$, lower left entry $T_{w^{-1}}$ and zero
diagonal. Its operator degree is $D_w$. We retain
this form with strictly negative changes in the
two entries.

For $d=D_w,D_w-1,\ldots,e+1$ assume the current
matrix $h$ has operator degree at most $d$. The
action degrees on all levels $c\le d$ are already
strictly less than $d$. Indeed on $c=d$ this uses
\eqref{eq:tororder}, since the only degree-zero
canonical coefficients are at value $e<d$.
Take the levels $b>d$ in increasing order. Suppose
all preceding levels $c<b$ have action degree
at most $d-1$, and put $P=[v^d]M_b(h)$.
If $P=0$ proceed to the next level.

Otherwise let $N$ bound the current support length
and put $m=b-d+1$. On $c<b$ we have
\[
 \deg M_c(h^m)\le m\min\{c,d-1\}
                      \le (m-1)(d-1)+c.
\]
Thus every scalar coefficient of $h^m$ there has
degree at most $(m-1)(d-1)$, by induction on $c$
using~\eqref{eq:tororder} and faithfulness as in
Lemma~\ref{lem:oplocal}. Since
$(m-1)(d-1)+b=md$, only level $b$ contributes
at degree $md$ to $M_b(h^m)$. The same argument
with local units as in that lemma gives
$P=L_j$, with $j$ supported in
$\mathcal B_{(2m+1)N}$. The matrix $j$ is
self-adjoint with zero diagonal.

In the upper right entry of $j$ replace each
$t_u$ by its prepared multiplier at $b$, and
use the adjoint in the lower left entry. Denote
the resulting matrix by $k$. Then $\mu(k)\le b$
and its degree $b$ action on level $b$ is
precisely $P$ by triangularity. Replace $h$
by $h-v^{d-b}k$. This preserves the global bound
$d$ and leaves every earlier level strictly
below $d$, since its action on $k$ has degree
at most $c<b$. The new action at $b$ is now
strictly below $d$. The support length has
increased by a factor at most
$(2m+1)R_b$. After all levels have been treated,
the equality of the global and maximal section
degrees in~\eqref{eq:opmax} lowers the
global bound to $d-1$. This proves~\eqref{eq:opgap}.
At the end discard unnecessary terms as in
Corollary~\ref{cor:opraw}.

For the common bound choose
$d_e=\min\{B,e+\lfloor\delta\rfloor\}$ at every level.
For $r$ levels strictly above $e$ we can bound
$R_e$ by $(2B+1)^{(1+\delta)^r-1}$. Indeed each
higher level $b$ contributes at most $\delta$
factors in~\eqref{eq:opgap}, each at most
$(2B+1)R_b$. Induction reduces the exponent to
$\delta\sum_{j=0}^{r-1}(1+\delta)^j=(1+\delta)^r-1$.
Take $r\le|\mathcal E|-1$ to obtain~\eqref{eq:oprawpoly}.
\end{proof}

Before the values are known one may replace $|\mathcal E|$ in
\eqref{eq:oprawpoly} by $\min\{B+1,c_{\rm tor}(W)\}$, or simply by
$B+1$. The bound on this cardinality is needed only for necessity.
Thus one may test P1, P2 and P4 together with an
asserted bound $D_w-\ba(w)\le\delta$ by checking
$D_w-\alpha(w)\le\delta$ and using the smaller of
the support bounds in~\eqref{eq:opraw} and
\eqref{eq:oprawpoly} for the whole multiplier.
When using the second bound, keep the same
conditions on $D_u$ and $i$ and impose only that
common support radius. One does not have to assume
that the two different constructions produce the
same multiplier.

\end{document}